\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,longtable,array}
\usepackage[a4paper,margin=27mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theorem*}{Theorem}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cl}{\operatorname{Cl}}
\title{Anderson and Ihara's question for once-punctured CM elliptic curves after Ishii: the outer Galois action detects the full elliptic-unit radical at every split prime \(p\geq5\)}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Let \(K\) be an imaginary quadratic field of class number one, let
\(E/K\) have complex multiplication by \(\mathcal O_K\), and let
\(p\geq5\) split in \(K\). We prove that the field cut out by the
pro-\(p\) outer Galois action on \(E-\{O\}\) contains the extension of
the ray class tower \(K(p^\infty)\) generated by all \(p\)-power roots
of Rubin's elliptic units, and that Ishii's elliptic Soul\'e characters
jointly separate this radical; no class-number, decomposition or
freeness hypothesis is used. When the conjugation-fixed part of the
inverse limit of \(p\)-class groups along the tower is finite, the
Galois group over \(K(p^\infty)\) of the maximal pro-\(p\) extension
unramified outside \(p\) is free, its abelianization is the
elliptic-unit radical, and the outer action detects a torsion-free
quotient of class exactly two with the same abelianization. For
\(y^2=x^3-x\) over \(\mathbb Q(i)\) at \(5\) and \(y^2=x^3+1\) over
\(\mathbb Q(\sqrt{-3})\) at \(7\) we verify this finiteness and both
arithmetic hypotheses of Ishii's theorem. For the projective line minus
three points we prove that at the prime two the kernel of the action
through generator length \(n\) is the \((n+1)\)-st lower central
subgroup; that at an odd prime the field inclusion required for every
choice of lifts of an even abelian basis is equivalent to full
faithfulness; and that, with Mok and Zheng's vanishing of
\(K_{4m}(\mathbb Z)\) for \(m\leq30\), canonical quotients give a
strict tower of Galois fields through nilpotency class \(61\) inside
the field of the outer action at every odd prime. Reflection shows
that the components \(X^{[2+2m]}\), \(1\leq m\leq30\), vanish at every
odd prime outside fifteen explicit primes above \(2^{31}\). Finally,
at odd \(p\) adjacent lower-central weights of a free pro-\(p\) group
split integrally under a marked power congruence, and we recompute the
degree-seven Johnson detector of Morita, Sakasai and Suzuki.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $p$ be an odd prime, let $F_r=\Q(\mu_{p^r})$, and put $F_\infty=\bigcup_{r\ge1}F_r$. In a fixed algebraic closure of $\Q$, let $\Omega_p$ be the maximal pro-$p$ extension of $F_1$ unramified outside $p$, and write
\[
 P=\Gal(\Omega_p/F_1),\qquad H=\Gal(\Omega_p/F_\infty),\qquad
 X=\varprojlim_r\Cl(F_r)\{p\},
\]
where the transition maps on class groups are norms. Let $\Pi_p$ be the maximal pro-$p$ quotient of the geometric \'etale fundamental group of $\mathbb P^1-\{0,1,\infty\}$, and let $\Omega_p^*$ be the fixed field of the kernel of $G_\Q\to\operatorname{Out}(\Pi_p)$.
Anderson and Ihara ask whether $\Omega_p^*=\Omega_p$ \cite[p.~272, question (a)]{AI}. Sharifi's Theorem~1 \cite[p.~2]{Sharifi} proves the equality at odd regular primes assuming the Deligne--Ihara conjecture, which follows from the work of Hain and Matsumoto \cite{HM} and Brown's Theorem~1.1 \cite{Brown}. The equality holds at every odd prime at which the plus part $X^+$ is finite, in particular at every odd $p<2^{31}$ \cite[Theorem~1.1]{Note}, and at $p=2$ \cite[Theorem~B]{GTTwo}.
Ishii formulated the analogous question for once-punctured elliptic curves with complex multiplication and answered it for $\mathbb Q(\sqrt{-1})$ and $\mathbb Q(\sqrt{-3})$ under three hypotheses, the third of which is a freeness conjecture for an arithmetic graded Lie algebra \cite[Theorem~A, p.~2]{Ishii}.

The main result of this paper, Theorem~\ref{thm-ihara-cm-main}, concerns Ishii's setting: at every split prime $p\geq5$ the outer action detects the full elliptic-unit radical, with no further hypothesis, and a torsion-free quotient of class two with the whole abelianization when the conjugation-fixed class module is finite. We also prove four statements about $\mathbb P^1-\{0,1,\infty\}$ and free pro-$p$ groups: the exact finite-length kernels at the prime two (Theorem~\ref{thm-ihara-two-length}); that requiring the field inclusion for every choice of lifts is equivalent to faithfulness (Theorem~\ref{thm-ihara-all-lift-intersection} and Corollary~\ref{cor-ihara-all-lifts-faithfulness}); a strict tower of detected Galois fields through nilpotency class~$61$ at every odd prime, from the vanishing of $K_{4m}(\Z)$ for $m\leq30$ (Corollary~\ref{cor-ihara-k-canonical-detection}); and the integral splitting of adjacent lower-central weights (Theorem~\ref{thm-ihara-adjacent-weights}).

\subsection{The elliptic-unit field after Ishii}

Let $K$ be imaginary quadratic of class number one, let $p\geq5$
split in $K$, and let $E/K$ have complex multiplication by $O_K$.
Put $L_n=K(p^n)$, $L_\infty=\bigcup_nL_n$, and let $\Omega$
be the maximal pro-$p$ extension of $L_1$ unramified outside $p$.
Here $K(p^n)$ is the ray class field of modulus $p^nO_K$.
Let $\rho_E$ be the outer representation on the geometric pro-$p$
fundamental group of $E-\{O\}$, and define
$\Omega^*=\Omega\cap\bar K^{\ker\rho_E}$.
\cite[Proposition~2.13, p.~11]{Ishii} gives
\[
 \bar K^{\ker\rho_E}=K(E[p])\Omega^*,\qquad
 [K(E[p]):L_1]\text{ prime to }p.
\]
Let $C(L_n)$ be Rubin's elliptic-unit group, with the precise
convention in \cite[Definition~2.2, p.~8]{IshiiSoule}, and put
\[
 L_{\rm ell}=L_\infty(c^{1/p^r}:c\in C(L_n),\ n,r\geq1),
 \qquad A=\operatorname{Gal}(\Omega/L_\infty)^{\rm ab}.
\]
For $w=|O_K^\times|$, write
$I=\{(m_1,m_2)\in\mathbb Z_{\geq1}^2-\{(1,1)\}:
 m_1\equiv m_2\pmod w\}$ and let $\kappa_{\boldsymbol m}$
be the geometric elliptic Soul\'e character defined in
\cite[Definition~1.1, p.~3]{IshiiSoule}.

Write $H_E=\operatorname{Gal}(\Omega/L_\infty)$ and define
\[
 \mathcal X_2=\varprojlim_n\operatorname{Cl}(L_n)\{p\},\qquad
 \mathcal J_2=\varinjlim_n\operatorname{Cl}(L_n)\{p\},
\]
using norms and extension of ideals, respectively.
The superscript $+$ denotes the fixed subgroup of complex conjugation
$c$; it is considered as a $\mathbb Z_p$-module.
Let $\Delta_E=\operatorname{Gal}(L_1/K)$.
For a set $\mathcal O$ of its characters stable under
$\chi\mapsto\chi^c$, put
\[
 e_{\mathcal O}=\sum_{\chi\in\mathcal O}
       \frac1{|\Delta_E|}\sum_{\delta\in\Delta_E}\chi(\delta)^{-1}\delta,
 \qquad
 \mathcal O^\dagger=\{\omega_{\mathrm{cyc}}\chi^{-1}:\chi\in\mathcal O\},
\]
where $\omega_{\mathrm{cyc}}$ is the cyclotomic character on $\Delta_E$.
All these characters are $\mathbb Z_p$-valued.

For the nonabelian assertion, put \(V=T_p(E)\) and let
\(\alpha:A\to\mathbb Z_p[[V]](1)\) be Nakamura's canonical
metabelian homomorphism, as defined in
\cite[Definition~2.5, p.~9]{Ishii}. The completed group
ring is the module of bounded measures on the additive group \(V\).
On \(V\times V\), put
\[
 t_1(x,y)=(x,x+y),\qquad t_2(x,y)=(x+y,y),\qquad
 \mathcal J=(t_1)_*+(t_2)_*-1.
\]
Define the continuous homomorphism
\[
 J_A:\widehat{\bigwedge}^2 A\longrightarrow
                    \mathbb Z_p[[V\times V]](2),\qquad
 a\wedge b\longmapsto
 \mathcal J\bigl(\alpha(a)\otimes\alpha(b)-\alpha(b)\otimes\alpha(a)\bigr).
\]

\begin{theorem}[CM field detection after Ishii]\label{thm-ihara-cm-main}
For every $K,E,p$ just specified,
\[
 L_{\rm ell}\subseteq\Omega^*,\qquad
 \bigcap_{\boldsymbol m\in I}\ker(\kappa_{\boldsymbol m}:A
       \to\mathbb Z_p(\boldsymbol m))
 =\ker\bigl(A\to\operatorname{Gal}(L_{\rm ell}/L_\infty)\bigr).
\]
Thus the elliptic Soul\'e characters jointly separate the full
elliptic-unit radical quotient, which is detected by the outer action.

For every such $\mathcal O$ for which $(e_{\mathcal O}\mathcal X_2)^+$
is finite, $e_{\mathcal O}\mathcal J_2=0$ and the canonical field
\[
 L_{\mathcal O}=
  \Omega^{\ker(H_E\longrightarrow A
                 \xrightarrow{e_{\mathcal O^\dagger}}e_{\mathcal O^\dagger}A)}
\]
is contained in $\Omega^*$.
In particular, finiteness of $\mathcal X_2^+$ gives
\[
 \mathcal J_2=0,\qquad
 \Omega^{[H_E,H_E]}=L_{\rm ell}\subseteq\Omega^*,\qquad
 \bigcap_{\boldsymbol m\in I}\ker(\kappa_{\boldsymbol m}|_A)=0,
\]
and $H_E$ is a free pro-$p$ group. In this finite-plus case, let
\(N_2^{\rm CM}\) be the inverse image of \(\ker J_A\) under
\[
 \gamma_2H_E\longrightarrow\gamma_2H_E/\gamma_3H_E
                  \simeq\widehat{\bigwedge}^2 A.
\]
Then \(N_2^{\rm CM}\) is closed and arithmetically stable, and
\[
 \Omega^{N_2^{\rm CM}}\subseteq\Omega^*,\qquad
 Q_2^{\rm CM}=H_E/N_2^{\rm CM}
\]
is torsion-free of class exactly two. Its abelianization is \(A\)
and its central commutator module is \(\operatorname{im}J_A\). Every pair of elements whose abelian images are linearly independent over \(\mathbb Q_p\) has a nonzero commutator in this quotient.
\end{theorem}

Theorem~\ref{thm-ihara-cm-main} is proved in
Proposition~\ref{prop-ihara-cm-full-radical} and
Corollary~\ref{cor-ihara-cm-radical-joint-kernel}; its finite-component assertions are proved in Theorem~\ref{thm-ihara-cm-finite-plus-abelian}, and its class-two assertion in Theorem~\ref{thm-ihara-cm-measure-class-two}. The unconditional input is Ishii's
primitive-pair moment identity \cite[Lemma~3.1, p.~11]{IshiiSoule} and his theta
unit formulas. The radical containment imposes no ray-class-number, prime-decomposition,
or Lie-freeness hypothesis. Under the stated finiteness of the conjugation-fixed
class module, the theorem detects a nonabelian extension with the whole
abelianization and proves freeness of its source. The proof uses the exact full-class Kummer sequence,
cyclotomic weak Leopoldt, and the finite-index comparison for elliptic units. For $y^2=x^3-x$ over $\mathbb Q(i)$
at $5$ and $y^2=x^3+1$ over $\mathbb Q(\sqrt{-3})$ at $7$,
Proposition~\ref{prop-ihara-cm-unramified-zero} verifies the finite-plus
hypothesis, so the class-two field is detected in both examples. The passage to the
full nonabelian kernel equality remains open. Section~\ref{sec:cm}
also proves the exact semilinear descent map and the nonzero
transgression in these examples, and gives the explicit derivation
relation behind Ishii's remark that his freeness conjecture fails when \(w_K=2\) \cite[Remark~1.9]{IshiiLie}.

Theorem~\ref{thm-ihara-cm-elliptic-euler-kernel} identifies the finite
class-two shear kernels with the duals of Goncharov's elliptic Euler
cokernels. Nakamura's theta coefficients give the exact comparison,
including the factor $144$, the origin coefficient and every transition
map. The completed kernel is the inverse limit of its integral
finite-level lattices. This relates the remaining class-two question
to the persistence of elliptic-unit triangle relations along the ray tower.

\paragraph{The proofs.}
For CM curves, Ishii's primitive-pair moments give a bounded Kummer measure including both coordinate axes. A uniform polynomial limit recovers the constant moment. At a fixed torsion level, an auxiliary integer congruent to one fixes the point and reduces each additional axis value to multiplication by a nonzero scalar in $\mathbb Z_p$. This proves detection of the full elliptic-unit radical. Under the stated finite-component hypothesis, class-group norm surjectivity and the norm--extension identity make the fixed direct-limit classes vanish. Their Kummer dual is then fixed by the anticyclotomic direction, whereas Hochschild--Serre and cyclotomic weak Leopoldt give zero invariants in the abelian source. The finite-index comparison of elliptic units and global units proves abelian detection with the exact character twist. For all components, the same Kummer sequence and the cohomological criterion also prove source freeness.

Nakamura's boundary-preserving lift permits the next integral calculation. On the second lower-central quotient of the geometric commutator subgroup, the displacement of an arithmetic commutator is diagonal translation minus identity applied to two shear pushforwards minus identity. The translation operator is injective on bounded measures, giving the canonical detected class-two source quotient. Differentiating its exponential transform proves that two independent abelian classes have a nonzero commutator; moment-isolating operators construct the free class-two source subgroups. The Euler-factor identity specifies the image on the mixed unit chart. The finite examples, transgression calculation, and geometric normalizer theorem give further exact maps at the remaining CM kernel question. The geometric proof uses the genus-ten cover, Nakamura's degree-six arithmetic quotient, and the Johnson contraction identity of Section~\ref{sec:geometric-detector}.

\subsection{The finite-length kernels at two}

Let \(\Omega_2/\mathbb Q\) be the maximal pro-\(2\) extension
unramified at every odd prime, allowing the real place to
complexify, and put
\[
 H_2=\operatorname{Gal}(\Omega_2/\mathbb Q(\mu_{2^\infty})).
\]
Let \(\mathcal U_2\) be the prounipotent radical of the rational
outer-image closure for the projective line minus three points.
By Hain--Matsumoto and Brown its Lie algebra is the
weight-completed free Lie algebra on one generator in each
odd arithmetic weight at least three. Write
\(\mathcal U_{2,\leq n}\) for its quotient by generator
length greater than \(n\), and \(\gamma_j(H_2)\) for the
closed lower central series.

\begin{theorem}[The finite-length kernels at two]
\label{thm-ihara-two-length}
For every \(n\geq1\),
\[
 \ker\bigl(H_2\longrightarrow\mathcal U_{2,\leq n}(\mathbb Q_2)\bigr)
       =\gamma_{n+1}(H_2).
\]
Its compact image is \(H_2/\gamma_{n+1}(H_2)\), which is
torsion-free of nilpotency class exactly \(n\).
These kernels have trivial intersection. Consequently the
field cut out by the full pro-\(2\) outer action is \(\Omega_2\).
\end{theorem}

The full field equality is already \cite[Theorem~B]{GTTwo}.
The theorem gives the exact kernels at every finite
generator length, by a moment argument using the classical
arithmetic free-product theorem and Brown's rational
freeness. Proposition~\ref{prop-ihara-two-newton} constructs
a free integral basis with prescribed Newton abelian
classes and coefficients of valuation \(3i+v_2(i!)\) in
weight \(2i+3\). Remark~\ref{rem-ihara-two-soule-normalization}
compares these coefficients with the known Soul\'e
image ideals, whose valuation is \(3i+v_2(i!)+1\).

\subsection{Odd primes: lift choices and components controlled by $K$-groups}

We use the notation of \cite[\S1.1]{Note}. Put $\Delta=\Gal(F_1/\Q)$, $\Gamma=\Gal(F_\infty/F_1)$ and $\Lambda=\Z_p[[\Gamma]]$, and choose a topological generator $\gamma$ of $\Gamma$. Let $\omega$ be the Teichm\"uller character of $\Delta$; for a compact $\Z_p[\Delta]$-module $V$ write $V^{[j]}=\epsilon_jV$ with $\epsilon_j=(p-1)^{-1}\sum_{\delta\in\Delta}\omega(\delta)^{-j}\delta$, exponents being read modulo $p-1$. The superscripts $+$ and $-$ denote the eigenspaces of complex conjugation. On $M=H^{\rm ab}$ put
\[
 U=M^-,\qquad T=M^+=\bigoplus_{e\ \text{even}}T_e,\qquad T_e=M^{[e]},\qquad
 D=U_{\Lambda\text{-tor}},\qquad W=U/D,
\]
where the subscript $\Lambda$-tor denotes the elements annihilated by a nonzero element of $\Lambda$. The group $H$ is free pro-$p$, and $T$ is finite free over $\Z_p$ \cite[\S1.1]{Note}.

The recursion of \cite[\S1.1, equation~(1)]{Note} defines closed normal subgroups $\mathcal F_n$ of $H$, stable under $\Gal(\Omega_p/\Q)$, with $\mathcal F_1=H$ and $\mathcal F_2=\ker(H\to W)$. By \cite[Theorem~1.2]{Note} the quotient $Q_n=H/\mathcal F_{n+1}$ is torsion-free of nilpotency class exactly $n$, it is the compact image of $H$ in the rational outer image through Brown-generator length $n$, and $\bigcap_n\mathcal F_n$ is the kernel of the pro-$p$ outer action on $H$. For $n\geq2$ let $B_n$ be the image of $\mathcal F_2$ in $Q_n$, and let $D_n$ be the image of $\mathcal F_{n+1}$ in $U$. A tame complement to $P$ in $\Gal(\Omega_p/\Q)$ gives an action of $\Delta$ on $Q_n$. For a set $\Sigma$ of even exponents, let $J_{n,\Sigma}$ be the closed normal subgroup of $Q_n$ generated by the elements $g\in B_n$ with $\delta g\delta^{-1}=g^{\omega(\delta)^e}$ for all $\delta\in\Delta$, for some even $e\notin\Sigma$. Put $Q_{n,\Sigma}=Q_n/J_{n,\Sigma}$ and $T_\Sigma=\bigoplus_{e\in\Sigma}T_e$, and let $L_{n,\Sigma}$ be the fixed field of $\ker(H\to Q_{n,\Sigma})$.

\begin{theorem*}[{\cite[Theorem~1.3]{Note}}]
Let $n\geq2$, and let $\Sigma$ be a set of even exponents for which every $X^{[e]}$, $e\in\Sigma$, is finite. Then $J_{n,\Sigma}$ is independent of the tame complement and stable under $\Gal(\Omega_p/\Q)$, the field $L_{n,\Sigma}$ is Galois over $\Q$, and
\[
 L_{n,\Sigma}\subseteq\Omega_p^*,\qquad
 \Gal(L_{n,\Sigma}/F_\infty)=Q_{n,\Sigma},\qquad
 Q_{n,\Sigma}^{\rm ab}=(U/D_n)\oplus T_\Sigma.
\]
These groups form a compatible inverse system in $n$. Whenever $-2,-4,\ldots,-2\lfloor n/2\rfloor\in\Sigma$, the group $Q_{n,\Sigma}$ has nilpotency class exactly $n$.
\end{theorem*}

For the omitted even components, Theorem~\ref{thm-ihara-all-lift-intersection} and Corollary~\ref{cor-ihara-all-lifts-faithfulness} show that the inclusion $\Omega_p^N\subseteq\Omega_p^*$, required for the closed normal closures $N$ of all tuples in $H$ lifting a $\Z_p$-basis of a finite free sum of even components, is equivalent to $\Omega_p^*=\Omega_p$. At $p=37$ a single such normal closure is never stable under $\Gamma$ \cite[Theorem~7.1]{Note}.

Section~\ref{sec:k-group} proves that $K_{4m}(\Z)\{p\}$, $\Cl(F_1)\{p\}^{[-2m]}$ and $X^{[-2m]}$ vanish together (Proposition~\ref{prop-ihara-k-component}). With Mok and Zheng's theorem that $K_{4m}(\Z)=0$ for $1\leq m\leq30$ \cite[Theorem~1]{MZ}, the theorem above gives at every odd prime a strict tower of Galois fields
\[
 L_{2,\Sigma}\subsetneq L_{3,\Sigma}\subsetneq\cdots\subsetneq L_{61,\Sigma}\subseteq\Omega_p^*,
 \qquad \Sigma=\{-2m\bmod(p-1):1\leq m\leq30\},
\]
in which $\Gal(L_{n,\Sigma}/F_\infty)$ has nilpotency class exactly $n$ (Corollary~\ref{cor-ihara-k-canonical-detection}). For $p<2^{31}$ the equality $\Omega_p^*=\Omega_p$ is already known \cite{Note,HHO}. By reflection, $X^{[2+2m]}=0$ for $1\leq m\leq30$ at every odd prime outside the fifteen primes of Table~\ref{tab:reflection-exceptions}, all larger than $2^{31}$ (Proposition~\ref{prop-ihara-reflection-exceptions}).

\subsection{Statements on the geometric fundamental groups}

There is also an integral statement about the geometric free group
itself. Theorem~\ref{thm-ihara-adjacent-weights},
p.~\pageref{thm-ihara-adjacent-weights}, splits each pair of adjacent
lower-central weights at odd primes, in arbitrary finite free rank,
when the action agrees with the marked power action modulo
\(\Gamma_3\). Corollary~\ref{cor-ihara-adjacent-tangential}
checks this hypothesis for the actual tangential action on the tripod.
The proof uses a marked involution and has no bound on the weight
relative to the prime. Its exact controls distinguish the dyadic,
conjugator-depth and marking boundaries. Section~\ref{sec-ihara-step17-comparison} records the precise sign and
cohomological-degree comparison with Alp\"oge's Step~17.

Section~\ref{sec:geometric-detector} recomputes, from six explicit brackets, that the five-term contraction of Morita, Sakasai and Suzuki \cite[Proposition~4.1]{MSS2026} vanishes on the rational degree-seven Johnson image in every genus $g\geq3$ (Proposition~\ref{prop-ihara-johnson-seven-detector}). It then proves, for $g\geq10$, that a degree-six derivation preserving a nonzero homology line, whose brackets with the degree-one Johnson image lie in the degree-seven image, has its symplectic-invariant part in the Johnson image (Lemma~\ref{lem-ihara-geometric-line-tangency}); the proof is an exact polynomial identity in the genus. With Nakamura's proper-homology detector \cite{Nakamura1994}, these give, for $E_0:y^2=x^3-x$, that every nontrivial closed procyclic subgroup of the geometric fundamental group of $E_0-\{O\}$ whose arithmetic normalizer has open image in $G_{\Q(i)}$ lies in a conjugate of the cusp inertia group (Theorem~\ref{thm-ihara-geometric-procyclic-recognition}).

\subsection{Organization}
Section~\ref{sec:all-lift-intersection} treats all lift choices; Sections~\ref{sec:k-group}--\ref{sec:reflection} the components controlled by $K$-groups; Section~\ref{sec-ihara-two-moments} the prime two; Section~\ref{sec:cm} the CM elliptic curves; Section~\ref{sec:geometric-detector} the degree-seven detector and the geometric recognition theorem; Section~\ref{sec-ihara-adjacent-weights} the adjacent weights; Section~\ref{sec-ihara-step17-comparison} the comparison with Alp\"oge's Step~17; and Section~\ref{sec:open} what remains open.

\section{The intersection over all lift choices}
\label{sec:all-lift-intersection}

We now determine the exact strength of requiring the field inclusion
for every unrestricted choice of lifts.  No invariance under
$\Delta$ or $\Gamma$ is imposed on the individual normal closures
in this section.

\begin{theorem}\label{thm-ihara-all-lift-intersection}
Let $P$ be a free pro-$p$ group on a finite or countably infinite
convergent free basis, of rank at least two, and put
\[
 F=P*F(t_1,\ldots,t_r),\qquad r<\infty.
\]
For $\boldsymbol w=(w_1,\ldots,w_r)\in[P,P]^r$, let
$q_{\boldsymbol w}:F\to P$ fix $P$ and send $t_j$ to $w_j$.
Then
\[
 \bigcap_{\boldsymbol w\in[P,P]^r}\ker q_{\boldsymbol w}=1,
 \qquad
 \ker q_{\boldsymbol w}
   =\overline{\langle t_jw_j^{-1}:1\leq j\leq r\rangle}^{\rm normal}_F.
\]
Each $t_jw_j^{-1}$ has the same image as $t_j$ in $F^{\rm ab}$.
For every nonidentity element the proof supplies a separating
homomorphism to a finite $p$-group which factors through one of
these retractions.
\end{theorem}

\begin{proof}
The assertion for $r=0$ is immediate.  First assume that $P$ has
finite rank $d\geq2$, with generators $x_1,\ldots,x_d$.
Use the Magnus embedding
\[
 \mu:F\hookrightarrow
 1+(X_1,\ldots,X_d,T_1,\ldots,T_r)
 \subset\mathbb F_p\langle\!\langle X_1,\ldots,X_d,T_1,\ldots,T_r
                       \rangle\!\rangle,
\]
where $x_i\mapsto1+X_i$ and $t_j\mapsto1+T_j$.
The completed group-algebra identification and its injectivity
are recalled in \cite[\S3.1, equation~(3.3), p.~8]{MagnusKoszul}.

Fix $h\ne1$.  If the retraction $t_j\mapsto1$ does not kill $h$,
it already separates $h$.  Otherwise every monomial of
$\mu(h)-1$ contains a $T$-letter.  Let $k\geq1$ be the smallest
number of $T$-letters occurring in a monomial with nonzero
coefficient.  Among monomials with exactly $k$ such letters,
let $\ell$ be the smallest number of $X$-letters.
Their sum is a nonzero polynomial $Q$ over $\mathbb F_p$.
Every word of $Q$ has exactly $k$ $T$-letters and $\ell$
$X$-letters.

Choose two of the variables $X_1,\ldots,X_d$ and call them $X,Y$,
ordered by $X<Y$.  Choose an integer $D>\ell$ and, for
$1\leq j\leq r$, put
\[
 u_j=X Y^D X Y^{D+j} X Y^{D+r+1-j}.
\]
All these words have the same length
$L=3D+r+4>\ell$.
Each is a Lyndon word.  Indeed a rotation beginning with $Y$
is larger.  A rotation beginning at either later occurrence
of $X$ has an initial $Y$-run longer than $D$, so it is larger
than the rotation beginning at the first $X$.
Let $W_j$ be its integral standard Lyndon bracketing reduced
modulo $p$.  The triangular expansion is
\[
 W_j=u_j+\sum_{v>u_j,\ |v|=L}a_vv.
\]
In particular the coefficient of $u_j$ is one in every
characteristic; see \cite[\S1, equation~(1.2)]{LalondeRam}.
Replacing the Lie brackets by group commutators gives
$w_j\in[P,P]$ whose Magnus expansion begins with $W_j$ in
degree $L$.

We check the word substitution $T_j\mapsto u_j$ precisely.
In any substituted word from $Q$, the occurrences of the
signature
\[
                             X Y^D X
\]
are exactly the beginnings of the inserted markers $u_j$.
Inside a marker its first $Y$-run has length $D$ and its
other two $Y$-runs have lengths strictly larger than $D$.
Between markers the total number of original $X_i$-letters
is $\ell<D$, so those letters cannot form a $Y$-run of
length $D$.  A final $Y$-run of a marker can merge with
following original $Y$-letters, but its length is already
larger than $D$ and remains so.  The initial $X$ of the
next marker prevents merger with its first $Y$-run.
These observations also rule out a signature crossing a
marker boundary.

The signature therefore determines every marker's starting
position.  The length of its middle $Y$-run is $D+j$, so it
determines $j$; the common length $L$ then determines its
ending position, even when its final run merges with
following original letters.  Removing the markers recovers
the original word of $Q$.  Thus distinct words of $Q$ have
distinct substituted words.

Choose the lexicographically least substituted word among
those with a nonzero coefficient in $Q$.
The triangular expansions of the $W_j$ show that it occurs
with that same coefficient in $Q(X_1,\ldots,X_d,W_1,\ldots,W_r)$.
Every other contribution is larger: within one substitution
this follows from the equal lengths of the terms of $W_j$,
and between different words it follows from the choice of
the least substituted word.  Therefore this polynomial is
nonzero.

In the full substituted series, its degree is $kL+\ell$.
A monomial with more than $k$ $T$-letters has degree at least
$(k+1)L>kL+\ell$.  A monomial with exactly $k$ $T$-letters
and more than $\ell$ $X$-letters has larger degree as well.
The higher-degree terms of $\mu(w_j)-1$ also contribute
only in larger degree.  Consequently
\[
 \mu(q_{\boldsymbol w}(h))-1
\]
has the nonzero initial polynomial just exhibited, so
$q_{\boldsymbol w}(h)\ne1$.
Truncating the noncommutative series algebra after degree
$kL+\ell$ gives a finite-dimensional nilpotent augmentation
ideal $J$ over $\mathbb F_p$.
The finite group $1+J$ is a $p$-group and still detects this
nonzero coefficient.  This is the promised finite quotient.

For countably infinite rank, a homomorphism from $F$ to a
finite group kills all but finitely many members of its
convergent free basis.  Choose such a homomorphism detecting
$h$, and keep the finitely many $x_i$ it does not kill,
together with further $x_i$ when necessary, so that at least two are kept.  The
retraction which kills the other $x_i$ and keeps all $t_j$
sends $h$ to a nonidentity element of a finite-rank free
pro-$p$ group.  Apply the preceding construction there.
Its $w_j$ use only the kept generators, so the finite-rank
retraction commutes with the substitutions.  The resulting
$q_{\boldsymbol w}$ on the original $F$ still detects $h$.

Finally the displayed normal-closure formula follows from
the universal property of the free pro-$p$ product: adjoining
the relations $t_j=w_j$ gives exactly $P$, with the indicated
quotient map.  The abelian image assertion follows from
$w_j\in[P,P]$.
\end{proof}

\begin{corollary}\label{cor-ihara-all-lifts-faithfulness}
Let $A$ be a finite-rank direct summand of the abelianization
of a countably based free pro-$p$ group $F$, and suppose the
complementary free rank is at least two.  Fix a
$\mathbb Z_p$-basis of $A$.  The intersection of the closed
normal closures of all tuples lifting this basis is trivial.
For any homomorphism $\rho:F\to G$, therefore,
\[
 \ker\rho\subseteq N\ \text{for every such lift normal closure }N
       \quad\Longleftrightarrow\quad \ker\rho=1.
\]
\end{corollary}

\begin{proof}
A finite tuple lifting the basis of $A$ has independent
Frattini images and extends to a convergent free basis, by
the finite-coordinate and finite-tail argument in the proof of
\cite[Theorem~7.1]{Note}.
Write the resulting free-product decomposition as in
Theorem~\ref{thm-ihara-all-lift-intersection}.  The tuples
$t_jw_j^{-1}$ in that theorem are among the tuples under
consideration.  Their normal closures already have trivial
intersection.  The equivalence is now the literal
intersection of the displayed subgroup containments.
\end{proof}

In the cyclotomic application, the omitted sum of even
components is finite free over $\mathbb Z_p$ and is a direct
summand of $H^{\rm ab}$.  The complementary free rank is
infinite because the odd part has positive $\Lambda$-rank.
Consequently a field inclusion required for every unrestricted
lift choice,
\[
                   \Omega_p^N\subseteq\Omega_p^*,
\]
is, through Galois correspondence and
Corollary~\ref{cor-ihara-all-lifts-faithfulness}, equivalent to the
full equality $\Omega_p=\Omega_p^*$.
This statement concerns the quantifier over all lift choices;
it adds no Galois-invariance assertion for an individual $N$.
\section{The class-group consequence of a single $K$-group}
\label{sec:k-group}
This section proves the exact arithmetic transport from a $K$-group to one
component in the cyclotomic tower. Put $A_r=\Cl(F_r)\{p\}$ and
$\Lambda=\Z_p[[\Gamma]]$, with $F_r$ and $\Gamma$ as above.
For every character exponent $j$ modulo $p-1$, write
$A_r^{[j]}=\epsilon_j A_r$ and $X^{[j]}=\epsilon_j X$.

\begin{proposition}\label{prop-ihara-component-control}
The norm projection induces a $\Delta$-equivariant isomorphism
\[
 X/(\gamma-1)X\ \xrightarrow{\ \sim\ } A_1.
\]
In particular $A_1^{[j]}=0$ is equivalent to $X^{[j]}=0$ for every $j$.
\end{proposition}
\begin{proof}
Let $L_r$ be the Hilbert $p$-class field of $F_r$. Base change preserves
unramified abelian $p$-extensions, so $L_rF_{r+1}\subseteq L_{r+1}$.
The fields $L_r$ are therefore nested. Put $L_\infty=\bigcup_rL_r$ and
$G=\Gal(L_\infty/F_1)$. Class field reciprocity identifies
$\Gal(L_\infty/F_\infty)$ with $X$ and restriction with the norm maps.
Choose a prime of $L_\infty$ above $p$ and its inertia group $I$ in $G$.
At every finite layer the inertia group maps isomorphically to
$\Gal(F_r/F_1)$: $L_r/F_r$ is unramified and $p$ is totally ramified
in $F_r/F_1$. Taking inverse limits gives $I\simeq\Gamma$.
Thus $G=X\rtimes I$, its closed commutator subgroup is $(\gamma-1)X$,
and its abelianization fits into
\[
 0\longrightarrow X/(\gamma-1)X\longrightarrow G^{\rm ab}
   \longrightarrow\Gamma\longrightarrow0,
\]
with the image of $I$ as a section.

The quotient $G^{\rm ab}/I$ describes an abelian pro-$p$ extension
of $F_1$ unramified at $p$; all other primes were unramified already.
Conversely $L_1$ lies in $L_\infty$. Maximality of the Hilbert
$p$-class field therefore identifies this quotient with $A_1$.
The inclusion of $X$ induces the asserted isomorphism. It is the
canonical norm projection, hence commutes with $\Delta$, independently
of the chosen inertia section.

Apply $\epsilon_j$ and topological Nakayama. For completeness, a
nonzero compact $\Lambda$-module has a nonzero finite continuous
$\Lambda$-quotient. Reducing such a quotient modulo $p$ and taking
coinvariants for the finite $p$-group through which $\Gamma$ acts
leaves a nonzero quotient: its group algebra over $\F_p$ is local
with nilpotent augmentation ideal. Thus vanishing modulo
$(p,\gamma-1)$ forces the original compact module to vanish.
This proves the stated equivalence.
\end{proof}
The inertia argument is classical; see, for example,
\cite[\S1.3, pp.~3--4]{Wuthrich}.

\begin{proposition}\label{prop-ihara-k-component}
For every odd prime $p$ and every integer $m\geq1$, there is an
isomorphism
\[
 K_{4m}(\Z)/p\ \simeq\ (A_1/pA_1)^{[-2m]}.
\]
The following three groups vanish together:
$K_{4m}(\Z)\{p\}$, $A_1^{[-2m]}$, and $X^{[-2m]}$.
\end{proposition}
\begin{proof}
The odd-primary comparison in \cite[VI, Corollary~8.3]{Weibel}
gives
\[
 K_{4m}(\Z)/p\simeq
 H^2_{\mathrm{\acute et}}(\Z[1/p],\mu_p^{\otimes(2m+1)}).
\]
Over $S'=\operatorname{Spec}\Z[\mu_p,1/p]$, Kummer theory gives
$H^2_{\mathrm{\acute et}}(S',\mu_p)\simeq\operatorname{Pic}(S')/p$.
Indeed the $p$-primary Brauer contribution vanishes: there are no
real places and a single omitted finite prime, so the sum of local
invariants is injective on that possible summand. The omitted prime
is principal, generated by $1-\zeta_p$, whence
$\operatorname{Pic}(S')=\Cl(F_1)$.

Tensor with $\mu_p^{\otimes2m}$ and descend along the finite
\'etale $\Delta$-torsor $S'\to\operatorname{Spec}\Z[1/p]$.
Since $|\Delta|=p-1$ is invertible modulo $p$, descent takes invariants:
\[
 H^2_{\mathrm{\acute et}}(\Z[1/p],\mu_p^{\otimes(2m+1)})
 \simeq\bigl((A_1/pA_1)\otimes\mu_p^{\otimes2m}\bigr)^\Delta.
\]
The twist contributes the character $\omega^{2m}$, so these invariants
select precisely the character $\omega^{-2m}$. Both $K_{4m}(\Z)$
and $A_1$ are finite. Vanishing modulo $p$ therefore means vanishing
of the $p$-primary part, and Proposition~\ref{prop-ihara-component-control}
gives the assertion about $X$.
\end{proof}
This is the modern form of Kurihara's comparison
\cite[Corollary~1.5, Proposition~3.7 and Remark~3.11]{Kurihara};
see also \cite[VI, Theorem~10.9]{Weibel}. For the trivial character,
$A_1^{[0]}=0$ because extension after norm to $\Q$ acts as $p-1$
on that component and $\Cl(\Q)=0$.

\section{The $K$-group input}
\label{sec:dependencies}

Mok and Zheng prove $K_{4m}(\mathbb Z)=0$ for $1\leq m\leq30$
\cite[Theorem~1, p.~2]{MZ}. Propositions~\ref{prop-ihara-k-component}
and~\ref{prop-ihara-component-control} carry this statement to
$X^{[-2m]}=0$ at every odd prime. For $p\leq61$ these residues
include every nontrivial even character; for $p>61$ they give
thirty distinct characters. The trivial character is treated at
the end of Section~\ref{sec:k-group}.

The cases $m=1,2$ are Rognes's theorem $K_4(\mathbb Z)=0$ and the
theorem $K_8(\mathbb Z)=0$ of Dutour Sikiri\'c, Elbaz-Vincent, Kupers
and Martinet; see \cite[\S2, pp.~2--3]{MZ} for these identifications.
At the odd primes below $2^{31}$ the components vanish already by
Hart, Harvey and Ong's verification of Vandiver's conjecture
\cite[\S1, assertion~(2)]{HHO} and
Proposition~\ref{prop-ihara-component-control}. For the larger primes,
Mok and Zheng compare the $p$-primary part of $K_{2e}(\mathbb Z)$,
$e=2m$, with the strict Selmer group of $(\mathbb Q_p/\mathbb Z_p)(-e)$,
unramified everywhere and locally trivial at $2$ and $p$
\cite[Proposition~2, pp.~2--3]{MZ}; they bound this Selmer group by the
pointwise Selmer estimate of the Lean development that accompanies
Alp\"oge's proof of the Riemann hypothesis \cite{AlpogeStep17}, and
they exclude every remaining prime by exact Hecke determinants over
$\mathbb Q(\sqrt{-3})$ and $\mathbb Q(\sqrt{-7})$ and, for
$27\leq m\leq30$, over $\mathbb Q(i)$ \cite[\S\S3--7, pp.~3--11]{MZ}.
Our Galois application uses only odd primes.

Pintar derives $K_{4m}(\mathbb Z)=0$ for $1\leq m\leq26$ from the
arithmetic construction in Alp\"oge's Step~17
\cite[Theorem, p.~1]{Pintar}. His argument passes from a strict
Selmer class to a single representation whose traces are tested at
several places \cite[\S2, p.~2]{Pintar}, and excludes every large
prime by exact Hecke determinants; it does not use Mok and Zheng's
theorem.

\section{Reflection and a finite list of arithmetic exceptions}
\label{sec:reflection}
For $1\leq m\leq30$, put $\theta_m=2+2m$ and let
\[
 \mathcal E_m=\{p\text{ prime}:p\geq2^{31},\quad
             p\mid\operatorname{num}(B_{\theta_m})\}.
\]
The nonempty sets are listed in Table~\ref{tab:reflection-exceptions}.

\begin{proposition}\label{prop-ihara-reflection-exceptions}
For every $1\leq m\leq30$ and every odd prime
$p\notin\mathcal E_m$, the component $X^{[2+2m]}$ vanishes.
In particular this vanishing holds at every odd prime for
$m=1,\ldots,15$ and for $m=21$.
\end{proposition}
\begin{proof}
We give the reflection morphism explicitly. Put $F=\Q(\mu_p)$,
$A=\Cl(F)\{p\}$, and let $B\subset F^\times$ consist of elements
whose $p$th roots generate everywhere unramified extensions of $F$.
Kummer theory and Artin reciprocity give
\[
 B/F^{\times p}\simeq\operatorname{Hom}(A,\mu_p).
\]
For $b\in B$, every valuation of $b$ is divisible by $p$.
Write $(b)=\mathfrak a^p$. The map $[b]\mapsto[\mathfrak a]$
is well-defined, is $\Delta$-equivariant, and has kernel
$(B\cap\mathcal O_F^\times)/\mathcal O_F^{\times p}$.
For an even $\theta$ with $2\leq\theta\leq p-3$, take
$\chi=\omega^{1-\theta}$. The $\chi$ part of this kernel vanishes:
the odd part of global units modulo $p$ comes from roots of unity,
which have character $\omega$, whereas $\chi\ne\omega$.
Indeed $u/c(u)$ is a root of unity for every unit $u$, since it is
an algebraic integer with all complex conjugates of absolute value one.
Thus the displayed map restricts to an injection
\[
 \operatorname{Hom}(A^{[\theta]},\mu_p)
       \lhook\joinrel\longrightarrow A^{[1-\theta]}[p].
\]
This proves the required direction of Leopoldt reflection, including
its character shift; compare \cite[Theorem~4.4.2 and
Corollary~4.4.4]{SharifiIwa}.

For completeness, the vanishing on the right follows from a precise
Stickelberger annihilator. For $b$ primitive modulo $p$, projection
of $(\sigma_b-b)\Theta$ onto the $\omega^{1-\theta}$ component gives
\[
 (\omega^{1-\theta}(b)-b)B_{1,\omega^{\theta-1}}.
\]
The first factor is a $p$-adic unit, and
$B_{1,\omega^{\theta-1}}\equiv B_\theta/\theta\pmod p$.
Consequently $p\nmid\operatorname{num}(B_\theta)$ implies
$A^{[1-\theta]}=0$ and then $A^{[\theta]}=0$.
These are the Herbrand implication and the Bernoulli congruence in
\cite[Theorem~4.5.7 and Corollary~5.4.15]{SharifiIwa}.

If $p<2^{31}$, the published Vandiver computation
\cite[\S1, assertion~(2)]{HHO} gives $A^+=0$ directly.
For $p\geq2^{31}$, every $\theta_m$ lies between $4$ and $p-3$.
If $p\notin\mathcal E_m$, the preceding injection and annihilator
give $A^{[\theta_m]}=0$. In both cases,
Proposition~\ref{prop-ihara-component-control} gives $X^{[\theta_m]}=0$.

The table was computed from the defining recurrence of the
Bernoulli numbers. Every numerator factorization was checked
by exact multiplication, and every prime factor was proved prime,
by trial division below $2^{20}$ and otherwise by the Lucas
$n-1$ criterion with $n-1$ completely factored, recursively.
This gives $\mathcal E_m=\varnothing$ for $m=1,\ldots,15,21$,
which proves the last assertion.
\end{proof}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{rrl}
$m$ & $\theta_m$ & $\mathcal E_m$ \\
\hline
16&34&$151628697551$\\
17&36&$26315271553053477373$\\
18&38&$154210205991661$\\
19&40&$1897170067619$\\
20&42&$1520097643918070802691$\\
22&46&$67568238839737$\\
23&48&$153289748932447906241$\\
24&50&$47464429777438199$\\
25&52&$4534045619429$\\
26&54&$1120412849144121779$\\
27&56&$19088082706840550550313$\\
28&58&$6235242049,\quad37349583369104129$\\
29&60&$109317926249509865753025015237911$\\
30&62&$28765594733083851481$\\
\hline
\end{tabular}
\caption{The fifteen prime exceptions to the reflection calculation.
The sets for $m=1,\ldots,15$ and $m=21$ are empty.}
\label{tab:reflection-exceptions}
\end{table}

Proposition~\ref{prop-ihara-reflection-exceptions} does not use
the vanishing of $K$-groups. Combined with the input of
Section~\ref{sec:dependencies}, it gives
$X^{[-2m]}=X^{[2+2m]}=0$ for $1\leq m\leq30$ and
$p\notin\mathcal E_m$.
No vanishing of $X^{[\theta_m]}$ at the primes in
Table~\ref{tab:reflection-exceptions} is established here.

\begin{corollary}[Application of the vanishing of $K_{4m}(\mathbb Z)$]
\label{cor-ihara-k-canonical-detection}
For an odd prime $p$, put
\[
 \Sigma_{30}(p)=\{-2m\bmod(p-1):1\leq m\leq30\}.
\]
With the vanishing theorem of \cite[Theorem~1, p.~2]{MZ} as input,
\cite[Theorem~1.3]{Note}, recalled in Section~\ref{sec:intro},
gives at every odd prime the canonical Galois subextensions
\[
 L_{2,\Sigma_{30}(p)}\subsetneq L_{3,\Sigma_{30}(p)}
 \subsetneq\cdots\subsetneq L_{61,\Sigma_{30}(p)}
 \subseteq\Omega_p^*.
\]
For every \(2\leq n\leq61\), the group
\(\operatorname{Gal}(L_{n,\Sigma_{30}(p)}/F_\infty)=Q_{n,\Sigma_{30}(p)}\)
has nilpotency class exactly \(n\) and abelianization
\((U/D_n)\oplus T_{\Sigma_{30}(p)}\).
\end{corollary}
\begin{proof}
Proposition~\ref{prop-ihara-k-component} transports each stated
$K_{4m}(\mathbb Z)$ vanishing to $X^{[-2m]}=0$.
These are precisely the component hypotheses of
\cite[Theorem~1.3]{Note}. For \(2\leq n\leq61\),
the characters \(-2,-4,\ldots,-2\lfloor n/2\rfloor\) all belong
to \(\Sigma_{30}(p)\), with residues read modulo \(p-1\).
That theorem gives the fields, the groups and their exact class;
since the classes differ, the inclusions are strict.
\end{proof}
The primes of Table~\ref{tab:reflection-exceptions} are not
excluded in the corollary, which uses the components $X^{[-2m]}$
directly. For $m\leq26$, Pintar's argument gives a second route
to the input (Section~\ref{sec:dependencies}). For $p<2^{31}$ the
full equality $\Omega_p^*=\Omega_p$ already follows from
\cite{HHO,Note}.

\section{The prime two: moments and the integral filtration}
\label{sec-ihara-two-moments}

At the prime two the regular cyclotomic module detects the whole
source, and the same argument identifies each finite-length kernel.
We first prove this identification by moments, and then give integral
generators adapted to the arithmetic-weight filtration.

Let \(\Omega_2\) be the maximal pro-\(2\) extension of \(\mathbb Q\)
unramified at every finite prime other than \(2\), with no restriction
at the real place. Put
\[
 P_2=\operatorname{Gal}(\Omega_2/\mathbb Q),\qquad
 H_2=\operatorname{Gal}(\Omega_2/\mathbb Q(\mu_{2^\infty})).
\]
The equality of \(\Omega_2\) with the field cut out by the outer
action on the pro-\(2\) fundamental group is already
\cite[Theorem~B]{GTTwo}. That paper also identifies the full
pro-\(2\) Grothendieck--Teichm\"uller group and its integral
graded Lie lattice. The finite-length statement below describes
the source kernels explicitly. Its proof uses the arithmetic
free-product theorem and Brown's rational freeness theorem.

Write \(\mathcal U_2\) for the prounipotent radical of the rational
outer-image closure. Its Lie algebra is the weight completion
of a free Lie algebra with one generator \(s_m\) in each odd
arithmetic weight \(m\geq3\). Let
\(\mathcal U_{2,\leq n}\) be its quotient by generator length
greater than \(n\), with all arithmetic weights still completed.
The generator-length filtration is the closed lower central
filtration of this Lie algebra and does not depend on the
chosen free generators. Write \(\gamma_j(H_2)\) for the
closed lower central series of \(H_2\).

We prove Theorem~\ref{thm-ihara-two-length}.

\subsection{The arithmetic source and its measure coefficients}

Gras--Jaulent's Theorem and Definition~0(iv) and Theorem~2,
pp.~1--3 of \cite{GrasJaulent}, give
\[
                       P_2=\langle c\rangle*\langle\gamma\rangle
                          \simeq C_2*\mathbb Z_2.
\]
Their criterion applies to \(\mathbb Q\): a rational number with
even valuations at every odd prime has square class
\(\varepsilon2^e\), where \(\varepsilon=\pm1\) and \(e=0,1\).
If it is a square in \(\mathbb Q_2\), valuation forces \(e=0\),
and the nonsquareness of \(-1\) forces \(\varepsilon=1\).
The global and local groups of \(2\)-power roots of unity both
have \(2\)-rank one. This verifies the stated criterion.
The factor \(c\) is complex conjugation. The cyclotomic
character is onto \(\mathbb Z_2^\times\); after replacing a
free generator by \(c\gamma\) if necessary and taking an odd
\(\mathbb Z_2\)-power, choose
\[
                 \chi(c)=-1,\qquad \chi(\gamma)=5.
\]
The induced map on the abelianization
\(C_2\times\mathbb Z_2\) is an isomorphism onto
\(\mathbb Z_2^\times\). In particular \(H_2=\ker\chi\).

The index-two subgroup \(P_2^+=\ker(\chi\bmod4)\) is free
pro-\(2\) on \(\gamma,c\gamma c\), and hence on \(\gamma,h\),
where
\[
              h=c\gamma c\gamma^{-1},\qquad
              h_x=\gamma^xh\gamma^{-x}\quad(x\in\mathbb Z_2).
\]
For example, the semidirect product of the free pro-\(2\) group
on two letters with the involution exchanging them has the
universal property of \(C_2*\mathbb Z_2\); its index-two kernel
gives the claimed basis.

For \(r\geq1\), kill the closed normal subgroup generated by
\(\gamma^{2^r}\) in \(P_2^+\). The quotient is
\(C_{2^r}*\mathbb Z_2\). Its kernel \(H_{2,r}\) over
\(C_{2^r}\) is free pro-\(2\) on
\[
                         h_i,\qquad i\in\mathbb Z/2^r.
\]
This follows from the same universal-property argument, with
the cyclic group permuting these free generators. The killed
normal subgroups have trivial intersection: any finite
\(2\)-group quotient kills \(\gamma^{2^r}\) for all sufficiently
large \(r\). Compactness gives
\begin{equation}\label{eq-ihara-two-inverse-source}
                         H_2=\varprojlim_r H_{2,r}.
\end{equation}
The transition maps fold the free generators by reduction of
their indices. The elements \(h_x\) topologically generate
\(H_2\), since their images generate every \(H_{2,r}\).

For a finite-rank free pro-\(2\) group the integral Magnus map
sends a free generator to \(1+X_i\) and is injective.
One direct check is to reduce modulo \(2\) and evaluate in a
finite \(2\)-group algebra. Its augmentation ideal is nilpotent:
induct on the group order using a central involution \(z\) and
\((z-1)^2=0\). Substitution \(X_i\mapsto g_i-1\) is therefore
defined and recovers every finite quotient. A zero Magnus
series detects the identity in all those quotients.

In the inverse system \eqref{eq-ihara-two-inverse-source}, the
homogeneous degree-\(j\) Magnus coefficients take values in
\[
 \mathcal M_j=\varprojlim_r
        \mathbb Z_2[(\mathbb Z/2^r)^j]
              =\mathbb Z_2[[\mathbb Z_2^j]],
\]
the bounded \(\mathbb Z_2\)-valued measures on \(\mathbb Z_2^j\).
Thus there is an injective homomorphism
\begin{equation}\label{eq-ihara-two-measure-magnus}
 \Theta:H_2\longrightarrow1+\prod_{j\geq1}\mathcal M_j,
                 \qquad \Theta(h_x)=1+\delta_x.
\end{equation}
Multiplication of homogeneous measures is their ordered
external product. Every nonidentity element has a first
nonzero homogeneous coefficient.

We also need the exact finite-degree interpretation. For a
free pro-\(p\) group the Lie algebra of its closed lower central
series is the completed free \(\mathbb Z_p\)-Lie algebra on its
abelianization \cite[Theorem~2.1, author pp.~4--5]{KochKukkukLabute}.
Its Magnus degree map is the canonical inclusion of that free
Lie algebra into the tensor algebra. Induction on \(j\) gives
\[
 g\in\gamma_{n+1}(H_{2,r})
 \quad\Longleftrightarrow\quad
 \text{its Magnus coefficients in degrees \(1,\ldots,n\) vanish}.
\]
The projection \(H_2\to H_{2,r}\) sends each closed commutator
subgroup onto the corresponding one. Since
\(\gamma_{n+1}(H_2)\) is compact, intersection of its products
with the decreasing projection kernels is
\(\gamma_{n+1}(H_2)\). Passing to the inverse limit proves the
same equivalence for \eqref{eq-ihara-two-measure-magnus}.

\subsection{Separation by odd moments}

The geometric pro-\(2\) group is free of rank two. Its mod-\(2\)
Frattini quotient has trivial Galois action. For a finite
\(2\)-group \(G\), the kernel of
\(\operatorname{Aut}(G)\to\operatorname{Aut}(G/\Phi(G))\)
is a \(2\)-group: it acts freely on the set of generating
lift tuples of any fixed Frattini basis, a set of cardinality
a power of two. Characteristic finite quotients therefore
show that the outer image is pro-\(2\). Good reduction at
every odd prime makes it unramified there, as in
\cite[\S8.4, p.~27]{HM}. Hence the outer action factors
through \(P_2\).

Hain--Matsumoto's Proposition~8.3 and Theorem~8.4,
pp.~25--26 of \cite{HM}, identify the graded Lie algebra of
its rational outer-image closure and show that the
cyclotomic kernel is Zariski dense in \(\mathcal U_2\).
Brown's theorem gives the free Lie algebra on the odd
generators; the precise outer-action formulation for every
prime is \cite[\S2.1 and Theorem~2.1 with the following
paragraph, pp.~2--4]{BrownIhara}.
Choose a Levi splitting, using \cite[Lemma~3.7, p.~9]{HM},
and homogeneous lifts of the free graded generators.
The resulting map from the weight-completed free Lie algebra
is an isomorphism: it is an isomorphism on associated graded
pieces, hence on every finite weight truncation by induction,
and then on their inverse limit.

Let \(\ell_m:\mathcal U_2\to\mathbb Q_2(m)\) be the
weight-\(m\) coordinate of its abelianization and set
\(b_m=\ell_m(\rho(h))\). Conjugation by \(\gamma\) acts on
this coordinate as \(5^m\), including when its lift has a
unipotent part. Thus
\[
                         \ell_m(\rho(h_x))=b_m5^{mx}.
\]
Every \(b_m\) is nonzero. Otherwise \(\ell_m\) would vanish
on the full generating orbit \(h_x\), hence on \(H_2\);
this contradicts density and the nonzero abelian quotient
of weight \(m\).

Substitute \(Y_x=\rho(h_x)-1\) for \(\delta_x\) in
\eqref{eq-ihara-two-measure-magnus}. This substitution is
well-defined in each finite target weight truncation.
Only finitely many Magnus degrees contribute there.
Each coefficient is the integral of a bounded continuous
\(\mathbb Q_2\)-valued function on a compact power of
\(\mathbb Z_2\). Uniform approximation by locally constant
functions defines the integral, proves continuity, and
proves its multiplicativity and the required product rule.
Agreement on all \(h_x\) then proves agreement with \(\rho\)
on \(H_2\). No lattice bound uniform in the target weight
is needed.

Suppose \(g\notin\gamma_{n+1}(H_2)\), and let \(j\leq n\)
be its first nonzero Magnus degree, with coefficient
\(0\ne\mu\in\mathcal M_j\). If its image in
\(\mathcal U_{2,\leq n}\) were trivial, comparison of the
ordered word \(s_{m_1}\cdots s_{m_j}\), for independent
odd \(m_i\geq3\), would give
\begin{equation}\label{eq-ihara-two-vanishing-moments}
 \left(\prod_i b_{m_i}\right)
     \int_{\mathbb Z_2^j}\prod_i5^{m_ix_i}\,d\mu(x)=0.
\end{equation}
The smaller Magnus degrees are zero, and larger ones
have greater generator length. The nonzero constants
can be cancelled separately in every equation.

The Amice transform
\[
 A_\mu(T_1,\ldots,T_j)
       =\int_{\mathbb Z_2^j}\prod_i(1+T_i)^{x_i}\,d\mu(x)
       \in\mathbb Z_2[[T_1,\ldots,T_j]]
\]
determines \(\mu\). Its coefficients are the integrals
of products of binomial polynomials, which form the
multivariate Mahler basis of continuous functions.
Equivalently this is the defining multivariable
Iwasawa-algebra isomorphism.
Equation~\eqref{eq-ihara-two-vanishing-moments} says that
\(A_\mu\) vanishes at every tuple \(T_i=5^{m_i}-1\).
The distinct points \(5^{1+2^r}-1\), \(r\geq1\), converge
to \(4\) inside the open unit disc. On any smaller closed
disc containing these points, the bounded power series
is a restricted power series. The nonarchimedean
identity theorem makes a one-variable series with these
zeros identically zero. Fix the other variables at grid
points and apply this successively in all variables.
It follows that \(A_\mu=0\), contrary to \(\mu\ne0\).

This proves the kernel equality in
Theorem~\ref{thm-ihara-two-length}; the reverse inclusion
also follows immediately from functoriality of lower
central series. Compactness identifies the source quotient
with the target image. Its central factors are completed
free Lie modules over \(\mathbb Z_2\), so it is torsion-free.
There are at least two independent generators, and their
iterated Hall brackets prove exact class \(n\). The
Magnus map proves that the intersection of the kernels
is trivial. Finally an element in the full outer kernel
has trivial cyclotomic character, hence belongs to \(H_2\);
its induced rational action is trivial and the argument
just given makes it the identity. This completes the proof.

\begin{lemma}[Exact integral outer filtration]
\label{lem-ihara-integral-outer-filtration}
For a finite-rank free pro-\(p\) group of rank at least two,
every positive graded quotient of its lower-central outer
automorphism filtration is torsion-free over \(\mathbb Z_p\).
For the arithmetic action above, the integral outer filtration
and its rational unipotent pullback coincide in every degree.
\end{lemma}
\begin{proof}
Let \(\Pi\) be the free group, \(L_j=\gamma_j(\Pi)/\gamma_{j+1}(\Pi)\),
and \(V=L_1\).  The Lie algebra \(L\) is free over
\(\mathbb Z_p\) by \cite[Theorem~2.1]{KochKukkukLabute}.
An automorphism trivial modulo \(\gamma_{j+1}(\Pi)\)
has a Johnson class in \(\operatorname{Hom}(V,L_{j+1})\),
given by the displacement of a generator.  Commutator
identities make this additive, and its kernel is the next
automorphism-filtration term.

An outer class trivial on that quotient has such a
representative: remove a lift of its inner conjugator.
An inner conjugation lies in this automorphism-filtration
term precisely when its conjugator lies in \(\gamma_j(\Pi)\).
Otherwise its first nonzero smaller-degree Lie term would
centralize every free generator.  A positive-degree element
of a free Lie algebra cannot do so: in the free associative
algebra a series commuting with one letter has only powers
of that letter, and commutation with a second letter makes
its positive-degree part zero.

The outer graded quotient therefore embeds in
\[
 \operatorname{Hom}_{\mathbb Z_p}(V,L_{j+1})
                          /\operatorname{ad}(L_j).
\]
The adjoint map is injective modulo \(p\), by the same
free-algebra centralizer argument over \(\mathbb F_p\).
Thus its integral image is saturated and the displayed
quotient is torsion-free.

The integral and rational pullbacks agree in degree one,
where both test identity on the free abelianization.
Assume agreement through degree \(j\).
Hain--Matsumoto's Proposition~8.2, p.~25 of \cite{HM},
gives finite kernel on the map from the integral graded
quotient to its rational counterpart.  That kernel is
zero by the torsion-freeness just proved.  An element
of the next rational pullback is therefore in the next
integral term.  Induction proves equality in all degrees.
\end{proof}

\subsection{An explicit integral Newton basis}

We give the coordinate normalization needed to interpret
integral indices. The comparison with prescribed Soul\'e
characters will be stated separately.
Choose the Levi splitting so that complex conjugation
is its element \(-1\). A finite-order lift can be put in
this form by successive averaging in the rational
unipotent central quotients. Put \(a=\log\rho(h)\).
The identity \(chc=h^{-1}\) makes \(a\) a sum of odd
weight components. Write \(\rho(\gamma)=v\cdot5\).
Since \(c\gamma c=h\gamma\), the element
\(\exp(a/2)v\) is fixed by \(c\).

A \(c\)-fixed conjugation removes this element successively
in the positive even weights: in weight \(q\) the required
linear equation divides by \(5^q-1\ne0\).
Each finite weight quotient involves finitely many such
equations, and their compatible solutions define the
weight-completed conjugation. The odd components of the
new \(a\) have nonzero indecomposable coordinates by the
moment argument above. A triangular homogeneous change
of free generators therefore gives the normal form
\begin{equation}\label{eq-ihara-two-normal-form}
\begin{gathered}
 h=\exp(a),\qquad a=\sum_{m\geq3,\ m\ {\rm odd}}s_m,\qquad
 \gamma=\exp(-a/2)\cdot5,\\
 D=\operatorname{Ad}(\exp(-a/2))\tau,\qquad \tau(s_m)=5^ms_m.
\end{gathered}
\end{equation}
These are rational changes of coordinates transporting the
compact image. They do not declare the \(s_m\) integral.

Let \(F^qH_2\) be the inverse image of arithmetic weights
at least \(q\) in this realization.  By
Lemma~\ref{lem-ihara-integral-outer-filtration} this is the
integral geometric outer filtration. Put
\[
 m_i=2i+3,\quad a_i=5^{m_i},\quad
 P_i(X)=\prod_{j<i}(X-a_j),\quad
 \delta_i=P_i(a_i).
\]
The abelianization is
\(H_2^{\rm ab}=\mathbb Z_2[[\gamma-1]]\), with \([h]=1\).

\begin{proposition}[Integral generators with prescribed abelian classes]
\label{prop-ihara-two-newton}
There are elements \(g_i\in F^{m_i}H_2\), \(i\geq0\),
such that
\[
 [g_i]=P_i(\gamma),\qquad
 \operatorname{in}_{m_i}(g_i)
       =\delta_i s_{m_i}
          +\text{a Lie polynomial in lower odd weights}.
\]
They form a free pro-\(2\) basis converging to the identity.
Their leading classes freely generate the integral
arithmetic-weight graded Lie algebra, and
\[
                         v_2(\delta_i)=3i+v_2(i!).
\]
In every finite generator-length quotient the induced
graded Lie algebra is the free nilpotent
\(\mathbb Z_2\)-Lie algebra on these leading classes.
\end{proposition}

\begin{proof}
Complex conjugation acts as minus identity on all of
\(H_2^{\rm ab}\): it inverts \(h\), and
\(c\gamma c=h\gamma\), whose inner factor acts trivially
on the abelianization. Thus it negates every
\(\gamma^x[h]\).

Define actual group elements recursively by
\begin{equation}\label{eq-ihara-two-newton-recursion}
 g_0=h,\qquad
 g_{i+1}=D(g_i)g_i^{-a_i}
                  \bigl(c(g_i)g_i\bigr)^{-2a_i}.
\end{equation}
The symbols \(D\) and \(c\) here denote conjugation by the
actual arithmetic elements \(\gamma\) and \(c\). All powers
are integral group powers; no rational root is taken.

Suppose \(g_i\in F^{m_i}H_2\), and put \(m=m_i\).
Write
\[
 \log g_i=A+B+\text{weights at least }m+2,
 \qquad \deg A=m,\quad\deg B=m+1.
\]
In \eqref{eq-ihara-two-normal-form}, the inner part of \(D\)
first raises weight by three. Every BCH cross term relevant to
the product of two elements starting in weight \(m\) has weight
at least \(2m>m+1\). Thus
\[
 D(g_i)g_i^{-a_i}\in F^{m+1}H_2,\qquad
 \bigl(\log(D(g_i)g_i^{-a_i})\bigr)_{m+1}
                          =(5^{m+1}-a_i)B=4a_iB.
\]
Since \(m\) is odd, parity gives
\[
 c(g_i)g_i\in F^{m+1}H_2,\qquad
       \bigl(\log(c(g_i)g_i)\bigr)_{m+1}=2B.
\]
The exponent \(-2a_i\) in
\eqref{eq-ihara-two-newton-recursion} therefore cancels the
entire weight-\((m+1)\) component. Consequently
\(g_{i+1}\in F^{m+2}H_2\), proving the required weight
containment by induction from \(g_0=h\).

The parity correction has zero abelianization, because \(c\)
acts as minus identity on \(H_2^{\rm ab}\). Hence
\[
 [g_{i+1}]=(\gamma-a_i)[g_i],\qquad [g_i]=P_i(\gamma).
\]
In the normal form, the linear coefficient of \([h]\) at every
odd weight is one. Evaluation of the abelian class at
\(\gamma=5^{m_i}\) shows that the leading class of \(g_i\)
has coefficient \(P_i(a_i)=\delta_i\ne0\) on \(s_{m_i}\).
Every remaining term is a Lie polynomial in lower odd weights.
This proves the stated leading-class formula.

The polynomials \(P_i(1+T)\) form a compact
\(\mathbb Z_2\)-basis of \(\mathbb Z_2[[T]]\).
Indeed they tend to zero in the \((2,T)\)-adic topology
and reduce modulo \(2\) to \(T^i\). The corresponding
triangular coefficient map is an isomorphism modulo \(2\).
Lifting modulo \(2\), subtracting, dividing by \(2\),
and repeating proves surjectivity on compact modules.
The same argument makes a kernel vector divisible by
every power of \(2\), proving injectivity.

The weights of \(g_i\) tend to infinity. The faithful
rational realization of the compact group \(H_2\)
is a homeomorphism onto its image in the Hausdorff
inverse limit of finite weight quotients, so \(g_i\to1\).
The free pro-\(2\) group on this convergent sequence maps
onto \(H_2\) by the Frattini criterion. The group \(H_2\),
as a closed subgroup of the free pro-\(2\) group \(P_2^+\),
is free and hence projective. A section induces the
inverse Frattini isomorphism and has closed image, so
Frattini theory makes it onto. Thus the original map
is an isomorphism and the \(g_i\) are a free basis.

Give \(g_i-1\) Magnus weight \(m_i\). A first nonzero
weighted Magnus term is primitive and therefore is an
integral free Lie polynomial. The integral assertion
follows from the unit-triangular Hall basis in the tensor
algebra. The substitution by the leading classes of
the \(g_i\) is triangular with nonzero diagonal
\(\delta_i\), hence an automorphism over \(\mathbb Q_2\)
in every finite weight range. It cannot kill such a
first term. Thus the intrinsic weighted Magnus
filtration equals the arithmetic filtration and its
graded Lie algebra is freely generated integrally by
these leading classes.

Each odd leading class has linear part
\(\delta_i s_{m_i}\) and decomposable terms of
generator length at least three. The same triangular
substitution and its inverse preserve generator length.
After truncating that length, a nonzero leading free
nilpotent Lie polynomial still has nonzero image.
Using Theorem~\ref{thm-ihara-two-length} therefore gives
the assertion about every finite-length quotient.

Finally,
\[
 v_2(5^{m_i}-5^{m_j})
     =v_2(5^{2(i-j)}-1)=3+v_2(i-j)\quad(j<i).
\]
Summing proves \(v_2(\delta_i)=3i+v_2(i!)\).
\end{proof}

\begin{remark}[Newton coefficients and Soul\'e normalization]
\label{rem-ihara-two-soule-normalization}
The number \(\delta_i\) is the coefficient in the rational
normal form \eqref{eq-ihara-two-normal-form}. For the
geometrically normalized Soul\'e character in weight
\(m=2i+3\), the exact image is instead
\[
 \kappa_m(F^mH_2)=2(2m-6)!\,\mathbb Z_2,\qquad
 v_2\bigl(\kappa_m(F^mH_2)\bigr)=3i+v_2(i!)+1.
\]
This is \cite[Theorem~C and Remark~8.2]{GTTwo}. In that convention
\(\kappa_m=(2^{m-1}-1)(m-1)!\,d_m\), where \(d_m\)
is the geometric depth-one coefficient, and
\[
 d_m(F^mH_2)=
       2^{\,m-3-v_2((m-1)/2)}\mathbb Z_2.
\]
These maps explain the extra factor two. A Soul\'e
element means a choice attaining the maximal image
ideal of \(\kappa_m\), rather than a prescribed
rationally normalized basis vector. Every such
choice freely generates the integral graded Lie
algebra, by the cited triangular comparison.
Already at weight three the two ideals are different:
\(\delta_0=1\), while \(\kappa_3(F^3H_2)=2\mathbb Z_2\).
\end{remark}

\section{The CM elliptic question after Ishii}
\label{sec:cm}

This section identifies the arithmetic and Lie-theoretic statements
needed for the once-punctured CM elliptic curve, and proves the elementary
calculations at its two smallest split primes.
Let \(K\) be an imaginary quadratic field of class number one, let
\(\mathcal O_K\subset\operatorname{End}_K(E)\), and put \(X=E-\{O\}\).
For an ideal \(\mathfrak m\), write \(K(\mathfrak m)\) for the ray class
field of modulus \(\mathfrak m\), with no archimedean modulus. Fix a prime
\(p\geq5\) splitting as \((p)=\mathfrak p\bar{\mathfrak p}\).
Put \(K_\infty=\bigcup_nK(p^n)\), and let \(\Omega\) be the maximal
pro-\(p\) extension of \(K(p)\) unramified outside \(p\).
For \(K=\mathbb Q(\sqrt{-1})\) and \(K=\mathbb Q(\sqrt{-3})\),
Ishii's Theorem A, p.~2, equivalently Theorem 2.15, p.~12,
identifies the fixed field of the outer kernel with \(K(E[p])\Omega\)
under three hypotheses: \(p\nmid h(K(p))\), exactly two primes of
\(K(p^2)\) above \(p\), and his Conjecture 2.3, p.~7
\cite{Ishii}. The third hypothesis is a statement of freeness
for a particular arithmetic graded Lie algebra.

\subsection{The first Pollack relation and the arithmetic morphism}

Ishii's subsequent paper proves generation under the vanishing of
\(H^2_{\mathrm{\acute et}}(\mathcal O_K[1/p],\mathbb Q_p(m_1,m_2))\)
for every admissible pair \((m_1,m_2)\)
\cite[Theorem 1.2, p.~3]{IshiiLie}. Here
\(\mathbb Q_p(m_1,m_2)\) has character
\(\chi_{\mathfrak p}^{m_1}\chi_{\bar{\mathfrak p}}^{m_2}\), with
\(\chi_{\mathfrak p}\) and \(\chi_{\bar{\mathfrak p}}\) the two
characters of the CM Tate module, and admissibility means
\[
 m_1,m_2>0,\qquad m_1\equiv m_2\pmod {w_K},\qquad
 (m_1,m_2)\ne(1,1),
 \quad w_K=|\mathcal O_K^\times|.
\]
The same paper records that its former freeness conjecture fails
when \(w_K=2\), and leaves the two cases \(w_K=4,6\) open
\cite[Former Conjecture 1.8, p.~4, and Remark 1.9, p.~5]{IshiiLie};
see also \cite[Remark~2.3.1, p.~7]{Ishii}.
We give the explicit derivation calculation behind this correction.
The relation is Pollack's; its derivations and their relation with
mixed elliptic motives are discussed by Baumard and Schneps
\cite[pp.~2--3]{BaumardSchneps}.

Let \(L=\mathbb Q_p\langle a,b\rangle_{\mathrm{Lie}}\) be the free
Lie algebra on \(a,b\), realized inside the free associative algebra
\(\mathbb Q_p\langle a,b\rangle\), with bracket \([u,v]=uv-vu\).
Set \(A_j=\operatorname{ad}_a^j(b)\). For even \(k\geq2\), define
a derivation by
\[
 \epsilon_k(a)=A_k,\qquad
 \epsilon_k(b)=\sum_{j=0}^{k/2-1}(-1)^j[A_j,A_{k-1-j}].
\]
A derivation is determined by its values on \(a,b\). Its bidegree
is the increase in the numbers of occurrences of \(a,b\); thus
\(\epsilon_k\) has bidegree \((k-1,1)\).

\begin{proposition}[The first Pollack relation]\label{prop-ihara-pollack-explicit}
These derivations satisfy
\[
 [\epsilon_4,\epsilon_{10}]-3[\epsilon_6,\epsilon_8]=0.
\]
Both brackets displayed here are nonzero.
\end{proposition}
\begin{proof}
The derivation identity and
\([a,[A_i,A_j]]=[A_{i+1},A_j]+[A_i,A_{j+1}]\)
give a telescoping sum
\(\epsilon_k([a,b])=0\).
For \(n\geq1\), repeated use of the derivation identity gives
\begin{align*}
 \epsilon_k(A_n)
 ={}&\sum_{r=0}^{n-1}\binom{n}{r+1}
              [A_{k+r},A_{n-1-r}]\\
 &+\sum_{j=0}^{k/2-1}(-1)^j
      \sum_{r=0}^{n}\binom nr
              [A_{j+r},A_{k-1-j+n-r}].
\end{align*}
Indeed, differentiating each occurrence of
\(\operatorname{ad}_a\) gives
\(\sum_{i=0}^{n-1}\operatorname{ad}_a^i
[A_k,A_{n-1-i}]\). Expanding this sum by the binomial theorem
and using
\(\sum_{i=r}^{n-1}\binom ir=\binom n{r+1}\)
gives the first line. Differentiating \(b\) gives the second.

Apply this formula to the two brackets and collect the coefficients
of \([A_j,A_{13-j}]\), \(0\leq j\leq6\), using
\([A_i,A_j]=-[A_j,A_i]\). The complete table is
\[
\begin{array}{c|rrrrrrr}
j&0&1&2&3&4&5&6\\ \hline
[\epsilon_4,\epsilon_{10}](a)&0&0&-6&-33&-75&-90&-42\\
{}[\epsilon_6,\epsilon_8](a)&0&0&-2&-11&-25&-30&-14 .
\end{array}
\]
Thus the proposed difference \(D\) annihilates \(a\).
It also annihilates \([a,b]\), since every \(\epsilon_k\) does.
Consequently \([a,D(b)]=0\).

For completeness, a finite associative polynomial commuting with
\(a\) contains only powers of \(a\). After removing those powers,
choose a nonzero word having the least number of initial \(a\)'s.
In \(Pa\) the corresponding word followed by \(a\) has that same
number of initial \(a\)'s; in \(aP\) every word containing \(b\)
has strictly more. This contradicts \(aP=Pa\).
Now \(D(b)\) has three occurrences of \(b\), so \(D(b)=0\).
The associative word \(a^{11}ba^2b\) has coefficient \(6\) in
\([\epsilon_4,\epsilon_{10}](a)\), and coefficient \(2\) in the
second bracket; hence neither bracket is zero.
\end{proof}

We specify how the relation reaches the arithmetic Lie algebra.
Let \(F^nG_K\) be the kernel of the outer action on the quotient
of the geometric pro-\(p\) fundamental group by its \((n+1)\)-st
lower central subgroup, and put
\(\mathfrak g_X=\bigoplus_{n>0}F^nG_K/F^{n+1}G_K\).
Ishii identifies \(\mathfrak g_X\otimes\mathbb Q_p\) with the
graded Lie algebra of the unipotent Galois image
\cite[Lemma 3.6, p.~14]{IshiiLie}. This gives an injection into
the outer derivations of \(L\) preserving the boundary class.
The boundary is \(z=[a,b]\), after the symplectic choice of free
generators. \cite[Proposition 3.3(4), pp.~12--14]{IshiiLie} gives the
specific quotient map
\[
 \operatorname{Der}^{*}(L)/\mathbb Q_p\operatorname{ad}_z
       \ \xrightarrow{\ \sim\ }\ \operatorname{OutDer}^{*}(L).
\]
Here positive-degree derivations in \(\operatorname{Der}^{*}(L)\)
annihilate \(z\); the displayed kernel has bidegree \((1,1)\).
Therefore the quotient map is an isomorphism on each of the
bidegrees \((3,1),(5,1),(7,1),(9,1),(12,2)\) used below.

In bidegree \((m,1)\), a derivation annihilating \(z\) is a scalar
multiple of \(\epsilon_{m+1}\). Its value on \(a\) lies in the
one-dimensional Lie space spanned by \(A_{m+1}\): every bracket
with just one \(b\) is, by induction on its length, a multiple of
this iterated bracket. Subtract the corresponding multiple of
\(\epsilon_{m+1}\). The resulting derivation kills \(a\) and \(z\),
so it kills \(b\) by the centralizer argument above. This proves
the asserted one-dimensionality without choosing an arithmetic
normalization.

When \(w_K=2\), all four bidegrees \((3,1),(5,1),(7,1),(9,1)\)
are admissible. Write the images of four proposed nonzero generators
as \(c_m\epsilon_{m+1}\), with \(c_m\in\mathbb Q_p^\times\).
The relation then becomes
\[
 c_5c_7[\sigma_{(3,1)},\sigma_{(9,1)}]
 -3c_3c_9[\sigma_{(5,1)},\sigma_{(7,1)}]=0.
\]
The two commutators are linearly independent in the free Lie algebra
on the proposed generators: in its associative realization they
involve four distinct words. The injective arithmetic derivation
map therefore contradicts the proposed freeness. A vanishing
generator would already contradict that proposal.
For \(K=\mathbb Q(i)\) and \(\mathbb Q(\sqrt{-3})\), the index
\((3,1)\) is excluded by \(m_1\equiv m_2\pmod {w_K}\).
The calculation above gives no freeness proof in these two cases.

\subsection{Complex conjugation in the two-variable module}

Let \(\Gamma=\operatorname{Gal}(K_\infty/K(p))\simeq\mathbb Z_p^2\).
Complex conjugation interchanges its two local unit directions.
Choose generators \(\gamma_1,\gamma_2\) with
\(c\gamma_1c^{-1}=\gamma_2\), and identify
\[
 R=\mathbb Z_p[[\Gamma]]
   =\mathbb Z_p[[S,T]],\qquad S=\gamma_1-1,\quad T=\gamma_2-1 .
\]
For a module with the arithmetic conjugation action, the identity
is \(c(rm)=c(r)c(m)\), where \(c(S)=T\) and \(c(T)=S\).
The following calculation specifies the coefficient ring on which
the fixed subgroup is a module.

\begin{proposition}\label{prop-ihara-cm-plus}
Let \(M\) be a finitely generated compact \(R\)-module with a
continuous semilinear involution \(c\). Write \(M^+=\ker(c-1)\).
For \(m\in M^+\),
\[
 Sm\in M^+\quad\Longleftrightarrow\quad(S-T)m=0 .
\]
Consequently \(M^+\) is an \(R\)-submodule exactly when
\((S-T)M^+=0\). It is always a module over
\[
 R^c=\mathbb Z_p[[x,y^2]],\qquad
 x=(S+T)/2,\quad y=(S-T)/2 .
\]
When \(M^+\) is finite, \((S-T)M[1/p]=0\).
\end{proposition}
\begin{proof}
For \(cm=m\), semilinearity gives \(c(Sm)=Tm\). This proves
the first equivalence and the necessity of the second assertion.
Under the stated annihilation, multiplication by both \(S\) and
\(T\) preserves \(M^+\). It follows first for polynomials and then
by compactness and continuity for every element of \(R\).
Since \(p\) is odd, the change of variables \(S=x+y,T=x-y\) is
invertible over \(\mathbb Z_p\). The involution fixes \(x\) and
negates \(y\). A series is fixed exactly when its coefficients of
odd powers of \(y\) vanish. This proves the formula for \(R^c\),
and semilinearity proves its action on \(M^+\).

The two continuous projectors \((1+c)/2\) and \((1-c)/2\) give
the direct sum of the fixed and anti-fixed \(\mathbb Z_p\)-modules.
After inverting \(p\), finiteness kills the first summand.
Thus \(c=-1\) on \(M[1/p]\). Applying semilinearity to \(Sm\)
now gives \(-Sm=-Tm\), which proves the last assertion.
\end{proof}

This proposition identifies a precise arithmetic issue in formulating
the desired finiteness hypothesis. For example, \(R\) with its swapping
involution has \(1\in R^c\) but \(S\notin R^c\).
The module
\[
 M=\bigl(R/(S-T)\bigr)^{\oplus2},\qquad c(m)=-m,
\]
has \(M^+=0\); its action is semilinear because \(S=T\) in the
quotient. Nevertheless \(M[1/p]\) requires two generators at
the maximal ideal \((S,T)\) of \(R[1/p]\), since the quotient by
that ideal has dimension two over \(\mathbb Q_p\).
These are explicit module computations; they establish no occurrence
of either example as an arithmetic class-group module.

A second calculation isolates the information omitted by
characteristic ideals. Put
\[
 M_1=R/(S),\qquad
 M_2=R/(S)\oplus R/(S,T).
\]
Projection onto the first summand has kernel \(R/(S,T)\).
This kernel vanishes at every height-one prime of \(R\):
no such prime contains both \(S\) and \(T\), and either variable
annihilates the kernel. Thus \(M_1\) and \(M_2\) have the same
characteristic ideal \((S)\). After inverting \(p\), localization
at \((S,T)\) gives residue dimensions one and two, respectively;
the second module is noncyclic. Rubin's main conjecture computes
characteristic ideals of the relevant one-prime-ramified modules
in terms of elliptic units and Katz's \(p\)-adic \(L\)-functions
\cite{Rubin1991}. Applying that equality to the sought cyclicity
argument requires arithmetic control of the kernel illustrated
by this calculation.

\subsection{The full elliptic-unit radical for arbitrary split primes}
\label{subsec:cm-elliptic-radical}

This subsection requires only that \(K\) be an imaginary quadratic field
of class number one, that \(p\geq5\) split as
\((p)=\mathfrak p\bar{\mathfrak p}=(\pi)(\bar\pi)\), and that
\(E/K\) have complex multiplication by \(O_K\).
Put \(X=E-\{O\}\), \(L_n=K(p^n)\), and
\(L_\infty=\bigcup_{n\geq1}L_n\).
Let \(\Omega\) be the maximal pro-\(p\) extension of \(L_1\)
unramified outside \(p\), and set
\[
 H=\operatorname{Gal}(\Omega/L_\infty),\qquad A=H^{\mathrm{ab}}.
\]
All fields are taken inside the fixed algebraic closure.
Write \(\rho\) for the actual outer action of \(G_K\) on
\(\pi_1^{(p)}(X_{\bar K})\).
\cite[Proposition 2.13, p.~11]{Ishii} gives a field
\(\Omega^*\subseteq\Omega\) and the exact identity
\begin{equation}\label{eq:cm-radical-outer-field}
 \bar K^{\ker\rho}=K(E[p])\Omega^*,\qquad
 [K(E[p]):L_1]\ \text{prime to }p.
\end{equation}
The field \(L_\infty\) contains \(\mu_{p^\infty}\).
Also \(K(E[p^\infty])=K(E[p])L_\infty\), so
\(L_\infty\subseteq\Omega^*\) by intersecting with \(\Omega\).

Let \(C(L_n)\) be Rubin's elliptic-unit group, with the convention of
\cite[Definition 2.2, p.~8]{IshiiSoule}: it contains \(\mu(L_n)\)
and the appropriate Galois augmentation differences of theta values.
The convention using suitable twelfth roots gives the same
\(p\)-power radical because \(12\) is prime to \(p\).
Define the full radical field
\begin{equation}\label{eq:cm-full-radical}
 L_{\mathrm{ell}}=
 L_\infty\bigl(c^{1/p^r}:c\in C(L_n),\ n,r\geq1\bigr).
\end{equation}
It does not depend on choices of roots, since
\(\mu_{p^\infty}\subseteq L_\infty\).

\begin{proposition}\label{prop-ihara-cm-full-radical}
With the preceding definitions,
\[
             L_{\mathrm{ell}}\subseteq\Omega^*.
\]
Thus the actual outer kernel fixes every \(p\)-power root of every
Rubin elliptic unit in every finite ray layer \(L_n\).
This assertion holds for every split \(p\geq5\) and every such \(K,E\).
\end{proposition}

\begin{proof}
We give finite-level Kummer values throughout the argument.
Choose a \(p\)-compatible CM basis
\(\omega_{1,n}\in E[\mathfrak p^n]\),
\(\omega_{2,n}\in E[\bar{\mathfrak p}^n]\), and compatible
roots of unity \(\zeta_{p^r}\).
For a \(p\)-unit \(u\in L_\infty^\times\), all its \(p\)-power roots
belong to \(\Omega\).
Indeed, \(u\) belongs to a finite layer; after adjoining a sufficiently
large finite ray layer containing \(\mu_{p^r}\), its Kummer extension
has \(p\)-power degree and is unramified outside \(p\).
The normal closure over \(L_1\) is still a finite \(p\)-extension,
by taking all conjugate Kummer generators over a finite ray layer.
It is therefore contained in \(\Omega\).
For \(g\in H\), define \(k_u(g)\in\mathbb Z_p\) by
\[
 \frac{g(u^{1/p^r})}{u^{1/p^r}}
             =\zeta_{p^r}^{\,k_u(g)\bmod p^r}\quad(r\geq1).
\]
This value is independent of compatible root choices.
Moreover \(k_{uv}(g)=k_u(g)+k_v(g)\).
In particular \(k_u(g)=0\) means that \(g\) fixes every
\(p\)-power root of the specific finite-level element \(u\).

Put \(w=|O_K^\times|\) and
\[
 I=\{(m_1,m_2)\in\mathbb Z_{\geq1}^2-\{(1,1)\}:
                      m_1\equiv m_2\pmod w\}.
\]
The elliptic Soul\'e characters \(\kappa_{\boldsymbol m}\),
\(\boldsymbol m\in I\), factor through \(A\)
by \cite[Lemma 4.1, p.~16]{IshiiSoule}.
Their relation with \(\rho\) is given by the following explicit
composition, as in
\cite[Definition 2.5 and Theorem 2.6, p.~9]{Ishii}:
\[
 G_{K(E[p^\infty])}
 \xrightarrow{\rho}F^3\Gamma_{1,1}
 \xrightarrow[\sim]{\text{boundary-preserving lift}}
 F^3\Gamma_{1,1}^{\dagger}
 \longrightarrow\Psi_1^\dagger
 \xrightarrow[\sim]{H}
       \mathbb Z_p[[T_1,T_2]](1).
\]
The middle projection is induced by the maximal metabelian quotient
of the geometric fundamental group.
This composition is \(\alpha_{1,1}\), whose coefficient formula is
\begin{equation}\label{eq:cm-radical-geometric-moments}
 \alpha_{1,1}(g)=
 \sum_{\substack{r,s\geq0\\ r+s\geq2\ {\rm even}}}
 \frac{\kappa_{(r+1,s+1)}(g)}
      {(1-p^{r+s})\,r!\,s!}\,U_1^rU_2^s,\qquad
 U_i=\log(1+T_i).
\end{equation}
Consequently every element of \(\ker\rho\) has
\(\kappa_{\boldsymbol m}=0\) for every \(\boldsymbol m\in I\).
We now prove a stronger intermediate statement: every \(g\in H\)
with all these character values zero fixes \(L_{\mathrm{ell}}\).

Fix a nontrivial ideal \(\mathfrak a\) prime to \(6p\).
Let \(\theta_{\mathfrak a}\) be the rational function of
\cite[Definition 2.1, p.~7]{IshiiSoule}.
For nonzero \(p\)-power torsion \(P\), its value is a \(p\)-unit
in the ray field of the conductor of \(P\).
It is exactly invariant under \(O_K^\times=\operatorname{Aut}(E)\).
The distribution and reciprocity formulas used below are
\cite[Propositions 2.1--2.2, p.~7]{IshiiSoule}.
For
\[
             Y=\mathbb Z_p^2-p\mathbb Z_p^2,
\]
define a measure on each primitive residue cylinder by
\begin{equation}\label{eq:cm-cylinder-kummer}
 \mu_{\mathfrak a,g}\bigl((a,b)+p^n\mathbb Z_p^2\bigr)
   =k_{\theta_{\mathfrak a}(a\omega_{1,n}+b\omega_{2,n})}(g),
 \qquad p\nmid\gcd(a,b).
\end{equation}
These are exact \(\mathbb Z_p\)-values.
The \(p^2\) refinements at level \(n+1\) correspond to all
\([p]\)-preimages of \(a\omega_{1,n}+b\omega_{2,n}\).
The distribution identity
\[
  \prod_{\nu\in E[p]}\theta_{\mathfrak a}(Q+\nu)
                       =\theta_{\mathfrak a}(pQ)
\]
therefore proves finite additivity under refinement.
Every cylinder value lies in \(\mathbb Z_p\), so this defines a bounded
\(\mathbb Z_p\)-valued measure on \(Y\).

The exact finite-level identity
\cite[Lemma 3.1, p.~11]{IshiiSoule} is
\begin{equation}\label{eq:cm-primitive-moment-identity}
 \epsilon_{\boldsymbol m,n}^{
       N\mathfrak a-\chi^{\boldsymbol1-\boldsymbol m}
                                      (\sigma_{\mathfrak a})}
 =\prod_{\substack{0\leq a,b<p^n\\p\nmid\gcd(a,b)}}
 \theta_{\mathfrak a}(a\omega_{1,n}+b\omega_{2,n})^{
                            a^{m_1-1}b^{m_2-1}}
 \quad\text{in }L_\infty^\times/L_\infty^{\times p^n}.
\end{equation}
By definition the \(p^n\)-Kummer character of
\(\epsilon_{\boldsymbol m,n}\) is
\(\kappa_{\boldsymbol m}\bmod p^n\).
This formula applies also to \(m_1=1\) or \(m_2=1\), with
\(0^0=1\); thus it includes the two axes.
Since a polynomial is constant modulo \(p^n\) on the cylinders
of level \(n\), taking Kummer values in
\eqref{eq:cm-primitive-moment-identity} for all \(n\) gives
\begin{equation}\label{eq:cm-primitive-moment-value}
 \int_Y x^r y^s\,d\mu_{\mathfrak a,g}
 =\bigl(N\mathfrak a-\chi^{(-r,-s)}
                          (\sigma_{\mathfrak a})\bigr)
                  \kappa_{(r+1,s+1)}(g)
\end{equation}
whenever \(r,s\geq0\), \(r+s>0\), and \(r\equiv s\pmod w\).
These moments vanish by our choice of \(g\).

For \(\varepsilon\in O_K^\times\), the action on \(Y\) is
\[
 (x,y)\longmapsto
        \bigl(\iota_{\mathfrak p}(\varepsilon)x,
              \iota_{\bar{\mathfrak p}}(\varepsilon)y\bigr).
\]
Here the two unit eigenvalues are inverse roots of unity.
The exact invariance of \(\theta_{\mathfrak a}\) makes
\(\mu_{\mathfrak a,g}\) invariant under this action.
When \(r-s\) is not divisible by \(w\), averaging over this finite
unit group makes the moment of \(x^ry^s\) vanish.
Consequently all nonconstant monomial moments vanish.
The constant is recovered without deleting either axis.
For \(N_j=(p-1)p^j\), the function \(z^{N_j}\) converges uniformly
on \(\mathbb Z_p\) to the indicator of \(\mathbb Z_p^\times\).
Hence
\[
             x^{N_j}+y^{N_j}-x^{N_j}y^{N_j}
                         \longrightarrow1\quad\text{uniformly on }Y.
\]
All three integrals vanish, and so the constant moment vanishes.
Polynomial functions over \(\mathbb Q_p\) are uniformly dense in
continuous \(\mathbb Q_p\)-valued functions on \(Y\):
extend a continuous function by zero to the clopen complement in
\(\mathbb Z_p^2\) and use its two-variable Mahler expansion.
Boundedness now gives \(\mu_{\mathfrak a,g}=0\).
In view of \eqref{eq:cm-cylinder-kummer}, \(g\) fixes every \(p\)-power
root of every \(\theta_{\mathfrak a}(P)\) for
\((\mathfrak a,6p)=1\) and every nonzero \(p\)-power torsion point
\(P\).

We next treat exactly the additional auxiliary ideals allowed on
an axis. Suppose \((\mathfrak a,6\mathfrak p)=1\), allowing
\(\bar{\mathfrak p}\mid\mathfrak a\), and let \(P\) be a
nonzero \(\mathfrak p\)-primary point killed by \(p^n\).
Choose
\[
        c=1+6p^nN\mathfrak a,\qquad \mathfrak b=(c).
\]
Then \(\mathfrak b\) is prime to \(6p\mathfrak a\),
\(c>1\), and \(cP=P\).
For a generator \(\alpha\) of \(\mathfrak a\),
\cite[Lemma 2.4, p.~7]{IshiiSoule} gives
\[
 \frac{\theta_{\mathfrak b}(P)^{N\mathfrak a}}
      {\theta_{\mathfrak b}(\alpha P)}
 =
 \frac{\theta_{\mathfrak a}(P)^{c^2}}
      {\theta_{\mathfrak a}(cP)}.
\]
All four terms are defined; \(\alpha P\) is still nonzero.
The preceding measure argument kills the Kummer values of both
\(\theta_{\mathfrak b}\)-terms. Since \(cP=P\), it follows that
\begin{equation}\label{eq:cm-auxiliary-axis}
                  (c^2-1)k_{\theta_{\mathfrak a}(P)}(g)=0.
\end{equation}
The nonzero integer \(c^2-1\) acts injectively on
\(\mathbb Z_p\), so the remaining Kummer value is zero.
No unit condition or inverse bound for this scalar is needed.
The same argument with \(\mathfrak p,\bar{\mathfrak p}\)
interchanged handles the other axis.

Finally, \cite[Proposition 2.9, pp.~9--10]{IshiiSoule} gives all
generators of \(C(L_n)\): roots of unity and the
\(\sigma-1\) differences, \(\sigma\in\operatorname{Gal}(L_n/K)\),
of
\[
 \begin{array}{c|c}
 \text{theta value}&\text{allowed auxiliary ideal}\\ \hline
 \theta_{\mathfrak a}(\omega_{1,n}+\omega_{2,n})
                       &(\mathfrak a,6p)=1\\
 \theta_{\mathfrak a}(\omega_{1,n})
                       &(\mathfrak a,6\mathfrak p)=1\\
 \theta_{\mathfrak a}(\omega_{2,n})
                       &(\mathfrak a,6\bar{\mathfrak p})=1 .
 \end{array}
\]
All conjugate values were included in the preceding cylinder
arguments.
Every root of unity in \(L_\infty\) has all its \(p\)-power roots
in \(L_\infty\): the \(p\)-primary part lies in
\(\mu_{p^\infty}\), and raising to \(p\) is invertible on the
prime-to-\(p\) part.
We have therefore proved
\begin{equation}\label{eq:cm-radical-kernel-inclusion}
 \bigcap_{\boldsymbol m\in I}\ker\kappa_{\boldsymbol m}
        \subseteq
 \ker\!\left(H\longrightarrow
                  \operatorname{Gal}(L_{\mathrm{ell}}/L_\infty)\right).
\end{equation}

In particular every element of the absolute outer kernel fixes
\(L_{\mathrm{ell}}\), by
\eqref{eq:cm-radical-geometric-moments}.
Thus \(L_{\mathrm{ell}}\subseteq K(E[p])\Omega^*\).
On the other hand \(L_{\mathrm{ell}}\subseteq\Omega\) by the
finite Kummer-extension argument at the start of the proof.
Since \(K(E[p])/L_1\) has prime-to-\(p\) degree while
\(\Omega/\Omega^*\) is pro-\(p\),
\[
                 \Omega\cap K(E[p])\Omega^*=\Omega^*.
\]
This exact intersection proves the desired inclusion.
\end{proof}

\begin{corollary}\label{cor-ihara-cm-radical-joint-kernel}
Put \(\bar A=\operatorname{Gal}(L_{\mathrm{ell}}/L_\infty)\),
with its canonical quotient map \(A\to\bar A\).
Then
\[
 \bigcap_{\boldsymbol m\in I}\ker
       (\kappa_{\boldsymbol m}:A\longrightarrow
                           \mathbb Z_p(\boldsymbol m))
                         =\ker(A\longrightarrow\bar A).
\]
In particular the geometric elliptic Soul\'e characters factor
through, and jointly separate, this full radical quotient.
\end{corollary}

\begin{proof}
One containment is \eqref{eq:cm-radical-kernel-inclusion}.
For the other, let \(g\in H\) fix \(L_{\mathrm{ell}}\).
For a fixed auxiliary ideal \((\mathfrak a,6p)=1\), the value
\(u_n=\theta_{\mathfrak a}(\omega_{1,n}+\omega_{2,n})\)
is a global unit in \(L_n\).
Writing \(d_n=[L_n:K]\), the identity
\[
 u_n^{d_n}
  =N_{L_n/K}(u_n)
       \prod_{\tau\in\operatorname{Gal}(L_n/K)}
                                (u_n^{\tau-1})^{-1}
                         \in C(L_n)
\]
holds because the norm is a global unit of the imaginary
quadratic field \(K\), hence a root of unity.
Thus \(d_n k_{u_n}(g)=0\) in the torsionfree group
\(\mathbb Z_p\), and \(k_{u_n}(g)=0\).
This applies to all conjugates of \(u_n\).

Let \(\kappa_{\boldsymbol m,\mathfrak a}\) denote the moment
character of the norm-compatible mixed-unit system \((u_n)_n\).
Its explicit reduction modulo \(p^n\) is the Kummer character of
\[
 \prod_{\tau\in\operatorname{Gal}(L_n/K)}
             \tau(u_n)^{\chi^{\boldsymbol m-\boldsymbol1}(\tau)}
\]
by \cite[Lemma 4.2, p.~17]{IshiiSoule}.
Consequently \(\kappa_{\boldsymbol m,\mathfrak a}(g)=0\).
The exact comparison
\cite[Proposition 4.3, pp.~17--18]{IshiiSoule} is
\begin{equation}\label{eq:cm-radical-reverse-scalar}
 w\left(\frac1{1-\iota^{\boldsymbol m-\boldsymbol1}(\pi)}
       +\frac1{1-\iota^{\boldsymbol m-\boldsymbol1}(\bar\pi)}
       -1\right)\kappa_{\boldsymbol m,\mathfrak a}
  =\bigl(N\mathfrak a-
           \chi^{\boldsymbol1-\boldsymbol m}(\sigma_{\mathfrak a})
    \bigr)\kappa_{\boldsymbol m}.
\end{equation}
Here
\(\iota^{(r,s)}(\alpha)=
 \iota_{\mathfrak p}(\alpha)^r
 \iota_{\bar{\mathfrak p}}(\alpha)^s\).
Both denominators are nonzero:
the corresponding algebraic numbers have complex absolute value
\(p^{(m_1+m_2-2)/2}>1\).
Choose \(\mathfrak a=(c)\) with a rational integer \(c>1\)
prime to \(6p\).
The ambiguity of the CM reciprocity action by an element of
\(O_K^\times\) disappears because
\(m_1-m_2\equiv0\pmod w\).
The scalar on the right of
\eqref{eq:cm-radical-reverse-scalar} is therefore exactly
\[
                 c^2-c^{\,2-m_1-m_2}\ne0.
\]
Equation \eqref{eq:cm-radical-reverse-scalar} now implies
\(\kappa_{\boldsymbol m}(g)=0\) for every
\(\boldsymbol m\in I\).
This proves the reverse containment.
\end{proof}

The proposition uses no assertion that an individual character is
nonzero or surjective.  Its conclusion identifies a specific
abelian quotient of \(H\) through an exact radical construction.
The further map from this quotient to a proposed presentation by
free Iwasawa summands is the additional module-theoretic step
discussed in \cite[Remark 4.9.1, p.~24]{IshiiThree}; no such
presentation is inferred here.

\subsection{Finite conjugation-fixed class modules and source-group freeness}
\label{subsec:cm-finite-plus}

Continue with \(K,p,L_n,L_\infty,\Omega,H,A\) from
Subsection~\ref{subsec:cm-elliptic-radical}.
Complex conjugation is denoted by \(c\).
Put
\[
 \mathcal X_2=\varprojlim_n\operatorname{Cl}(L_n)[p^\infty],
 \qquad
 \mathcal J_2=\varinjlim_n\operatorname{Cl}(L_n)[p^\infty],
\]
where the first transition maps are ideal norms and the second
are extension of ideals.
The finite-level class groups here are the full class groups.
Let \(\mathcal X_2^+=(1+c)\mathcal X_2/2\), considered as a compact
\(\mathbb Z_p\)-module.
This definition does not assume that the fixed subgroup is stable
under the two-variable Iwasawa algebra.
Write
\[
 G=\operatorname{Gal}(L_\infty/K),\quad
 \Gamma=\operatorname{Gal}(L_\infty/L_1)\cong\mathbb Z_p^2,\quad
 L_{\mathrm c}=L_1(\mu_{p^\infty}),\quad
 \Gamma_{\mathrm a}=\operatorname{Gal}(L_\infty/L_{\mathrm c})
                   \cong\mathbb Z_p .
\]
Ray reciprocity identifies
\[
 G=\bigl(\mathbb Z_p^\times\times\mathbb Z_p^\times\bigr)/O_K^\times,
 \qquad
 c(x,y)c^{-1}=(y,x),\qquad
 \chi_{\mathrm{cyc}}(x,y)=xy.
\]
The embedded \(O_K^\times\) has the form
\((\varepsilon,\varepsilon^{-1})\).
Thus \(G/\langle g(g^c)^{-1}:g\in G\rangle\) is precisely the
cyclotomic quotient \(\mathbb Z_p^\times\), and
\(\Gamma_{\mathrm a}\) is its pro-\(p\) kernel.

\begin{lemma}\label{lem-ihara-cm-full-class-kummer}
Let
\[
 \mathcal U_\infty=O_{L_\infty}^{\times}
       =\bigcup_n O_{L_n}^{\times},\qquad
 L_{\mathrm u}=L_\infty(u^{1/p^r}:
                         u\in\mathcal U_\infty,\ r\geq1).
\]
There is a \(G\)- and \(c\)-equivariant exact sequence
\begin{equation}\label{eq:cm-full-class-kummer}
 0\longrightarrow
 \mathcal U_\infty\otimes_{\mathbb Z}\mathbb Q_p/\mathbb Z_p
 \longrightarrow
 B:=\operatorname{Hom}_{\mathrm{cont}}(A,\mu_{p^\infty})
 \xrightarrow{\vartheta}\mathcal J_2
 \longrightarrow0 .
\end{equation}
Consequently the restriction map has kernel
\begin{equation}\label{eq:cm-unit-annihilator}
 N_{\mathrm u}:=
 \ker\!\left(A\longrightarrow
            \operatorname{Gal}(L_{\mathrm u}/L_\infty)\right)
 \cong\operatorname{Hom}(\mathcal J_2,\mu_{p^\infty}).
\end{equation}
\end{lemma}

\begin{proof}
We spell out \(\vartheta\); this also proves that the right-hand term
is the full direct-limit class group.
The same construction for a cyclotomic tower is
\cite[Proposition 3.3.9 and Corollary 3.3.14]{SharifiIwasawaNotes}.
Its valuation proof applies to the present tower because it
contains the cyclotomic tower.

Represent a finite-order character in \(B\) by a Kummer class
\(u\in L_\infty^\times/L_\infty^{\times p^r}\).
At every prime outside \(p\), its valuation is divisible by \(p^r\),
because the corresponding Kummer extension is unramified there.
Pass to a finite ray layer containing \(u\) and sufficiently high
in the cyclotomic direction that all valuations at primes over
\(p\) are divisible by \(p^r\) as well.
This is possible since their ramification indices grow without
bound.
At that layer there is a unique fractional ideal \(\mathfrak b\)
with
\[
                         (u)=\mathfrak b^{p^r}.
\]
Set \(\vartheta(u)=[\mathfrak b]\in\mathcal J_2\).
Replacing \(u\) by \(uv^{p^r}\) changes \(\mathfrak b\) by
the principal ideal \((v)\); going to a higher layer extends
\(\mathfrak b\).
Representing the same character at exponent \(p^{r+1}\) replaces
\(u\) by \(u^p\) and leaves \(\mathfrak b\) unchanged.
Thus the map is well defined and equivariant.

Every \(p^r\)-torsion ideal class at a finite layer has a
representative \(\mathfrak b\) with
\(\mathfrak b^{p^r}=(u)\); the associated Kummer extension is
unramified outside \(p\).
This proves surjectivity.
The class \([\mathfrak b]\) dies in the direct limit exactly when,
at a higher finite layer, \(\mathfrak b=(v)\).
Then \(uv^{-p^r}\) is a global unit.
This proves the asserted kernel.
The left Kummer map is injective because a \(p^r\)-th root of a
global unit, whenever it belongs to \(L_\infty\), is again a global
unit.
Taking the Pontryagin dual with values in \(\mu_{p^\infty}\)
gives \eqref{eq:cm-unit-annihilator}.
This duality carries a Tate twist: \(c\) acts by \(-1\)
on \(\mu_{p^\infty}\).
\end{proof}

\begin{lemma}\label{lem-ihara-cm-anticyclotomic-invariants}
Without a class-group finiteness assumption, one has
\[
 A^{\Gamma_{\mathrm a}}=0,\qquad
 H^2(H,\mathbb Q_p/\mathbb Z_p)=0 .
\]
\end{lemma}

\begin{proof}
Put \(H_{\mathrm c}=\operatorname{Gal}(\Omega/L_{\mathrm c})\).
These are the full maximal pro-\(p\) Galois groups unramified outside
\(p\) of their indicated infinite base fields.
To check the comparison, a finite Galois \(p\)-extension over either
infinite field descends to a finite subfield of that base,
which is a \(p\)-extension of \(L_1\).
After increasing that finite subfield, take the descended
Galois \(p\)-extension and adjoin all its conjugates over \(L_1\);
the resulting normal closure has \(p\)-power degree and is
unramified outside \(p\), and therefore belongs to \(\Omega\).
Thus we have the exact sequence of arithmetic groups
\begin{equation}\label{eq:cm-anticyclotomic-group-extension}
 1\longrightarrow H\longrightarrow H_{\mathrm c}
                 \longrightarrow\Gamma_{\mathrm a}
                 \longrightarrow1 .
\end{equation}

Iwasawa's theorem on weak Leopoldt for a cyclotomic
\(\mathbb Z_p\)-extension gives
\[
 H^2(H_{\mathrm c},\mathbb Q_p/\mathbb Z_p)=0;
\]
see \cite[Remark 4.3, author version p.~26]{VenjakobIwasawa},
which explicitly states the result for every number field and
refers to its cohomological formulation.
This theorem concerns the trivial coefficient
\(\mathbb Q_p/\mathbb Z_p\).
If it is formulated first for the full \(S\)-ramified Galois
group, its inflation to the maximal pro-\(p\) quotient in degree
two is injective.
Indeed, an invariant nonzero homomorphism from the kernel of
the maximal pro-\(p\) quotient to \(\mathbb F_p\) would produce
a larger pro-\(p\) quotient; the same assertion for
\(\mathbb Q_p/\mathbb Z_p\) follows by taking a nonzero
order-\(p\) multiple.
The five-term sequence proves the required injectivity.

Let \(M=H^1(H,\mathbb Q_p/\mathbb Z_p)=A^\vee\).
Since \(\operatorname{cd}_p(\Gamma_{\mathrm a})=1\),
Hochschild--Serre for
\eqref{eq:cm-anticyclotomic-group-extension} gives
\begin{equation}\label{eq:cm-anticyclotomic-HS}
 0\longrightarrow H^1(\Gamma_{\mathrm a},M)
 \longrightarrow H^2(H_{\mathrm c},\mathbb Q_p/\mathbb Z_p)
 \longrightarrow
 H^2(H,\mathbb Q_p/\mathbb Z_p)^{\Gamma_{\mathrm a}}
 \longrightarrow0 .
\end{equation}
For a generator \(\gamma\) of \(\Gamma_{\mathrm a}\),
\[
 H^1(\Gamma_{\mathrm a},M)=M/(\gamma-1)M,
 \qquad
 \bigl(M/(\gamma-1)M\bigr)^\vee=A^{\Gamma_{\mathrm a}}.
\]
The first vanishing follows.
Equation \eqref{eq:cm-anticyclotomic-HS} also makes the
\(\Gamma_{\mathrm a}\)-invariants of the indicated \(H^2(H,-)\)
zero.
A nonzero discrete \(p\)-primary module under a pro-\(p\) group
always has nonzero invariants: choose a nonzero element of order
\(p\), take the finite-dimensional span of its finite orbit,
and use the nonzero fixed subspace of a finite \(p\)-group
acting on a nonzero \(\mathbb F_p\)-space.
Thus \(H^2(H,\mathbb Q_p/\mathbb Z_p)=0\) as well.
No freeness of \(H\) was used.
\end{proof}

\begin{proposition}\label{prop-ihara-cm-finite-plus-free}
For the preceding CM ray tower, suppose that the explicitly
defined group \(\mathcal X_2^+\) is finite.
Then
\[
 \mathcal J_2=0,\qquad
 \operatorname{Gal}(L_{\mathrm u}/L_\infty)=A,
 \qquad H\text{ is a free pro-}p\text{ group}.
\]
In particular every finite-layer \(p\)-primary ideal class becomes principal
at some higher ray layer, and the maximal abelian subextension
of \(\Omega/L_\infty\) is generated by \(p\)-power roots of
global units.
\end{proposition}

\begin{proof}
First, every norm
\[
 \operatorname{Cl}(L_{n+1})[p^\infty]
           \longrightarrow\operatorname{Cl}(L_n)[p^\infty]
\]
is surjective.
Ray reciprocity identifies
\(\operatorname{Gal}(L_{n+1}/L_n)\) with the product of the
two principal-unit quotients, each of order \(p\).
The inertia at \(\mathfrak p\) contains the first factor and
the inertia at \(\bar{\mathfrak p}\) contains the second.
Hence \(L_{n+1}/L_n\) has no nontrivial everywhere-unramified
subextension.
By the Artin reciprocity description of the image of the ideal
norm, this is exactly the required surjectivity on class groups.
The same holds for all composite norm maps.
All maps commute with \(c\); averaging by \((1+c)/2\) proves
surjectivity on their fixed subgroups.

It follows that \(\mathcal X_2^+\) surjects onto every
\(\operatorname{Cl}(L_n)[p^\infty]^+\).
Since \(\mathcal X_2^+\) is finite, their orders are eventually
constant, and for all sufficiently large \(m\geq n\) the norm
\[
 N_{m/n}:\operatorname{Cl}(L_m)[p^\infty]^+
                       \xrightarrow{\sim}
                         \operatorname{Cl}(L_n)[p^\infty]^+
\]
is an isomorphism.
Let \(j_{m/n}\) be extension of ideals.
The exact identity
\[
                  N_{m/n}j_{m/n}=[L_m:L_n]
                               =p^{2(m-n)}
\]
holds on \(\operatorname{Cl}(L_n)\).
For fixed sufficiently large \(n\), this multiplication kills
the finite group \(\operatorname{Cl}(L_n)[p^\infty]^+\) when
\(m\) is sufficiently large.
Injectivity of \(N_{m/n}\) on the plus subgroup then gives
\(j_{m/n}=0\) there.
Consequently
\begin{equation}\label{eq:cm-direct-limit-plus-zero}
                         \mathcal J_2^+=0.
\end{equation}
This argument uses the exact norm and extension maps and does not
regard a plus subgroup as a two-variable Iwasawa submodule.

By \eqref{eq:cm-unit-annihilator} and the Tate twist in that
pairing, \eqref{eq:cm-direct-limit-plus-zero} says that \(c\)
acts as \(+1\) on \(N_{\mathrm u}\).
The subgroup \(N_{\mathrm u}\) is stable under \(G\), because
global units and their radical field are stable under \(G\).
For \(g\in G\) and \(a\in N_{\mathrm u}\), one therefore has
\[
                    ga=c(ga)=g^c\,ca=g^c a.
\]
Hence every \(g(g^c)^{-1}\) acts trivially on \(N_{\mathrm u}\).
The explicit ray-reciprocity quotient preceding the lemmas shows
that \(N_{\mathrm u}\subseteq A^{\Gamma_{\mathrm a}}\).
Lemma~\ref{lem-ihara-cm-anticyclotomic-invariants} makes this group zero.
Thus \(N_{\mathrm u}=0\).
The perfect Kummer duality
\eqref{eq:cm-unit-annihilator} now also yields
\(\mathcal J_2=0\), and proves the assertion about the maximal
abelian subextension.

It remains to prove freeness.
Equation \eqref{eq:cm-full-class-kummer} and
\(\mathcal J_2=0\) identify
\[
 H^1(H,\mu_{p^\infty})
       =\mathcal U_\infty\otimes_{\mathbb Z}
                                     \mathbb Q_p/\mathbb Z_p.
\]
The group on the right is \(p\)-divisible.
Since \(H\) acts trivially on \(\mu_{p^\infty}\), choosing
compatible roots of unity identifies it with
\(H^1(H,\mathbb Q_p/\mathbb Z_p)\).
The cohomology sequence for
\[
 0\longrightarrow\mathbb F_p
  \longrightarrow\mathbb Q_p/\mathbb Z_p
  \xrightarrow{p}\mathbb Q_p/\mathbb Z_p
  \longrightarrow0
\]
therefore gives \(H^2(H,\mathbb F_p)=0\), using the already
proved vanishing of \(H^2(H,\mathbb Q_p/\mathbb Z_p)\).
The cohomological freeness criterion for pro-\(p\) groups proves
that \(H\) is free.
For the same criterion in this arithmetic setting, see
\cite[Theorem 4.17 and its proof, author version p.~33]
{VenjakobIwasawa}.
\end{proof}

The group whose freeness has just been proved is the
source \(H=\operatorname{Gal}(\Omega/L_\infty)\).
To obtain a statement about an outer quotient, one must still
apply the specific restriction map defined by \(\rho\).
The radical calculation of the preceding subsection supplies
that map on the abelian quotient once the finite-level
elliptic-unit/global-unit index is compared.

\subsubsection{Character components and the exact Kummer twist}

Let
\[
 \Delta=\operatorname{Gal}(L_1/K)
       \cong\bigl((\mathbb F_p^\times)^2\bigr)/O_K^\times .
\]
We regard \(\Delta\) as the canonical prime-to-\(p\) factor of
\(G=\Delta\times\Gamma\).
All its characters take values in \(\mathbb Z_p^\times\), since
its exponent divides \(p-1\).
For such a character \(\chi\), write
\[
 e_\chi=\frac1{|\Delta|}
             \sum_{\delta\in\Delta}\chi(\delta)^{-1}\delta,
 \qquad
 \chi^c(\delta)=\chi(c\delta c^{-1}),\qquad
 \chi^\dagger=\omega_{\mathrm{cyc}}\chi^{-1},
\]
where \(\omega_{\mathrm{cyc}}=\chi_{\mathrm{cyc}}|_\Delta\).
For a \(c\)-stable set \(\mathcal O\) of characters, put
\[
 e_{\mathcal O}=\sum_{\chi\in\mathcal O}e_\chi,\qquad
 \mathcal O^\dagger=\{\chi^\dagger:\chi\in\mathcal O\}.
\]
The dagger operation commutes with \(c\).
In the pair notation
\(\chi_{r,s}(\delta_1,\delta_2)=\delta_1^r\delta_2^s\),
where \(r-s\equiv0\pmod w\), these operations are exactly
\[
                  (r,s)^c=(s,r),\qquad
                  (r,s)^\dagger=(1-r,1-s)
                                \pmod{p-1}.
\]

\begin{proposition}\label{prop-ihara-cm-component-unit-detection}
Let \(\mathcal O\) be a \(c\)-stable set of characters of
\(\Delta\), and suppose that
\((e_{\mathcal O}\mathcal X_2)^+\) is finite.
Then
\[
 e_{\mathcal O}\mathcal J_2=0,\qquad
 e_{\mathcal O^\dagger}N_{\mathrm u}=0.
\]
In particular, the canonical abelian field
\[
 L_{\mathcal O}
   =\Omega^{\,\ker(H\longrightarrow A
                       \xrightarrow{\,e_{\mathcal O^\dagger}\,}
                                e_{\mathcal O^\dagger}A)}
\]
satisfies \(L_{\mathcal O}\subseteq L_{\mathrm u}\).
\end{proposition}

\begin{proof}
The idempotent \(e_{\mathcal O}\) commutes with \(c\), with
extension of ideals, and with ideal norm.
The norm maps on
\((e_{\mathcal O}\operatorname{Cl}(L_n)[p^\infty])^+\)
are consequently surjective.
The eventual-isomorphism argument in the preceding proof,
using \(N_{m/n}j_{m/n}=p^{2(m-n)}\), gives
\[
                      (e_{\mathcal O}\mathcal J_2)^+=0.
\]

We record the component map in the Kummer pairing, including
its twist.  For \(a\in N_{\mathrm u}\),
\(b\in\mathcal J_2\), and \(\delta\in\Delta\), equivariance is
\[
              \langle\delta a,\delta b\rangle
                    =\delta\langle a,b\rangle
                    =\omega_{\mathrm{cyc}}(\delta)
                                         \langle a,b\rangle,
\]
where the pairing is written additively.
Thus a \(\psi\)-component of \(N_{\mathrm u}\) pairs with a
\(\chi\)-component of \(\mathcal J_2\) exactly when
\(\psi\chi=\omega_{\mathrm{cyc}}\).
The isomorphism \eqref{eq:cm-unit-annihilator} therefore
restricts to the exact isomorphism
\[
 e_{\mathcal O^\dagger}N_{\mathrm u}
       \cong
 \operatorname{Hom}(e_{\mathcal O}\mathcal J_2,
                                      \mu_{p^\infty}).
\]
Because the source on the right has only the \(c\)-minus part,
the group on the left is \(c\)-fixed.
It is stable under \(\Gamma\), since \(\Delta\) commutes with
\(\Gamma\).
For \(a\) in this subgroup and \(\gamma\in\Gamma\), one has
\(\gamma a=c(\gamma a)=\gamma^c a\).
The elements \(\gamma(\gamma^c)^{-1}\) generate
\(\Gamma_{\mathrm a}\), so this subgroup lies in
\(A^{\Gamma_{\mathrm a}}\).
Lemma~\ref{lem-ihara-cm-anticyclotomic-invariants} makes it zero.
Perfect duality then gives \(e_{\mathcal O}\mathcal J_2=0\).

Finally the restriction kernel
\(\ker(H\to\operatorname{Gal}(L_{\mathrm u}/L_\infty))\)
maps into \(N_{\mathrm u}\) in \(A\).
Its \(e_{\mathcal O^\dagger}\)-projection is zero, so it is
contained in the kernel defining \(L_{\mathcal O}\).
The Galois correspondence proves
\(L_{\mathcal O}\subseteq L_{\mathrm u}\).
\end{proof}

\subsection{The exact finite-level elliptic-unit comparison}
\label{subsec:cm-unit-index}

\begin{lemma}\label{lem-ihara-cm-unit-radical-comparison}
For every \(n\geq1\), the exact group \(C(L_n)\) in
\cite[Definition 2.2, p.~8]{IshiiSoule} has finite index in
\(O_{L_n}^{\times}\).
Consequently the two radical fields coincide:
\[
                         L_{\mathrm{ell}}=L_{\mathrm u}.
\]
\end{lemma}

\begin{proof}
We prove full rank with the defining theta values.
The formula below identifies their generators with the
Robert--Ramachandra invariants used in the logarithmic calculation.
Let \(F=L_n\), \(D=\operatorname{Gal}(F/K)\), and let
\(\chi\ne1\) be a complex character of \(D\).
Its conductor \(\mathfrak m\mid(p^n)\) is nontrivial, because
\(K\) has class number one.
Put \(F_{\mathfrak m}=K(\mathfrak m)\), and write
\(\chi_{\mathfrak m}\) for the induced primitive character.

Here is the required exact normalization.
For a lattice \(L\), the function
\[
 \varphi(z,L)=
       \bigl(e^{-\eta(z,L)z/2}\sigma(z,L)\bigr)^{12}\Delta(L)
\]
in \cite[(2), p.~255]{Oukhaba2009} is the fundamental theta
function in \cite[Definition 3.1(i), p.~6]{GotoIshii2026}.
The quotient formula in
\cite[Definition 3.1(ii), equation (1), p.~6]{GotoIshii2026}
gives, with precisely the rational function used by Ishii,
\[
 \theta_{\mathfrak a}(z;L)=
              \frac{\varphi(z,L)^{N\mathfrak a}}
                   {\varphi(z,\mathfrak a^{-1}L)}.
\]
Write \(L=\Omega_E O_K\), \(\mathfrak m=(\beta)\), and
\(\tau=\Omega_E/\beta\bmod L\).
Scaling both \(z\) and \(L\) leaves \(\varphi\) unchanged:
the factor \(\sigma^{12}\) scales by the twelfth power,
\(\Delta\) by its inverse, and \(\eta(z,L)z\) is invariant.
Thus \((\tau,L)\) may be replaced by \((1,\mathfrak m)\).

Let \(e_{\mathfrak m}>0\) generate
\(\mathfrak m\cap\mathbb Z\).
Oukhaba's invariants and reciprocity, equations (3)--(4) on
p.~255, state
\[
 \varphi_{\mathfrak m}(\sigma_{\mathfrak a})
      =\varphi(1,\mathfrak a^{-1}\mathfrak m)^{e_{\mathfrak m}},
 \qquad
 \varphi_{\mathfrak m}(1)^{\sigma_{\mathfrak a}}
      =\varphi_{\mathfrak m}(\sigma_{\mathfrak a}).
\]
Combining the displayed formulas gives the exact algebraic identity
\begin{equation}\label{eq:cm-exact-unit-convention}
 \theta_{\mathfrak a}(\tau)^{e_{\mathfrak m}}
       =\varphi_{\mathfrak m}(1)^{
                                  N\mathfrak a-\sigma_{\mathfrak a}}.
\end{equation}
The exponent \(e_{\mathfrak m}\) may be divisible by \(p\);
this is harmless for the logarithmic argument below, which works
over \(\mathbb R\).

For \(u\in F^\times\), define
\[
 \ell_\chi^F(u)=
       \sum_{\sigma\in D}\chi(\sigma)^{-1}
                                    \log|\sigma(u)|^2.
\]
Then
\(\ell_\chi^F(u^\delta)=\chi(\delta)\ell_\chi^F(u)\).
For \(u\in F_{\mathfrak m}^\times\), one has
\[
 \ell_\chi^F(u)=[F:F_{\mathfrak m}]
                       \ell_{\chi_{\mathfrak m}}^{F_{\mathfrak m}}(u).
\]
The Kronecker limit formula
\cite[(6), p.~256]{Oukhaba2009}, applied at the primitive
conductor \(\mathfrak m\), gives
\[
 \ell_{\chi_{\mathfrak m}}^{F_{\mathfrak m}}
                         (\varphi_{\mathfrak m}(1))
   =-12r_{\mathfrak m}e_{\mathfrak m}
                          L'(0,\chi_{\mathfrak m}^{-1})\ne0 .
\]
Here \(r_{\mathfrak m}\) counts roots of unity of \(K\)
congruent to \(1\bmod\mathfrak m\).
The simple zero and nonzero derivative for a nontrivial primitive
character are also recorded explicitly in
\cite[\S2.3, p.~6, before (2.3)--(2.4)]{Oukhaba2003}.

Take \(c_0=1+6p\) and \(\mathfrak a=(c_0)\).
This auxiliary ideal is prime to \(6\mathfrak m\), and
\(N\mathfrak a-\chi_{\mathfrak m}(\sigma_{\mathfrak a})\ne0\):
the first term is the real integer \(c_0^2>1\) and the second
is a root of unity.
Equation \eqref{eq:cm-exact-unit-convention} therefore gives
\[
 \ell_\chi^F(\theta_{\mathfrak a}(\tau))
  =-12r_{\mathfrak m}[F:F_{\mathfrak m}]
    \bigl(N\mathfrak a-\chi_{\mathfrak m}(\sigma_{\mathfrak a})\bigr)
                         L'(0,\chi_{\mathfrak m}^{-1})\ne0.
\]
Choose \(\delta\in D\) with \(\chi(\delta)\ne1\).
The element
\[
                       v_\chi=\theta_{\mathfrak a}(\tau)^{\delta-1}
\]
is a generator allowed in Ishii's exact definition of \(C(F)\).
Indeed, \(F_{\mathfrak m}\subseteq F\), so the norm in that
definition is the identity.
The unit-injectivity requirement for \(\mathfrak m\) holds:
the norm of a difference of distinct roots of unity in an
imaginary quadratic field has prime divisors only \(2\) and \(3\),
while \(\mathfrak m\) is supported above \(p\geq5\).
For one-prime conductor the augmentation is still a global unit,
as in that definition; this also follows from the equal valuation
at all primes over that conductor in
\cite[(5), p.~256]{Oukhaba2009}.
Its \(\chi\)-logarithm is
\[
                \ell_\chi^F(v_\chi)
                   =(\chi(\delta)-1)
                      \ell_\chi^F(\theta_{\mathfrak a}(\tau))\ne0 .
\]

Dirichlet's logarithmic embedding of
\(O_F^\times/\mu(F)\) spans the real augmentation space of
\(\mathbb R[D]\).
This follows by choosing the embeddings extending the fixed
complex embedding of \(K\), one from each complex place.
After complexification, each nontrivial character of \(D\)
occurs exactly once.
The image of \(C(F)\) is \(D\)-stable, and the preceding
construction gives its nonzero projection to every such line.
It therefore has the full unit rank.
Since it is a subgroup of the finitely generated unit group
and already contains its torsion, its index is finite.

Finally, for any \(u\in O_{L_n}^\times\) there is an integer
\(d>0\) with \(u^d\in C(L_n)\).
If \(g\in H\) fixes \(L_{\mathrm{ell}}\), its exact Kummer
character satisfies \(d\,k_u(g)=0\) in \(\mathbb Z_p\).
Torsionfreeness gives \(k_u(g)=0\).
Thus \(g\) fixes all \(p\)-power roots of every global unit,
even when \(p\mid d\).
The reverse inclusion of radical fields follows from
\(C(L_n)\subseteq O_{L_n}^\times\), proving
\(L_{\mathrm{ell}}=L_{\mathrm u}\).
\end{proof}

\begin{theorem}\label{thm-ihara-cm-finite-plus-abelian}
Let \(\mathcal O\) be a \(c\)-stable set of characters of
\(\Delta=\operatorname{Gal}(K(p)/K)\), and suppose that
\((e_{\mathcal O}\mathcal X_2)^+\) is finite.
With
\(\mathcal O^\dagger=\{\omega_{\mathrm{cyc}}\chi^{-1}:
                                         \chi\in\mathcal O\}\),
the canonical field
\[
 L_{\mathcal O}=
 \Omega^{\,\ker(H\longrightarrow A
                \xrightarrow{\,e_{\mathcal O^\dagger}\,}
                              e_{\mathcal O^\dagger}A)}
\]
is contained in \(\Omega^*\).
Equivalently the image in \(A\) of the outer kernel has
zero projection to \(e_{\mathcal O^\dagger}A\).

For the set of all characters, finiteness of
\(\mathcal X_2^+\) gives
\[
 \Omega^{[H,H]}=L_{\mathrm{ell}}=L_{\mathrm u}
                   \subseteq\Omega^*,\qquad
 \bigcap_{\boldsymbol m\in I}\ker(\kappa_{\boldsymbol m}|_A)=0.
\]
The source \(H\) is then free pro-\(p\), by
Proposition~\ref{prop-ihara-cm-finite-plus-free}.
\end{theorem}

\begin{proof}
Proposition~\ref{prop-ihara-cm-component-unit-detection} gives
\(L_{\mathcal O}\subseteq L_{\mathrm u}\).
The preceding lemma identifies
\(L_{\mathrm u}=L_{\mathrm{ell}}\), and
Proposition~\ref{prop-ihara-cm-full-radical} places this field in
\(\Omega^*\).
These are actual inclusions inside \(\Omega\), so their
composition proves the component assertion.
For all characters, Proposition~\ref{prop-ihara-cm-finite-plus-free}
identifies \(L_{\mathrm u}\) with the maximal abelian
subextension \(\Omega^{[H,H]}\).
Corollary~\ref{cor-ihara-cm-radical-joint-kernel} then gives the
stated joint-character injectivity.
\end{proof}

\subsection{A source quotient detected by the CM depth-two measure}
\label{subsec:cm-measure-class-two}

Assume \(\mathcal X_2^+\) is finite and retain
\(H=\operatorname{Gal}(\Omega/L_\infty)\) and
\(A=H^{\mathrm{ab}}\).  The proved CM results make \(H\)
free pro-\(p\) and make the joint elliptic Soul\'e map
injective on \(A\).

There is a second useful measure realization of this map.
Put \(V=T_p(E)\simeq\mathbb Z_p^2\), written additively.
By \cite[Lemma 2.4, Definition 2.5 and Theorem 2.6,
pp.~8--9]{Ishii}, the canonical boundary-preserving
lift of the outer action gives
\[
 \alpha:A\longrightarrow
       \mathbb Z_p[[V]](1).
\]
Here \(\mathbb Z_p[[V]]\) denotes bounded measures on \(V\).
If \(U_i=\log(1+T_i)\), its exponential transform is
\[
 f_h(U_1,U_2)
 =\sum_{\substack{r,s\geq0\\r+s\geq2\ {\rm even}}}
 \frac{\kappa_{(r+1,s+1)}(h)}
      {(1-p^{r+s})r!s!}\,U_1^rU_2^s .
\]
The coefficients outside the admissible CM weight set
vanish.  The already proved joint-kernel equality makes
\(\alpha\) injective.

Define two automorphisms of \(V\times V\) by
\[
 t_1(x,y)=(x,x+y),\qquad t_2(x,y)=(x+y,y),
\]
and define the bounded-measure operator
\[
 \mathcal J=(t_1)_*+(t_2)_*-\operatorname{id}.
\]
The one-dimensional restriction of this operator occurs in
\cite[equations (29) and (32), p.~233]{LuqueNovelliThibon}.
To specify the comparison, send their coefficient
\(\phi_{n+1}\) to \(U^n/n!\), so that
\(\Phi(t)\) becomes \(\exp(tU)\), the exponential transform
of the point measure \(\delta_t\). Send an ordinary bracket
\([f,g]\) to \(f(U)g(V)-g(U)f(V)\). Their equation (32)
then becomes
\[
 \delta_s\wedge\delta_{s+t}
 +\delta_{s+t}\wedge\delta_t-\delta_s\wedge\delta_t
                 =\mathcal J(\delta_s\wedge\delta_t).
\]
For every \(v\in V\), the map \(i_v(t)=tv\) preserves
addition and gives
\((i_v\times i_v)_*\mathcal J_1
 =\mathcal J(i_v\times i_v)_*\).
The source calculation below proves the displacement formula
for the CM arithmetic action on the two-dimensional Tate module.

Use the alternating tensor inclusion to define
\[
 J_A:\widehat{\bigwedge}^2 A
 \longrightarrow\mathbb Z_p[[V\times V]](2),\qquad
 a\wedge b\longmapsto
 \mathcal J\bigl(\alpha(a)\otimes\alpha(b)
                         -\alpha(b)\otimes\alpha(a)\bigr).
\]
Let \(N_2^{\rm CM}\) be the inverse image of
\(\ker J_A\) under the canonical map
\(\gamma_2H\to\gamma_2H/\gamma_3H
 \simeq\widehat{\bigwedge}^2A\).

\begin{proposition}\label{prop-ihara-cm-decomposable-commutators}
For \(a,b\in A\) whose images in \(A[1/p]\) are linearly
independent, \(J_A(a\wedge b)\ne0\). Thus every such pair
has a nonzero commutator in \(Q_2^{\rm CM}\).
\end{proposition}
\begin{proof}
Write \(f=\alpha(a)\), \(g=\alpha(b)\) in the exponential
coordinates above. Both have zero constant and linear terms.
The exponential transform is injective: the Amice transform
identifies bounded measures with integral power series, and
the substitution \(T_i=\exp(U_i)-1\) has the inverse
\(U_i=\log(1+T_i)\) over \(\mathbb Q_p\).
The transform of \(J_A(a\wedge b)\) is
\begin{align*}
 &f(u)g(u+v)-g(u)f(u+v)\\
 &\quad+f(u+v)g(v)-g(u+v)f(v)-f(u)g(v)+g(u)f(v).
\end{align*}
Its coefficient linear in \(v_i\) is
\(f(u)\partial_i g(u)-g(u)\partial_i f(u)\), since every
term containing \(f(v)\) or \(g(v)\) has order at least two.
If the displayed transform vanishes, both derivatives of
\(g/f\) vanish in \(\operatorname{Frac}(\mathbb Q_p[[U_1,U_2]])\).
Embed this field into \(\mathbb Q_p((U_1))((U_2))\).
Every nonzero power series is invertible there after extracting
its first nonzero \(U_2\)-coefficient; the embedding commutes
with formal derivatives. The \(U_2\)-derivative forces the
ratio to belong to \(\mathbb Q_p((U_1))\), and its
\(U_1\)-derivative forces it to belong to \(\mathbb Q_p\),
by coefficient comparison in characteristic zero. Thus
\(g=cf\). Injectivity of \(\alpha[1/p]\) gives \(b=ca\),
contradicting independence. The commutator assertion follows
from the quotient theorem below.
\end{proof}

\begin{theorem}\label{thm-ihara-cm-measure-class-two}
The subgroup \(N_2^{\rm CM}\) is closed and stable under
\(\operatorname{Gal}(\Omega/K)\), and contains the outer
kernel.  The quotient
\[
                       Q_2^{\rm CM}=H/N_2^{\rm CM}
\]
is torsion-free of class at most two, has abelianization
\(A\), and has central commutator module
\(\operatorname{im}J_A\).
Its class is exactly two for every class-number-one
CM field in the stated range.
\end{theorem}

\begin{proof}
Let \(\Pi\) be the geometric pro-\(p\) fundamental group
of \(E-\{O\}\), with the generators \(x_1,x_2\)
of \cite[Lemma 2.1, p.~6]{Ishii}. Put \(C=[\Pi,\Pi]\), \(C_r=\gamma_rC\), and
\(M=C/C_2=\mathbb Z_p[[V]]\bar z\), with
\(z=[x_2,x_1]\) as in \cite[Lemma 2.1]{Ishii}.
The closed subgroup \(C\) of the free pro-\(p\) group
\(\Pi\) is free pro-\(p\).  The integral class-two Hall
basis, first on finite subsets of a convergent free
basis and then by inverse limits, gives
\[
 C_2/C_3=\widehat{\bigwedge}^{\,2}M,
 \qquad \gamma_2H/\gamma_3H=
            \widehat{\bigwedge}^{\,2}A.
\]
The exterior square identifies with the antisymmetric
submodule of the completed tensor square by
\(a\wedge b\mapsto a\otimes b-b\otimes a\).
Since \(p\) is odd, half the exterior projection is
its inverse on this submodule.  Thus
\(C_2/C_3\) is a closed submodule of
\(\mathbb Z_p[[V\times V]](2)\).

For \(v\in V\), write \(e_v=v\bar z\), and let
\(T_v\) denote translation on \(M\) and simultaneous
translation on its tensor square.  Let \(f=s(h)\)
be the canonical special lift of \(h\in H\), and set
\(a=\alpha(h)\bar z\).  This lift fixes \(z\) exactly:
its exponent on the inertia generator is its
abelian determinant, which is one.  For \(q\in\Pi\)
with abelian image \(v\), put
\(k_f(q)=f(q)q^{-1}\in C\).
The crossed-homomorphism identity and Ishii's defining
formula on \(x_1,x_2\) give
\[
                 k_f(q)\bmod C_2=(T_v-1)a.
\]
This follows first on words and then by continuity.
Because \(C\) is normally generated by \(z\), the identity
\[
 f(qzq^{-1})=k_f(q)(qzq^{-1})k_f(q)^{-1}
\]
shows that \(f\) acts trivially on \(M\).  Its first
nontrivial action on \(C\) is the continuous map
\[
 \delta_a:M\longrightarrow C_2/C_3,
 \qquad \delta_a(e_v)=[T_va-a,e_v].
\]
In particular, it depends only on \(\alpha(h)\), and
\begin{equation}\label{eq:cm-delta-translation}
 \delta_a(T_vb)=T_v\delta_a(b)+[T_va-a,T_vb].
\end{equation}
The formula follows on point measures by substitution
and extends to all bounded measures by continuity.

Take another lift \(g=s(k)\), with
\(b=\alpha(k)\bar z\).  Their metabelian actions
commute.  In the class-two group \(C/C_3\), the BCH
law involves only the invertible denominator \(2\).
Use
\(k_{fg}(q)=f(k_g(q))k_f(q)\) and its reversed-order
counterpart.  Their unknown central displacements
cancel, and the surviving terms are
\begin{align*}
 k_{[f,g]}(q)\bmod C_3
  ={}&\delta_a((T_v-1)b)-\delta_b((T_v-1)a)\\
     &+[(T_v-1)b,(T_v-1)a].
\end{align*}
Indeed a special automorphism with all displacements
in \(C_2\) acts trivially on \(C/C_3\), by the
conjugate-of-\(z\) identity.  Hence replacing \(q\)
by \(gf(q)\) when passing from \(fg,gf\) to
\([f,g]\) does not change this displayed displacement.
Writing \(A_0=T_va,B_0=T_vb\), the bracket terms
introduced by \eqref{eq:cm-delta-translation} simplify as
\[
 [A_0-a,B_0]-[B_0-b,A_0]+[B_0-b,A_0-a]
                         =[A_0,B_0]-[a,b].
\]
We therefore obtain the exact identity
\[
 k_{[f,g]}(q)\bmod C_3
       =(T_v-1)(\delta_ab-\delta_ba+[a,b]).
\]
From the point-measure formula for \(\delta\),
\begin{align*}
 \delta_ab-\delta_ba+[a,b]
 &=\iint\bigl([e_x,e_{x+y}]+[e_{x+y},e_y]
                         -[e_x,e_y]\bigr)\,da(x)\,db(y)\\
 &=\mathcal J(a\wedge b).
\end{align*}
This proves the integral group comparison
\begin{equation}\label{eq:cm-integral-J-comparison}
 k_{[s(h),s(k)]}(q)\bmod C_3
      =(T_v-1)J_A(h^{\rm ab}\wedge k^{\rm ab}).
\end{equation}

For completeness, let \(\mathcal D_r\) be the special
automorphisms acting trivially on \(V\) whose
displacements all lie in \(C_r\).
An element of \(\mathcal D_1\) acts trivially on
\(C_2/C_3\), whereas an element of \(\mathcal D_2\)
acts trivially on \(C/C_3\).  Comparing their product
displacements and using \([C,C_2]\subset C_3\) proves
\([\mathcal D_1,\mathcal D_2]\subset\mathcal D_3\).
Consequently \(s(\gamma_3H)\subset\mathcal D_3\),
and additivity of displacement on \(\mathcal D_2\)
extends \eqref{eq:cm-integral-J-comparison} continuously
to every \(h\in\gamma_2H\):
\[
 k_{s(h)}(q)\bmod C_3=(T_v-1)J_A(h\bmod\gamma_3H).
\]
For \(q=x_1\), the operator \(T_v-1\) is multiplication
by
\[
 (1+T_1)(1+S_1)-1=T_1+S_1+T_1S_1
\]
in the power-series domain
\(\mathbb Z_p[[T_1,T_2,S_1,S_2]]\), so it is injective.
An outer-kernel element belongs to \(\gamma_2H\) by
abelian detection and has \(s(h)=1\), since the
canonical special lift is inverse to the outer
projection in \(F^3\).  The last identity therefore
places it in \(N_2^{\rm CM}\).

Here is also the exact arithmetic compatibility.
An arithmetic outer automorphism has a representative
preserving \(\langle z\rangle\); any two such
representatives differ by a power of
\(\operatorname{inn}(z)\), which commutes with every
\(s(h)\).  Uniqueness in \(F^3\) makes the special lift
equivariant.  On \(M\), conjugation is the linear
Tate action with determinant twist.  Both shears
commute with simultaneous linear changes on \(V\),
so \(J_A\) is equivariant with the displayed second
twist.  Thus its inverse-image kernel is stable
under the arithmetic action.  It is closed, and its
image is compact.  The resulting exact central extension
\[
 1\longrightarrow\operatorname{im}J_A
 \longrightarrow Q_2^{\rm CM}\longrightarrow A
 \longrightarrow1
\]
has commutator subgroup exactly \(\operatorname{im}J_A\).
Both end modules are \(p\)-torsion-free, so the group
is torsion-free and has the claimed abelianization.

It remains to prove that the commutator module is nonzero.
Let \(I_K\) denote the admissible weights, and put
\[
 \mathcal S=\{\boldsymbol m\in I_K:
  1\leq m_i\leq4,\ (5,5)-\boldsymbol m\in I_K\}.
\]
These are exactly the moments that can contribute
to the bidegree-\((5,5)\) bracket coefficient.
The ray-class description and two CM Tate characters
in \cite[p.~5]{Ishii} show that
\(\Gamma=\operatorname{Gal}(L_\infty/L_1)\) has open
rank-two principal-unit image. Write
\(\chi_{\boldsymbol m}=\chi_1^{m_1}\chi_2^{m_2}\)
for the corresponding product of the two Tate characters. Choose \(\gamma\)
so that \(\chi_{\boldsymbol m}(\gamma)\), for
\(\boldsymbol m\in\mathcal S\), are pairwise distinct.
This is possible because after the \(p\)-adic logarithm
the finitely many equality loci are proper linear
subspaces of an open \(\mathbb Z_p^2\).
For \(\boldsymbol m_0=(2,2),(3,3)\), define the integral
finite-difference operator
\[
 P_{\boldsymbol m_0}(X)=
 \prod_{\substack{\boldsymbol m\in\mathcal S\\
                   \boldsymbol m\ne\boldsymbol m_0}}
       (X-\chi_{\boldsymbol m}(\gamma)).
\]
Both \(\kappa_{22}\) and \(\kappa_{33}\) are nonzero
by \cite[Theorem 2.8(2) and the paragraph following it,
pp.~9--10]{Ishii}.
Choose \(a_0,b_0\in A\) on which these respective
characters are nonzero, and set
\(a=P_{22}(\gamma)a_0,b=P_{33}(\gamma)b_0\).
Equivariance gives
\[
 \kappa_{\boldsymbol m}(P(\gamma)d)
   =P(\chi_{\boldsymbol m}(\gamma))\kappa_{\boldsymbol m}(d).
\]
Thus all unwanted moments in \(\mathcal S\) vanish,
while the two desired moments remain nonzero.

In exponential moment variables \(U=(x,y),V=(z,t)\),
\(\mathcal JF=F(U+V,V)+F(U,U+V)-F(U,V)\).
Direct multiplication gives
\[
 J(XY,X^2Y^2)
       =(xy-zt)(xt+zt+yz)(xt+xy+yz)\ne0.
\]
The bidegree-\((3,3)\) polynomial component of
\(J_A(a\wedge b)\), corresponding to bracket weight
\((5,5)\), is this polynomial multiplied by
\[
 \frac{\kappa_{22}(a)\kappa_{33}(b)}
      {(1-p^2)(1-p^4)(2!)^2}\ne0.
\]
The definition of \(\mathcal S\) excludes every other
contribution.  Hence \(\operatorname{im}J_A\ne0\),
proving exact class two for every \(K\) in the statement.
\end{proof}

\subsection{Centralizers and free class-two source subgroups}
\label{subsec:cm-class-two-subgroups}

Retain the hypotheses and notation of
Theorem~\ref{thm-ihara-cm-measure-class-two}, and write
\[
 Q=Q_2^{\rm CM},\qquad Z=\operatorname{im}J_A,
 \qquad \pi:Q\longrightarrow A.
\]
The following statements use the proved integral map from the
actual source group to this quotient.

\begin{proposition}\label{prop-ihara-cm-class-two-centralizers}
The centre of \(Q\) is exactly \(Z\).  For every \(q\in Q\)
with \(a=\pi(q)\ne0\),
\[
 C_Q(q)=\pi^{-1}\bigl(A\cap\mathbb Q_p a\bigr).
\]
The intersection is taken inside \(A[1/p]\), is a free
\(\mathbb Z_p\)-module of rank one, and the displayed
centralizer is, noncanonically, \(Z\times\mathbb Z_p\).
In particular, every abelian subgroup of \(Q\) has image
of \(\mathbb Z_p\)-rank at most one in \(A\).
\end{proposition}

\begin{proof}
The commutator of two elements with abelian images \(a,b\)
is \(J_A(a\wedge b)\).  Proposition~\ref{prop-ihara-cm-decomposable-commutators}, together
with injectivity of \(\alpha[1/p]\), gives the exact criterion
\[
 J_A(a\wedge b)=0\quad\Longleftrightarrow\quad
 b\in\mathbb Q_pa\qquad(a\ne0).
\]
This proves the asserted centralizer formula.

Here is the integral topology of the line intersection.
Choose a continuous \(\mathbb Z_p\)-linear functional
\(\ell:A\to\mathbb Z_p\) with \(\ell(a)\ne0\).
Such a functional exists because the compact torsion-free
abelian pro-\(p\) group \(A\) is a product of copies of
\(\mathbb Z_p\).  If \(\lambda a\in A\), then
\(\lambda\ell(a)\in\mathbb Z_p\), which bounds the
denominator of \(\lambda\).  The allowed scalars form a
nonzero closed \(\mathbb Z_p\)-submodule of this bounded
rank-one lattice.  They are consequently \(p^e\mathbb Z_p\)
for some integer \(e\).  Thus \(A\cap\mathbb Q_pa\)
has a generator \(a_0\).  Choose \(q_0\in Q\) above
\(a_0\).  The continuous powers of \(q_0\) identify
its closed procyclic group with \(\mathbb Z_p\), and
\((z,t)\mapsto zq_0^t\) is an isomorphism from
\(Z\times\mathbb Z_p\) onto the displayed centralizer.

The module \(A[1/p]\) has dimension at least two: for
example, the moment-isolated elements constructed below
have distinct nonzero initial homogeneous terms.
Every nonzero \(a\) therefore has a \(\mathbb Q_p\)-independent
\(b\), so an element above \(a\) is not central.
Hence the centre is precisely \(Z\).  The assertion about
abelian subgroups follows from the same centralizer formula.
\end{proof}

\begin{corollary}\label{cor-ihara-cm-three-generator-class-two}
Let \(r\le3\), and let \(h_1,\ldots,h_r\in H\) have
\(\mathbb Q_p\)-linearly independent images in \(A[1/p]\).
For the closed subgroup \(U\) they generate, the map
\(U\to Q\) has kernel exactly \(\gamma_3U\), and
\(U/\gamma_3U\) is the free class-two pro-\(p\) group
on these \(r\) generators.
\end{corollary}

\begin{proof}
Let \(B\) be the \(\mathbb Z_p\)-span of their abelian
images.  Every bivector in the exterior square of a
vector space of dimension at most three over
\(\mathbb Q_p\) is decomposable.  The preceding
derivative argument thus makes
\(J_A:\bigwedge^2B\to Z\) injective.
Map the free pro-\(p\) group \(P_r\) to \(H\) using
the chosen elements.  The composite to \(Q\) kills
\(\gamma_3P_r\); its maps on the abelian quotient and
on \(\gamma_2P_r/\gamma_3P_r\simeq\bigwedge^2\mathbb Z_p^r\)
are injective.  Its kernel is therefore exactly
\(\gamma_3P_r\).  The image of that subgroup in \(U\)
is \(\gamma_3U\), which proves both conclusions.
\end{proof}

\begin{proposition}\label{prop-ihara-cm-countable-class-two}
There is a closed subgroup \(U\subset H\), generated
by a sequence tending to one, for which
\[
 U\cap N_2^{\rm CM}=\gamma_3U,
 \qquad U/\gamma_3U\simeq P/\gamma_3P,
\]
where \(P\) is the free pro-\(p\) group on a countably
infinite convergent sequence of generators.
Thus the complete free class-two quotient of this
actual source subgroup is detected.  Every finite
initial subsequence gives the corresponding conclusion
in finite rank.
\end{proposition}

\begin{proof}
For \(i\ge1\), put \(k_i=2^i\) and
\(d_i=2k_i-2\).  The character
\(\kappa_{(k_i,k_i)}\) is nonzero by
\cite[Theorem 2.8(2) and the paragraph following it,
pp.~9--10]{Ishii}; this is the ordinary \(k_i\)-th
Tate twist, with \(k_i\ge2\).

Let
\[
 \mathcal S_i=\{\boldsymbol m\in I:
                              |\boldsymbol m|\le2k_i\}.
\]
Put \(\Gamma_2=\operatorname{Gal}(L_\infty/L_1)\), and choose \(\gamma_i\in\Gamma_2\) for which the finitely
many characters \(\chi_{\boldsymbol m}(\gamma_i)\),
\(\boldsymbol m\in\mathcal S_i\), are pairwise distinct.
The open rank-two principal-unit image of the two CM
Tate characters, established by the ray-class morphism
in \cite[pp.~4--5]{Ishii}, permits this choice:
the forbidden loci after taking logarithms are a finite
union of proper linear subspaces.  Put
\[
 P_i(X)=\prod_{\substack{\boldsymbol m\in\mathcal S_i\\
                         \boldsymbol m\ne(k_i,k_i)}}
                 (X-\chi_{\boldsymbol m}(\gamma_i)).
\]
Choose \(b_i^0\in A\) with
\(\kappa_{(k_i,k_i)}(b_i^0)\ne0\), and set
\(b_i=P_i(\gamma_i)b_i^0\).  Equivariance shows that
all its moments in \(\mathcal S_i\), except the desired
one, vanish, and that the desired one remains nonzero.

Choose a lift \(\widetilde h_i\in H\) of \(b_i\), and
put \(h_i=\widetilde h_i^{p^i}\), with abelian image
\(a_i=p^ib_i\).  This sequence tends to one: in every
finite quotient of \(H\), a sufficiently large power
\(p^i\) kills every element.  The exponential transform
\(f_i\) of \(\alpha(a_i)\) has the form
\[
 f_i(U_1,U_2)=c_i(U_1U_2)^{k_i-1}
                    +\text{terms of total degree greater than }d_i,
 \qquad c_i\in\mathbb Q_p^\times.
\]
In particular, the \(d_i\) are strictly increasing.

Let \(P\) be free on the convergent sequence
\(x_i\to1\).  Its abelianization is
\(\prod_{i\ge1}\mathbb Z_p x_i\), and the integral
class-two Hall calculation gives
\[
 \gamma_2P/\gamma_3P
       =\prod_{i<j}\mathbb Z_p[x_i,x_j].
\]
These assertions follow by taking inverse limits of
the corresponding finite-generator, finite-quotient
Hall presentations.  The continuous map \(x_i\mapsto h_i\)
induces an injective abelian map: in a nonzero completed
linear combination of the \(f_i\), the least index
with nonzero coefficient supplies a unique nonzero
initial degree.

The initial homogeneous term of \(J(f_i,f_j)\) is
\[
 c_ic_j J\bigl((U_1U_2)^{k_i-1},
              (U_1U_2)^{k_j-1}\bigr),
\]
of degree
\[
 d_i+d_j=2^{i+1}+2^{j+1}-4.
\]
It is nonzero by the derivative computation above:
the two displayed monomials have nonconstant ratio.
These degrees are pairwise distinct for \(i<j\), by
uniqueness of binary expansion.  A nonzero completed
alternating combination therefore again has a unique
least initial degree, which cannot cancel.
For each total degree there are only finitely many
pairs to consider, so this argument applies to the
completed product, not only to finite combinations.
Consequently the composite
\(P\to H\to Q\) induces an injection on both its
abelian quotient and its class-two central quotient.
Its kernel is exactly \(\gamma_3P\).

Let \(U\) be the image of \(P\) in \(H\).  It is compact
and hence closed.  The image of \(\gamma_3P\) is
\(\gamma_3U\), by the commutator definition and
compactness.  The exact kernel just calculated gives
\(U\cap N_2^{\rm CM}=\gamma_3U\) and the asserted
isomorphism.  No injectivity assertion for the full
map \(P\to H\) is needed for these conclusions.
\end{proof}

The subgroups in Proposition~\ref{prop-ihara-cm-countable-class-two}
depend on the moment-isolating choices.  The surrounding
quotient \(Q_2^{\rm CM}\) remains the canonical arithmetic
quotient of Theorem~\ref{thm-ihara-cm-measure-class-two}.

\subsection{A mixed-unit measure and the exact lifting obstruction}
\label{subsec:cm-nonabelian-gate}

Keep the notation of Subsection~\ref{subsec:cm-elliptic-radical}, and put
\[
 N_{\mathrm{ell}}=\ker\!\left(A\longrightarrow
                  \operatorname{Gal}(L_{\mathrm{ell}}/L_\infty)\right),
 \qquad \overline A=A/N_{\mathrm{ell}},\qquad
 \Lambda_2=\mathbb Z_p[[\Gamma]].
\]
The following construction uses only the mixed torsion points whose
two coordinates are units.  The passage from its moments to the
full radical is justified by an explicit scalar formula, including
the two boundary families of weights.

\begin{lemma}\label{lem-ihara-cm-mixed-measure-embedding}
Fix an integer \(c_0>1\) prime to \(6p\), put
\(\mathfrak a=(c_0)\), and set
\[
 u_n=\theta_{\mathfrak a}(\omega_{1,n}+\omega_{2,n}).
\]
There is a continuous injective \(G\)-equivariant homomorphism
\[
 \overline\Phi_{c_0}:\overline A
            \lhook\joinrel\longrightarrow \mathbb Z_p[[G]](1).
\]
Here the target action is
\(\gamma\cdot\mu=\chi_{\mathrm{cyc}}(\gamma)[\gamma]\mu\);
translation is defined by
\([\gamma]\mu(B)=\mu(\gamma^{-1}B)\).
In particular \(\overline A\) is torsion-free over \(\Lambda_2\).
\end{lemma}

\begin{proof}
Let \(G_n=\operatorname{Gal}(L_n/K)\).  The exact norm relation
of \cite[Proposition 2.5, p.~8]{IshiiSoule} gives
\(N_{L_{n+1}/L_n}(u_{n+1})=u_n\).  Its root-of-unity factors are
one because no nonidentity unit of \(O_K\) is congruent to one
modulo \(p\), for \(p\geq5\).
For \(h\in H\), define a bounded measure by the finite-level
Kummer values
\begin{equation}\label{eq:cm-mixed-measure}
 \Phi_{c_0}(h)(\sigma\operatorname{Gal}(L_\infty/L_n))
                      =k_{\sigma(u_n)}(h)\qquad(\sigma\in G_n).
\end{equation}
The norm identity says exactly that the value of a cylinder is
the sum of the values of its refinements.  Thus these values give
an element of \(\mathbb Z_p[[G]]\).  Additivity of Kummer characters
makes \(\Phi_{c_0}\) a continuous homomorphism on \(A\).
For a lift of \(\gamma\in G\), the defining root equation gives
\[
 k_u(\gamma h\gamma^{-1})
   =\chi_{\mathrm{cyc}}(\gamma)k_{\gamma^{-1}u}(h).
\]
This proves the stated action and its independence of the lift,
since inner conjugation acts trivially on \(A\).

We identify its kernel using the moment formula for all weights.  By the proof of
Corollary~\ref{cor-ihara-cm-radical-joint-kernel}, a positive integral
power of each \(u_n\) belongs to \(C(L_n)\).  Consequently
\(N_{\mathrm{ell}}\subseteq\ker\Phi_{c_0}\).
Conversely, suppose \(\Phi_{c_0}(h)=0\).
For every \(\boldsymbol m=(m_1,m_2)\in I\), the exact moment
formula of \cite[Lemma 4.2, p.~17]{IshiiSoule} gives
\[
 \kappa_{\boldsymbol m,\mathfrak a}(h)
   =\int_G\chi^{\boldsymbol m-\boldsymbol1}(\sigma)\,
                                 d\Phi_{c_0}(h)(\sigma)=0.
\]
In this source \(\kappa_{\boldsymbol m,\mathfrak a}\) is defined
from this same mixed norm system for every \(\boldsymbol m\in I\).
When one of \(m_1,m_2\) equals one, the proof of
\cite[Proposition 4.3, pp.~17--18]{IshiiSoule} takes the norm
to the corresponding one-prime ray tower and includes its Euler
factor.  Its conclusion still reads
\begin{equation}\label{eq:cm-mixed-all-weight-scalar}
 w_K\,\frac{1-p^{r+s}}{(1-A_{\boldsymbol m})(1-B_{\boldsymbol m})}
       \kappa_{\boldsymbol m,\mathfrak a}
    =(c_0^2-c_0^{-r-s})\kappa_{\boldsymbol m},
 \quad r=m_1-1,\quad s=m_2-1,
\end{equation}
where
\[
 A_{\boldsymbol m}=i^{(r,s)}(\pi),\qquad
 B_{\boldsymbol m}=i^{(r,s)}(\bar\pi),\qquad
 A_{\boldsymbol m}B_{\boldsymbol m}=p^{r+s}.
\]
These algebraic numbers have complex absolute value
\(p^{(r+s)/2}>1\), because \(r,s\geq0\) and \(r+s>0\).
Both denominators and the numerator on the left are therefore
nonzero, including \(r=0\) and \(s=0\).
The right scalar is also nonzero.  The unit ambiguity in the
Artin action disappears since \(r-s\equiv0\pmod{w_K}\).
Thus \(\kappa_{\boldsymbol m}(h)=0\) for every
\(\boldsymbol m\in I\).
Corollary~\ref{cor-ihara-cm-radical-joint-kernel} now gives
\(h\bmod[H,H]\in N_{\mathrm{ell}}\).
This proves the exact equality
\(\ker\Phi_{c_0}=N_{\mathrm{ell}}\).

Finally \(G/\Gamma\) is finite of order prime to \(p\), so the
untwisted \(\mathbb Z_p[[G]]\) is finite free over \(\Lambda_2\).
The cyclotomic twist changes scalars by the continuous ring
automorphism \(\gamma\mapsto\chi_{\mathrm{cyc}}(\gamma)\gamma\)
of \(\Lambda_2\).  Its target remains torsion-free, and the
displayed injection proves the assertion.
\end{proof}

\begin{lemma}\label{lem-ihara-cm-exact-eigenlift-obstruction}
Let \(\gamma\neq1\) belong to \(\Gamma\), let
\(\lambda\in\mathbb Z_p^\times\), and let \(t\) be a lift of
\(\gamma\) to \(\operatorname{Gal}(\Omega/K)\).
If an element \(h\in H\) satisfies
\[
                         tht^{-1}=h^\lambda ,
\]
then every elliptic Soul\'e character vanishes on \(h\).
If \(\mathcal X_2^+\) is finite, then \(h\in[H,H]\).
\end{lemma}

\begin{proof}
Write \(a\) for the image of \(h\) in \(\overline A\).
The asserted group equation gives the exact module equation
\[
                              (\gamma-\lambda)a=0.
\]
The element \(\gamma-\lambda\) is nonzero in
\(\Lambda_2=\mathbb Z_p[[\mathbb Z_p^2]]\), an integral domain.
Lemma~\ref{lem-ihara-cm-mixed-measure-embedding} therefore gives \(a=0\).
The joint-kernel description implies the first assertion.
Under finite \(\mathcal X_2^+\),
Theorem~\ref{thm-ihara-cm-finite-plus-abelian} gives
\(N_{\mathrm{ell}}=0\), hence \(h\) has zero image in \(A\).
\end{proof}

This gives an obstruction to lifting homogeneous
Galois eigenclasses by group elements satisfying the corresponding
eigen-equations.  Rational eigenspace decompositions in a graded
quotient do not provide such equations in \(H\).

\begin{proposition}\label{prop-ihara-cm-no-normalized-cyclic}
Assume that \(\mathcal X_2^+\) is finite.  Put
\(G_1=\operatorname{Gal}(\Omega/L_1)\), so that
\[
             1\longrightarrow H\longrightarrow G_1
               \longrightarrow\Gamma\longrightarrow1 .
\]
If \(t\in G_1\) has nonidentity image in \(\Gamma\), then the
equation
\[
                 tht^{-1}=h^\lambda,\qquad
                    h\in H,\quad\lambda\in\mathbb Z_p^\times
\]
has only the solution \(h=1\).
Consequently, for every nontrivial closed procyclic subgroup
\(C\subset H\), the image of \(N_{G_1}(C)\) in \(\Gamma\) is
trivial.
\end{proposition}

\begin{proof}
The finite-plus theorem gives that \(H\) is free pro-\(p\) and
that \(A=H^{\mathrm{ab}}\) embeds equivariantly in
\[
 P=\mathbb Z_p[[G]](1).
\]
As a \(\Lambda_2\)-module, \(P\) is a finite direct sum of
copies of the regular module, with its cyclotomic twist.

We first justify taking completed tensor powers of this
injection.  Every compact torsion-free \(\mathbb Z_p\)-module
is topologically a product of copies of \(\mathbb Z_p\).
Indeed, its Pontryagin dual is a divisible \(p\)-primary group,
and hence a direct sum of copies of
\(\mathbb Q_p/\mathbb Z_p\).  For such a product \(M\), and any
compact \(\mathbb Z_p\)-module \(V\), the definition by finite
continuous quotients gives
\[
 \left(\prod_{i\in I}\mathbb Z_p\right)
       \widehat\otimes_{\mathbb Z_p}V
             \simeq\prod_{i\in I}V.
\]
This functor preserves injections.  Applying this assertion
one tensor factor at a time gives, for every \(d\geq1\), an
injection
\[
 A^{\widehat\otimes d}\lhook\joinrel\longrightarrow
 P^{\widehat\otimes d}
     \simeq\mathbb Z_p[[G^d]](d).
\]

The action of \(\Gamma\) on the last module is diagonal
translation with the scalar twist
\(\chi_{\mathrm{cyc}}^d\).  The continuous group isomorphism
\[
 \Gamma\times\Gamma^{d-1}\longrightarrow\Gamma^d,\qquad
 (g,h_2,\ldots,h_d)\longmapsto
                (g,gh_2,\ldots,gh_d)
\]
identifies diagonal translation with translation in the first
factor.  After choosing the finitely many tame cosets, its
completed group algebra is therefore a finite direct sum of
power-series modules
\[
             \Lambda_2[[T_1,\ldots,T_{2d-2}]].
\]
It is torsion-free over \(\Lambda_2\).  The scalar twist changes
the coefficient action by the ring automorphism
\(\gamma\mapsto\chi_{\mathrm{cyc}}(\gamma)^d\gamma\), which
preserves that property.  Thus every completed tensor power
of \(A\) is \(\Lambda_2\)-torsion-free.

Write \(\gamma_dH\) for the closed lower central series.
For a free pro-\(p\) group, the canonical map
\[
 \gamma_dH/\gamma_{d+1}H
        \longrightarrow A^{\widehat\otimes d},
 \qquad
 [h_1,\ldots,h_d]\longmapsto
          [\bar h_1,\ldots,\bar h_d]_{\mathrm{tensor}},
\]
identifies its source with the completed degree-\(d\) free
Lie submodule.  This assertion is integral: for a finite free
basis, the Hall commutators give the free
\(\mathbb Z_p\)-basis, and their Magnus expansions have the
corresponding leading Lie tensors.  For a general free
pro-\(p\) basis converging to one, projection onto finite
subsets and reduction modulo \(p^n\) give the completed
assertion.  These projections also prove injectivity, since a
nonzero coefficient is seen in a finite set of basis
coordinates and modulo some \(p^n\).  The construction is
functorial in automorphisms.  In particular, the conjugation
action on this graded piece is the action induced by that on
\(A\), and so it factors through \(\Gamma\).
It follows that every
\(\gamma_dH/\gamma_{d+1}H\) is
\(\Lambda_2\)-torsion-free.

Every pro-\(p\) group is separated for its closed lower central
series: any nonidentity element survives in a finite \(p\)-group,
which is nilpotent.  Therefore, if \(h\neq1\), it has a nonzero
image \(a\) in some
\(\gamma_dH/\gamma_{d+1}H\).  If \(t\) has image
\(\gamma\neq1\), the proposed equation gives
\[
                         (\gamma-\lambda)a=0 .
\]
The power series \(\gamma-\lambda\) is nonzero in
\(\Lambda_2\), contradicting the torsion-freeness just proved.
Thus \(h=1\).

Finally \(H\) is torsion-free, so a nontrivial closed
procyclic \(C\) is isomorphic to \(\mathbb Z_p\).
Conjugation by a normalizer element sends a topological
generator \(h\) to \(h^\lambda\) for a unit \(\lambda\).
The first assertion forces the image of that element in
\(\Gamma\) to be one.  This proves the precise normalizer
claim.
\end{proof}

The proposition gives a further constraint on a proposed
arithmetic use of the geometric recognition theorem.  A
nontrivial procyclic subgroup selected inside \(H\), including
one selected inside the arithmetic outer kernel, cannot
acquire an open normalizer image in
\(\operatorname{Gal}(L_\infty/L_1)\): its normalizer image
there is exactly the identity subgroup.  This conclusion
concerns the displayed arithmetic extension and follows from
its actual conjugation action on every lower-central quotient.

\paragraph{The remaining correction equation.}
Let \(\widetilde F^\bullet H\) be the weighted free filtration
attached to a proposed free set of arithmetic lifts, with its
filtered outer map to \(F^\bullet\rho(H)\).
A homogeneous derivation relation, such as the relation in
bidegree \((12,2)\) proved above, produces a word
\(r\in\widetilde F^{14}H\) satisfying
\[
 \rho(r)\in F^{15}\rho(H).
\]
To cancel that outer image without changing its initial
free class, one must solve the stronger, explicit equation
\[
 \rho(r)=\rho(s)\quad\hbox{for some }s\in\widetilde F^{15}H.
\]
Its solution gives \(rs^{-1}\in\ker\rho\).
The first inclusion alone does not supply \(s\):
it concerns the target filtration, whereas the displayed equation
asks for membership in the image of a specified source subgroup.
Rational surjectivity of successive graded maps gives no
uniform integral bound on the denominators in successive
corrections.  Clearing a growing denominator by successive
\(p\)-powers can erase the proposed initial class.
The argument in \cite[proof of Theorem 2.15, p.~28]{Ishii} uses graded
freeness precisely to identify these two filtrations.
The source-group freeness established here does not itself
solve the displayed correction equation.

\subsection{The exact mixed-chart image of the geometric measure}
\label{subsec:cm-measure-image}

Write \(w_K=|O_K^\times|\), put \(U=(\mathbb Z_p^\times)^2\subset V\), and let
\(j:U\hookrightarrow V\) be its inclusion.
The ray-class identification is
\(G=U/O_K^\times\).  For the auxiliary ideal
\(\mathfrak a=(c)\), let \(\Phi_c\) denote the map of Lemma~\ref{lem-ihara-cm-mixed-measure-embedding} composed with \(A\to\overline A\), and let \(\mu_c\) be its normalized
\(O_K^\times\)-invariant lift of the mixed-unit
measure \(\Phi_c\) to \(U\): its mass on each finite
unit orbit is the quotient mass divided by \(w_K\).
This is integral since \(p\nmid w_K\).
Let \(P,Q\) act on \(V\) by multiplication by
\(\pi,\bar\pi\), and put
\[
 \mathcal L=(1-P_*)(1-Q_*),\qquad
 D_c=c^2-[c^{-1}]_*.
\]
Here all starred maps denote pushforward of bounded
measures, and \(PQ=p\,\operatorname{id}_V\).

\begin{lemma}\label{lem-ihara-cm-measure-euler-image}
The actual geometric measure satisfies
\[
 w_Kj_*\mu_c=D_c\mathcal L\alpha,\qquad
 w_Kj_*\mu_c=D_cj_*(\alpha|_U),\qquad
 \mathcal L\alpha=j_*(\alpha|_U).
\]
Its restriction \(\alpha|_U\) has kernel
\(N_{\mathrm{ell}}\), and uniquely determines
\(\alpha\) with its zero-total-mass normalization.
Under finite \(\mathcal X_2^+\), this restriction
embeds \(A\) as a full-rank closed submodule of
\(\mathbb Z_p[[U]]^{O_K^\times}(1)\).
After identifying this target with
\(\mathbb Z_p[[G]](1)\) and absorbing the twist,
the image is an ideal containing a nonzerodivisor.
\end{lemma}

\begin{proof}
The \((r,s)\)-moment of \(\mu_c\) is
\(\kappa_{(r+1,s+1),\mathfrak a}\).  Rearranging
\cite[Proposition 4.3, pp.~17--18]{IshiiSoule}
and using \cite[Theorem 2.6, p.~9]{Ishii}
gives exactly the first identity on every admissible
positive-degree monomial.  Inadmissible moments
vanish by \(O_K^\times\)-invariance.  The constant
moment of \(\mu_c\) is zero: it is the Kummer value
of \(N_{L_n/K}(u_n)\), a global unit of \(K\), hence
a root of unity with all \(p\)-power roots in
\(L_\infty\).  The constant moment of \(\alpha\)
is zero by its source formula, and the odd moments
vanish by the action of \(-1\).
Polynomial moments determine bounded measures,
so the first identity holds integrally.

Neither \(P(V)\) nor \(Q(V)\) meets \(U\).
Restriction to \(U\), which commutes with \(D_c\),
therefore gives the second identity.
The \((r,s)\)-moment multiplier of \(D_c\) is
\(c^2-c^{-r-s}\ne0\), including degree zero.
Thus \(D_c\) is injective, and cancellation gives
the third identity.

The kernel of \(\mathcal L\) on all bounded
measures is precisely \(\mathbb Z_p\delta_0\).
Indeed its positive-degree moment multipliers
are
\[
 (1-i^{(r,s)}(\pi))(1-i^{(r,s)}(\bar\pi)),
\]
and both algebraic numbers occurring here have
complex absolute value \(p^{(r+s)/2}>1\).
A measure killed by \(\mathcal L\) consequently
has all positive-degree moments zero and is its
total mass times \(\delta_0\).
This proves uniqueness with zero total mass.
The second identity and injectivity of \(D_c\)
identify \(\ker(\alpha|_U)\) with
\(\ker\Phi_c=N_{\mathrm{ell}}\).

Under finite \(\mathcal X_2^+\), the latter kernel
vanishes.  The exact rank formula
\cite[Theorem 4.4, author version p.~27]{VenjakobIwasawa},
together with weak Leopoldt, gives
\[
 \operatorname{rank}_{\Lambda_2}A
     =r_2(L_1)=[L_1:K]=\frac{(p-1)^2}{w_K}.
\]
The maximal pro-\(p\) group comparison used here
is the \((p,S)\)-closed comparison at the start of
\cite[Section 4, author version p.~26]{VenjakobIwasawa}.
The unit-chart target has this same rank.
Equivariance makes the image an ideal after the
cyclotomic twist is absorbed.  The tame
decomposition of \(\mathbb Z_p[[G]]\) is a product
of copies of \(\Lambda_2\), and full rank makes
each ideal component nonzero.  A choice of a
nonzero element in every component gives the
claimed nonzerodivisor.
\end{proof}

These identities retain the radial and axis constraints
on the actual image.  In particular, for \(i,j\geq0\),
\[
 \alpha|_{P^iQ^jU}=(P^iQ^j)_*(\alpha|_U).
\]
This follows by restricting the Euler identity
successively to the disjoint interior shells.
No infinite geometric-series expansion at the axes
is required.  In the class-two question, the remaining
map is still
\[
 \mathcal J\circ(\alpha\widehat\otimes\alpha)
              \bigm|_{\widehat{\bigwedge}^{\,2}A}.
\]
The separate-factor operators \(\mathcal L\otimes1\)
and \(1\otimes\mathcal L\) do not commute with its
addition shears.  The displayed ideal description
therefore retains, rather than removes, this exact
tensor-image constraint.

\subsection{The finite elliptic Euler complexes and the actual kernel}
\label{subsec:cm-elliptic-euler-kernel}

There is a finite-level description of the precise arithmetic
image entering \(J_A\).  Retain the finite-\(\mathcal X_2^+\)
hypothesis and write
\[
 V_n=E[p^n],\qquad
 \alpha_n:A\longrightarrow\mathbb Z_p[V_n](1),\qquad
 A_n=\operatorname{im}\alpha_n.
\]
The transition on \(V_n\) is multiplication by \(p\).
Each \(A_n\) is its actual compact, finite free
\(\mathbb Z_p\)-lattice.

Use Goncharov's elliptic units \(\theta_E(x)\), and let
\(C_1(n)\) be their \(\mathbb Q_p\)-span for
\(0\ne x\in V_n\), inside \(L_n^\times\otimes\mathbb Q_p\).
Here \(B_2(F)\) denotes Goncharov's rational Bloch group.
It is generated by symbols \(\{z\}\), \(z\in\mathbb P^1(F)\),
with differential \(\delta\{z\}=(1-z)\wedge z\), set equal to
zero at \(0,1,\infty\). Its relations identify the two
specializations of \(\sum_i\{f_i\}\) along a connected curve
whenever \(\sum_i(1-f_i)\wedge f_i=0\) in its function field;
see \cite[Section 2.1, p.~10]{GoncharovEuler}.
For number fields this agrees rationally with the five-term
presentation through the canonical map stated there.
Let \(C_2(n)\) be the \(\mathbb Q_p\)-span of his
double elliptic units \(\theta_E(a,b,c)\), with
\(a,b,c\in V_n\) and \(a+b+c=0\), in
\(B_2(L_n)\otimes\mathbb Q_p\).
The ray field and these theta-value spans are described in
\cite[Definition 5.2, Proposition 5.3 and Definition 5.4,
p.~27]{GoncharovEuler}.
Its differential is
\begin{equation}\label{eq:cm-elliptic-triangle-delta}
 \delta\theta_E(a,b,c)
   =\theta_E(a)\wedge\theta_E(b)
    +\theta_E(b)\wedge\theta_E(c)
    +\theta_E(c)\wedge\theta_E(a),
\end{equation}
by \cite[Theorem 2.10(a), equation (38), p.~15]{GoncharovEuler}.
The differential of a triple with a zero entry vanishes;
no value of \(\theta_E(0)\) is needed in its image.
Put
\[
 \mathcal R_n^{\rm ell}
   =\operatorname{coker}\bigl(C_2(n)
                          \xrightarrow{\delta}\bigwedge^2C_1(n)\bigr),
 \qquad
 \mathcal D_n=\ker\bigl(J_n:\bigwedge^2A_n
                   \longrightarrow\mathbb Z_p[V_n\times V_n](2)\bigr),
\]
where \(J_n\) is the same pair of finite additive shears
as in Theorem~\ref{thm-ihara-cm-measure-class-two}.

\begin{theorem}\label{thm-ihara-cm-elliptic-euler-kernel}
There are natural equivariant identifications
\[
 A_n[1/p]=\operatorname{Hom}_{\mathbb Q_p}
                         (C_1(n),\mathbb Q_p(1)),
 \qquad
 \mathcal D_n[1/p]=\operatorname{Hom}_{\mathbb Q_p}
                         (\mathcal R_n^{\rm ell},\mathbb Q_p(2)).
\]
The transition \(\mathcal D_{n+1}\to\mathcal D_n\)
is induced by the actual pushforward
\(A_{n+1}\to A_n\).  Rationally, it is dual to the
natural map \(\mathcal R_n^{\rm ell}\to
\mathcal R_{n+1}^{\rm ell}\) induced by field extension
and the elliptic-unit distributions.  Finally,
\begin{equation}\label{eq:cm-J-kernel-elliptic-limit}
                       \ker J_A=\varprojlim_n\mathcal D_n.
\end{equation}
The inverse limit is taken over the integral
lattices \(\mathcal D_n\).
\end{theorem}

\begin{proof}
We first check the normalization linking the two primary
sources.  Scale the period lattice to
\(L=\mathbb Z\tau+\mathbb Z\), and write
\(z=a\tau+b\), \(q=e^{2\pi i\tau}\),
\(\xi=e^{2\pi iz}\).  Put
\(\eta_1=\eta(\tau)\), \(\eta_2=\eta(1)\).
The sigma product and the Legendre relation give
\[
 \sigma(z,L)=\frac{e^{\eta_2z^2/2}}{2\pi i}
       \xi^{-1/2}(\xi-1)
       \prod_{m\ge1}
       \frac{(1-q^m\xi)(1-q^m\xi^{-1})}{(1-q^m)^2},
 \qquad \eta_2\tau-\eta_1=2\pi i.
\]
The product identity follows from the zeros and the two
quasiperiods of \(\sigma\), with \(\sigma'(0)=1\)
fixing its constant.  Substitution in Nakamura's
\(\Theta(z,L)=\Delta(L)e^{-6\eta(z)z}\sigma(z,L)^{12}\),
using \(\eta(z)=a\eta_1+b\eta_2\), yields
\[
 \Theta(z,L)=q^{6a^2-6a+1}e^{12\pi ib(a-1)}
    (1-\xi)^{12}
    \prod_{m\ge1}(1-q^m\xi)^{12}(1-q^m\xi^{-1})^{12}.
\]
This is precisely the twelfth power of
\cite[equation (19), p.~7]{GoncharovEuler}.
Homogeneity removes the scaling of the lattice.
The root-of-unity ambiguity from torsion representatives
has zero Kummer character on \(H\).  Thus
\(\kappa_{\Theta(x)}=12\kappa_{\theta_E(x)}\);
the factor \(12\) is invertible because \(p\ge5\).

Nakamura's formulas are stronger than a moment identity.
By \cite[equation (3.5.1), p.~209, and
equations (4.11.3)--(4.11.5), p.~220]{Nakamura1995},
the actual finite coefficients satisfy
\begin{equation}\label{eq:cm-alpha-theta-finite}
 \alpha_n(h)(x)=12\kappa_{\theta_E(x)}(h)\quad(x\ne0),
 \qquad
 \alpha_n(h)(0)=-n\kappa_{p^{12}}(h).
\end{equation}
The latter formula also uses
\cite[Proposition (3.8), p.~210]{Nakamura1995}.
Ishii's special-lift measure is this measure, with basis
compatibility recorded in
\cite[Remark 2.6.1(3), p.~9]{Ishii}.
CM-unit invariance and the ray-field description in
\cite[p.~27]{GoncharovEuler} place these rational theta
classes over \(L_n\).

We verify that their restriction to \(H\) loses no
nonzero rational class.  Set
\(G_n=\operatorname{Gal}(\Omega/L_n)\) and
\(\Gamma_n=\operatorname{Gal}(L_\infty/L_n)\).
Finite-field Kummer theory injects the \(p\)-unit
space of \(L_n\) into \(H^1(G_n,\mathbb Q_p(1))\):
the relevant Kummer extensions are pro-\(p\) and
unramified outside \(p\), and hence lie in \(\Omega\).
The restriction kernel to \(H\) is the image of
\(H^1(\Gamma_n,\mathbb Q_p(1))\), which is zero.
Indeed, choose \(\gamma_0\) with
\(\chi_{\rm cyc}(\gamma_0)\ne1\).  Since \(\Gamma_n\)
is abelian, every cocycle \(f\) satisfies
\[
 (\chi_{\rm cyc}(\gamma_0)-1)f(\gamma)
       =(\chi_{\rm cyc}(\gamma)-1)f(\gamma_0),
\]
so it is a coboundary over \(\mathbb Q_p\).
This proves the required Kummer injectivity, including
the possible infinitely \(p\)-divisible kernel in the
base tower.

The nonzero coordinate functionals in
\eqref{eq:cm-alpha-theta-finite} span precisely
\(C_1(n)\); the origin coordinate is their negative
sum, since \(\alpha\) has total mass zero.
A proper rational image of \(A_n[1/p]\) in the dual
of \(C_1(n)\) would have a nonzero annihilator there,
contradicting the Kummer injectivity just proved.
This proves the first identification, with
\(A_n\) as its integral lattice.

For \(\eta\in\bigwedge^2A_n[1/p]\), let
\(B_\eta\) denote the alternating pairing on \(C_1(n)\)
under that identification.  The inverse-image formula
for the shears is
\[
 (J_n\eta)(x,y)=\eta(x,y-x)+\eta(x-y,y)-\eta(x,y).
\]
When \(x,y,x-y\ne0\), evenness
\(\theta_E(-u)=\theta_E(u)\) and
\eqref{eq:cm-alpha-theta-finite} give
\begin{equation}\label{eq:cm-J-elliptic-triangle}
 (J_n\eta)(x,y)
       =144 B_\eta\bigl(\delta\theta_E(x,y-x,-y)\bigr).
\end{equation}
When \(x=0\), \(y=0\), or \(x=y\), the coefficient
vanishes by alternation and evenness, independently
of the origin coefficient.  Every nondegenerate
zero-sum triple occurs in
\eqref{eq:cm-J-elliptic-triangle}.
Thus the rational kernel is exactly the dual of
\(\mathcal R_n^{\rm ell}\), with the second Tate
twist.  Its integral kernel \(\mathcal D_n\) is
closed and \(p\)-saturated because its target is
finite free over \(\mathbb Z_p\).

Here are the transition maps, including the origin.
For \(x\ne0\), the isogeny distribution gives, in
additive notation for units tensored with \(\mathbb Q_p\),
\[
 \theta_E(x)=\sum_{[p]y=x}\theta_E(y).
\]
This is the ordinary inclusion of the theta class at
the same torsion point into the next field.  Hence
pushforward \(A_{n+1}\to A_n\) is dual to
\(C_1(n)\hookrightarrow C_1(n+1)\).
At zero the exact calculation is
\[
 \sum_{[p]y=0}\alpha_{n+1}(h)(y)
   =-(n+1)\kappa_{p^{12}}(h)
         +\sum_{0\ne y\in E[p]}\kappa_{\Theta(y)}(h)
   =-n\kappa_{p^{12}}(h),
\]
using \cite[Proposition (2.2)(3), p.~204]{Nakamura1995}.
For double units, independence of the torsion exponent
and the sum over preimage triples are
\cite[Lemma 2.12, p.~17, and equation (41), p.~16]{GoncharovEuler}.
Their differential is the exterior square of the
unit inclusion: two chosen preimages determine the
third by the zero-sum condition.  This proves the
commuting diagram of complexes and the asserted
natural map on cokernels.

Finally, compactness and injectivity of \(\alpha\)
identify \(A\) with \(\varprojlim A_n\).
The coefficient quotients modulo \(p^r\), for all
\(n,r\), form a cofinal system of neighborhoods.
Completed tensor and exterior squares therefore give
\(\widehat{\bigwedge}^2A=\varprojlim\bigwedge^2A_n\).
The shear maps commute with these projections,
so taking their kernels proves
\eqref{eq:cm-J-kernel-elliptic-limit}.
\end{proof}

The transition just used has an explicit comparison
with arithmetic norms.  On a torsion point whose two
Tate coordinates are units,
\(\operatorname{Gal}(L_{n+1}/L_n)\) acts by
\((1+p^nu,1+p^nv)\), \(u,v\in\mathbb F_p\), and
its orbit is the entire \(p^2\)-element \([p]\)-fiber.
The distribution product is then the field norm.
If one coordinate is divisible by \(p\) and the other
is a unit, the arithmetic orbit has \(p\) elements,
each repeated \(p\) times in the norm, whereas the
isogeny fiber has \(p^2\) elements.  The all-chart
transition in the theorem is the isogeny distribution,
with the displayed correction at zero.

For the Gaussian and Eisenstein fields,
\cite[Theorem 5.16, p.~34]{GoncharovEuler} supplies a
surjective morphism from the Bianchi modular complex
at the ideal \((p^n)\) to the complex with target
\(\bigwedge^2\widehat C_1(n)\), where
\(\widehat C_1(n)=C_1(n)\oplus\mathbb Q_p\theta_E(0)\).
Compose its degree-two map with the exterior square
of the projection \(\widehat C_1(n)\to C_1(n)\)
that sends the formal \(\theta_E(0)\) to zero.
The differentials of degenerate triangles vanish,
so this is a surjective morphism to the exact Euler
complex used above.  One can equally send the formal
origin to its actual normalized class \(-n[p]\).
At a prime ideal \(\mathfrak P\),
\cite[Theorem 1.2, pp.~8--9]{GoncharovEuler} identifies
\[
 \operatorname{coker}\bigl(C_2(\mathfrak P)
       \longrightarrow\bigwedge^2C_1^{\rm un}(\mathfrak P)\bigr)
       =H^2_{\rm cusp}(\Gamma_1(\mathfrak P),\mathbb Q),
\]
where \(C_1^{\rm un}\) is the global-unit space.
Since the differential lands in that smaller exterior
square, this gives a canonical subspace of the full
unit cokernel after extension of scalars.  The
global-unit qualification is part of this precise map.

The remaining persistence issue has a concrete form.
Injectivity of the natural map on cokernels requires
\[
 \delta C_2(n+1)\cap\bigwedge^2C_1(n)=\delta C_2(n).
\]
The inclusions of unit spaces alone do not establish
this equality.  Moreover,
\eqref{eq:cm-J-kernel-elliptic-limit} is an equality of
integral lattices, so rational finite-level classes
must have compatible bounded duals to contribute to
the actual kernel.  The theorem supplies this exact
finite-level and inverse-limit comparison without
inferring such persistence from a dimension count.

\subsection{The centralizer pullback and its kernel}
\label{subsec:cm-actual-centralizer}

Let \(F\) be the geometric free pro-\(p\) group of the
once-punctured CM elliptic curve. The prime-to-\(p\) degree
of \(K(E[p])/L_1\) gives
\(K(E[p])\cap\Omega=L_1\), and restriction identifies
\(\operatorname{Gal}(K(E[p])\Omega/K(E[p]))\) with
\(G_1=\operatorname{Gal}(\Omega/L_1)\).
Ishii's kernel-field inclusion therefore defines the map
\[
 \rho:G_1\longrightarrow\operatorname{Out}(F)
\]
used here.
Put \(O=\rho(G_1)\), \(K=\ker\rho\), and let
\(\widetilde O\) be the inverse image of \(O\) in
\(\operatorname{Aut}(F)\).  The following pullback records the
arithmetic kernel without making a choice of automorphism lifts:
\[
 \mathcal P=\widetilde O\times_O G_1
    =\{(\alpha,g):[\alpha]=\rho(g)\}.
\]
Its geometric subgroup is
\(F\longrightarrow\mathcal P,\ f\longmapsto(\operatorname{inn}(f),1)\).
This is injective because \(F\) has trivial center.

\begin{proposition}\label{prop-ihara-cm-actual-centralizer-pullback}
There are exact identifications
\[
 C_{\mathcal P}(F)=\{(1,k):k\in K\}\simeq K,
 \qquad
 \mathcal P|_K=F\times K.
\]
For every closed subgroup \(A\subset F\),
\[
 N_{\mathcal P}(A)=N_{\widetilde O}(A)\times_O G_1.
\]
In particular, if \(V_A\subset O\) is the image of
\(N_{\widetilde O}(A)\), then the arithmetic normalizer image
is precisely \(\rho^{-1}(V_A)\).  It is open in \(G_1\) exactly
when \(V_A\) is open in \(O\).
\end{proposition}

\begin{proof}
Conjugation by \((\alpha,g)\) on the geometric subgroup is
the automorphism \(\alpha\).  It centralizes all of \(F\)
exactly when \(\alpha=1\), which forces \(g\in K\).
Above \(K\), every \(\alpha\) is inner.  The unique element
of \(F\) inducing it gives the displayed direct product,
with multiplication inherited from the pullback.

The same conjugation formula shows that an element normalizes
\(A\) exactly when \(\alpha(A)=A\).  This proves the
normalizer identity and its projection formula.  Finally
the continuous surjection \(G_1\to O\) has the quotient
topology, so a subgroup of \(O\) is open exactly when
its inverse image is open.
\end{proof}

Thus the geometric open-normalizer test factors through the
outer image \(O\).  To prove arithmetic faithfulness
from this pullback one must prove the further assertion
\(C_{\mathcal P}(F)=1\), or equivalently \(K=1\).
The proposition gives the exact map at that step.

There is also an arithmetic restriction on possible mixed
procyclic subgroups of the pullback.  Assume
\(\mathcal X_2^+\) is finite.  If \(A\subset F\times K\)
is closed procyclic and its projection to \(K\) is nontrivial,
then its normalizer in \(\mathcal P\) has trivial image
in \(\Gamma\).  Indeed the projection of any normalizer
element normalizes the nontrivial procyclic image of \(A\)
inside \(K\subset H\), so
Proposition~\ref{prop-ihara-cm-no-normalized-cyclic} applies.
Consequently a procyclic subgroup of \(F\times K\)
with open \(\Gamma\)-image normalizer must lie in \(F\).
This conclusion uses the centralizer pullback and
the arithmetic conjugation modules; it leaves the possible
nontrivial, infinitely generated kernel \(K\) as the
remaining centralizer question.

For completeness, the asserted infinite generation also
follows from those same modules.  If a nontrivial finitely
generated closed subgroup \(J\subset H\) were normalized
by a lift of \(\gamma\neq1\), choose the first nonzero
image of \(J\) in \(\gamma_dH/\gamma_{d+1}H\).
It is a finitely generated torsion-free
\(\mathbb Z_p\)-module preserved by \(\gamma\).
Its characteristic polynomial would be a nonzero
element of \(\Lambda_2\) annihilating that image,
contrary to the proved torsion-freeness of the
lower-central module.  Apply this to the normal subgroup
\(K\) to obtain the stated conclusion whenever \(K\neq1\).

\subsection{The examples over \(\mathbb Q(i)\) and
\(\mathbb Q(\sqrt{-3})\)}

We verify both arithmetic hypotheses of Ishii's theorem by
finite calculations, leaving its freeness hypothesis explicit.
The cases are those recorded in
\cite[paragraph after Remark~1.1.2, p.~3]{Ishii}.

\begin{proposition}\label{prop-ihara-cm-small-primes}
For \((K,p)=(\mathbb Q(i),5)\) and
\((\mathbb Q(\sqrt{-3}),7)\), the ray class field \(K(p)\) has
class number prime to \(p\), and \(K(p^2)\) has exactly two primes
above \(p\). For the reductions of
\(E:y^2=x^3-x\) at \(5\) and \(E:y^2=x^3+1\) at \(7\),
the Frobenius polynomials are respectively
\[
 U^2+2U+5,\qquad U^2+4U+7 .
\]
\end{proposition}
\begin{proof}
For a class-number-one imaginary quadratic field, the ray class
sequence gives
\[
 \operatorname{Gal}(K(p^n)/K)
  \simeq(\mathcal O_K/p^n)^\times/\mathcal O_K^\times .
\]
The units inject modulo \(p\), and the Chinese remainder map at
the two split primes gives degree
\((p^{n-1}(p-1))^2/w_K\).
At \(n=1\) this is \(4\) and \(6\), respectively.
The cyclotomic extension \(K(\mu_p)/K\) has degree \(p-1\) and
conductor dividing \(p\); hence
\[
 \mathbb Q(i)(5)=\mathbb Q(\zeta_{20}),\qquad
 \mathbb Q(\sqrt{-3})(7)=\mathbb Q(\zeta_{21}) .
\]
Equivalently, at level one the norm
\((u,v)\mapsto uv\) identifies
\((\mathbb F_p^\times)^2/\mathcal O_K^\times\)
with \(\mathbb F_p^\times\), since \(w_K=p-1\) in these two cases.

For \(K=\mathbb Q(i)\), take \(\pi=2+i\), \(\bar\pi=2-i\).
The isomorphism \(\mathcal O_K/\bar\pi^2\simeq\mathbb Z/25\)
sends \(i\) to \(7\). It sends \(\pi\) to \(9\), and
\(9^4\equiv11\not\equiv1\pmod {25}\).
The quotient
\((\mathcal O_K/\bar\pi^2)^\times/\mathcal O_K^\times\)
has order \(5\); the class of \(\pi\) generates it.
For \(K=\mathbb Q(\sqrt{-3})\), put
\(\omega=(-1+\sqrt{-3})/2\), \(\pi=3+\omega\), and
\(\bar\pi=2-\omega\). The quotient by \(\bar\pi^2\)
sends \(\omega\) to \(30\pmod {49}\), so \(\pi\) maps to \(33\).
Here \(33^6\equiv8\not\equiv1\pmod {49}\), and the corresponding
unit quotient has order \(7\).
In each case inertia at \(\mathfrak p\) supplies the first local
unit factor; the Frobenius at \(\mathfrak p\) supplies the generator
just calculated of the remaining quotient. The decomposition group
is therefore the full ray class group. Each of the two primes of
\(K\) above \(p\) has one extension to \(K(p^2)\).
This is the explicit reciprocity criterion in
\cite[Remark 2.15.1, p.~12]{Ishii}.

We next verify the prime-to-\(p\) class numbers. Minkowski's bound
provides representatives for every ideal class of norm at most
\[
 B_L=(4/\pi)^{r_2}\frac{[L:\mathbb Q]!}
 {[L:\mathbb Q]^{[L:\mathbb Q]}}\sqrt{|d_L|}
\]
\cite[Theorem 4.3, p.~70]{MilneANT}.
For \(L=\mathbb Q(\zeta_{20})\), its degree is \(8\),
\(|d_L|=2^8 5^6\), and \(\sqrt{|d_L|}=2000\).
The elementary estimate \(\pi>3\) gives
\(B_L<4375/288<16\).
The residue degree at \(2\) is \(4\), so the prime norms above
\(2\) equal \(16\). At \(3,7,11,13\) the residue degrees are
\(4,4,2,4\); their prime norms exceed the bound.
Only the primes above \(5\), of norm \(5\), can generate the
class group. The two primes above \(5\) have ramification index
\(4\) over \(\mathbb Q(i)\), and their fourth powers are the
principal ideals \((2+i)\) and \((2-i)\). The class group is
therefore generated by elements killed by \(4\).
Its order is prime to \(5\).

For \(L=\mathbb Q(\zeta_{21})\), its degree is \(12\),
\(|d_L|=3^6 7^{10}\), and \(\sqrt{|d_L|}=453789\).
Using \(\pi>31/10\) gives
\[
 B_L<
 \frac{8088368750000}{71887798161}<113.
\]
At \(2\) the residue degree is \(6\), giving norm \(64\).
At \(3\) the residue degree is \(6\), giving norm \(729\).
The primes above \(7\) have norm \(7\). Among unramified primes
with residue degree one below \(113\), the congruence
\(q\equiv1\pmod {21}\) leaves only \(q=43\).
For residue degree at least two, \(q^2<113\) restricts \(q\)
to \(2,3,5,7\), and \(5\) has residue degree \(6\).
Thus the primes of possible norm below the bound lie over
\(2,7,43\).

Let \(\xi=\zeta_7\) and
\(\alpha=\xi+\xi^2+\xi^4\). The identity
\(\alpha^2+\alpha+2=0\) shows that
\(|N_{L/\mathbb Q}(\alpha)|=64\).
Thus \((\alpha)\) is one of the primes above \(2\), and conjugation
shows that all of them are principal.
Let \(\zeta=\zeta_{21}\) and \(\beta=1+\zeta-\zeta^3\).
Its norm is \(43\). One direct computation is
\[
 \Phi_{21}(u)\equiv3u^2+4u+4\pmod {u^3-u-1},
 \qquad
 \operatorname{Res}(u^3-u-1,3u^2+4u+4)=43 .
\]
Consequently the primes above \(43\) are also principal.
The primes above \(7\) have sixth powers \((3+\omega)\) and
\((2-\omega)\). The class group is generated by elements killed
by \(6\); its order is prime to \(7\).

Finally, for \(y^2=x^3-x\) over \(\mathbb F_5\), the numbers of
solutions in \(y\) for \(x=0,1,2,3,4\) are
\(1,1,2,2,1\). Adding the point at infinity gives \(8\) points
and trace \(5+1-8=-2\).
For \(y^2=x^3+1\) over \(\mathbb F_7\), the corresponding numbers
are \(2,2,2,1,2,1,1\). There are \(12\) points and trace
\(7+1-12=-4\). These prove the two displayed polynomials for
the Frobenius endomorphisms of the reductions.
\end{proof}

\subsection{Locality in the two examples, with the unit calculation made explicit}

\begin{proposition}\label{prop-ihara-cm-locality}
For the two pairs of Proposition~\ref{prop-ihara-cm-small-primes},
put \(L=K(\mu_p)=K(p)\), and fix a prime \(\mathfrak p\) above \(p\).
The decomposition homomorphism is an isomorphism
\[
 G_{\mathbb Q_p(\mu_p)}^{(p)}
    \xrightarrow{\ \sim\ }\operatorname{Gal}(\Omega/L).
\]
\end{proposition}
\begin{proof}
Put \(\Delta=\operatorname{Gal}(L/K)\), and identify its
cyclotomic character with \(\omega\). Let
\(V=\mathcal O_L[1/p]^\times/p\). Kummer theory and
\(p\nmid h(L)\) identify \(V\) with \(H^1(G,\mu_p)\),
where \(G=\operatorname{Gal}(\Omega/L)\).
The two localization maps
\[
 V\longrightarrow
 L_{\mathfrak p}^{\times}/p\ \oplus\
 L_{\bar{\mathfrak p}}^{\times}/p
\]
are jointly injective. Indeed a unit in their joint
kernel would give a degree-\(p\) Kummer extension that
is split at the two primes above \(p\) and unramified
elsewhere, contradicting \(p\nmid h(L)\).

Complex conjugation exchanges the two primes.
Consequently localization at \(\mathfrak p\) alone is
injective on the image of
\(\mathcal O_{L^+}[1/p]^\times/p\).
The extension map from this real unit group is injective,
since norm followed by extension is multiplication by two.
Its dimension is \(p-1\), and its \(\Delta\)-representation
is the regular representation. In contrast \(V\) has
dimension \(p+1\) and representation
\[
 V\simeq\mathbb F_p[\Delta]\oplus\mathbb F_p
                      \oplus\mathbb F_p(1).
\]
The first two terms describe the free \(S\)-units, and the
last the \(p\)-power roots of unity. Hence the kernel of
localization at \(\mathfrak p\), being \(\Delta\)-stable,
can occur only in the characters \(1\) and \(\omega\).

The trivial-character component is generated by the
two units \(\pi,\bar\pi\) from \(K\). At \(\mathfrak p\),
\(\pi\) has valuation one and \(\bar\pi\) has nonzero
principal-unit class in \(\mathbb Q_p^\times/
(\mathbb Q_p^\times)^p\). The latter assertion is exactly
the conjugate of the congruence modulo \(p^2\) proved in
Proposition~\ref{prop-ihara-cm-small-primes}. The two local
classes are independent. They remain so after adjoining
\(\mu_p\), since that local extension has degree \(p-1\)
and its norm proves injectivity on classes modulo \(p\).
Thus the trivial-character part of the kernel is zero.

The \(\omega\)-component of \(V\) corresponds, after
Kummer untwisting, to \(H^1(G,\mathbb F_p)^\Delta\).
This has dimension two and is the inflation of
\(H^1(\Gamma,\mathbb F_p)\), where
\(\Gamma=\operatorname{Gal}(\bigcup_nK(p^n)/L)\).
The decomposition group in \(\Gamma\) is all of \(\Gamma\):
its image modulo \(p\) is already full by the calculation
at modulus \(p^2\), and a closed subgroup of \(\mathbb Z_p^2\)
surjecting modulo \(p\) is the whole group. Therefore
restriction to the local Galois group is injective on
this last character component as well.
We have proved that the whole localization map on \(V\)
is injective.

The local-to-global homomorphism \(Q\to G\), with
\(Q=G_{\mathbb Q_p(\mu_p)}^{(p)}\), is consequently
surjective: a proper closed image in a pro-\(p\) group
would be annihilated by a nonzero homomorphism to
\(\mathbb F_p\). Both \(H^1(G,\mathbb F_p)\) and
\(H^1(Q,\mathbb F_p)\) have dimension \(p+1\), so the
induced injection is an isomorphism.

Restriction \(H^2(G,\mu_p)\to H^2(Q,\mu_p)\) is
injective. The global group injects into the
\(p\)-torsion of the \(S\)-integer Brauer group, identified
by local invariants with
\(\{(a,b)\in\mathbb F_p^2:a+b=0\}\); localization at
\(\mathfrak p\) is projection to the first coordinate
and is injective on this group. These maps commute
with restriction in Galois cohomology.

For \(N=\ker(Q\to G)\), the five-term sequence now
gives \(H^1(N,\mathbb F_p)^G=0\).
A nontrivial pro-\(p\) group \(N\) has a nonzero
homomorphism to \(\mathbb F_p\). Its finite orbit
under the continuous pro-\(p\) action spans a nonzero
finite-dimensional representation of a finite
\(p\)-group, which has a nonzero fixed vector.
Thus \(H^1(N,\mathbb F_p)^G\ne0\) whenever \(N\ne1\).
The contradiction proves \(N=1\).
\end{proof}

This is the locality criterion
\cite[Theorem A.1, pp.~28--29]{IshiiThree} in these two
examples, with the real \(S\)-unit dimension and the
trivial-character component counted explicitly: the numerical
dimensions are \(4,6\) at \(p=5\), and \(6,8\) at \(p=7\), for the
real and complex groups respectively.

The same locality gives the nonvanishing of all the admissible
elliptic Soul\'e characters in these examples
(compare \cite[Corollary A.2, p.~29]{IshiiThree}). Here \(w_K=p-1\), so an admissible pair
satisfies \(m_1\equiv m_2\pmod{p-1}\). The local character is
\(\chi_{\mathrm{cyc}}^{m_1}\eta^{m_2-m_1}\), where \(\eta\)
is the unramified CM unit-root character. Its Frobenius
value is an algebraic number of complex absolute value
\(\sqrt p\), and hence is not a root of unity.
Local Tate duality gives
\[
 H^2(\mathbb Q_p(\mu_p),\mathbb Q_p(\boldsymbol m))=0
 \qquad(\boldsymbol m\in I_K):
\]
the dual representation has an invariant only when inertia
forces \(m_1=1\) and the unramified character then forces
\(m_2=1\), the excluded pair. Locality and prime-to-\(p\)
descent give global \(H^2\) finiteness. The nonvanishing
assertion follows from \cite[Theorem 2.8(2), pp.~9--10]{Ishii}.

\subsection{An unconditional abelian quotient for the two CM curves}

Let \(\Omega^*\subset\Omega\) be the pro-\(p\) field of
\cite[Proposition 2.13, p.~11]{Ishii}. Its field
identity is
\[
 \overline K^{\ker\rho_{X,p}}=K(E[p])\Omega^* .
\]
The finite extension \(K(E[p])/K(p)\) has degree prime to \(p\),
and its factor in the outer image is central. The action on
the CM Tate module gives \(L_\infty=\bigcup_nK(p^n)\subset\Omega^*\).
Thus the kernel of \(G=\operatorname{Gal}(\Omega/K(p))
\to\operatorname{Gal}(\Omega^*/K(p))\) is contained in
\(H=\operatorname{Gal}(\Omega/L_\infty)\).

\begin{proposition}\label{prop-ihara-cm-abelian-detection}
For \(E:y^2=x^3-x\) over \(K=\mathbb Q(i)\), \(p=5\), and
for \(E:y^2=x^3+1\) over \(K=\mathbb Q(\sqrt{-3})\), \(p=7\),
the joint elliptic Soul\'e map is injective:
\[
 A=H^{\mathrm{ab}}
   \longrightarrow\prod_{\boldsymbol m\in I_K}
                 \mathbb Z_p(\boldsymbol m),
 \qquad a\longmapsto(\kappa_{\boldsymbol m}(a))_{\boldsymbol m}.
\]
In particular,
\[
 \operatorname{Gal}(\Omega/\Omega^*)\subset
       \overline{[H,H]},
 \qquad
 \Omega^{\overline{[H,H]}}\subset\Omega^* .
\]
\end{proposition}
\begin{proof}
The arithmetic hypotheses used in this proof have been
established in Proposition~\ref{prop-ihara-cm-small-primes}.
By \cite[Theorem 2.8(2), p.~10]{Ishii},
\(\kappa_{\boldsymbol m}\) factors through \(A\), and
\cite[Lemma 4.1, p.~19]{Ishii} gives its nonvanishing for every
\(\boldsymbol m\in I_K\).

Write \(\Lambda_2=\mathbb Z_p[[S,T]]\) for the group ring
of \(\operatorname{Gal}(L_\infty/K(p))\). The construction
in \cite[Lemma 4.3 and Proposition 4.4, pp.~20--21]{Ishii} gives an
equivariant surjection from one rank-one module for each
tame character onto its component of \(A\). The ordinary
source components are copies of \(\Lambda_2\); the exceptional
component is \(\operatorname{Ann}_{\Lambda_2}\mathbb Z_p(1)\).
Their total rank is \([K(p):K]\), which equals the rank of \(A\).
Since the source is torsion-free, the surjection has zero
kernel. Consequently every tame-character component of \(A\)
is torsion-free of rank one over \(\Lambda_2\).

We spell out the rank-one separation argument, including the
exceptional ideal. Fix a tame component \(M\), choose
\(0\ne v\in M\), and use its rank-one fraction space to choose
\(0\ne b\in\Lambda_2\) with
\[
 bM\subset\Lambda_2v .
\]
This is possible by clearing the denominators of finitely
many \(\Lambda_2\)-generators. For \(a\in M\), write
\(ba=f_av\), \(f_a\in\Lambda_2\).

Choose the two local generators so that their nontrivial
CM-character values are \(u=1+p\). For the fixed tame
component, the pairs
\[
 m_1\equiv r_1\pmod{p-1},\qquad
 m_2\equiv r_2\pmod{p-1}
\]
with both coordinates sufficiently large form a Cartesian
grid in \(I_K\). Set \(t_i=u^{m_i}-1\).
Equivariance gives
\[
 b(t_1,t_2)\kappa_{\boldsymbol m}(a)
       =f_a(t_1,t_2)\kappa_{\boldsymbol m}(v).
\]
At a grid point where \(b(t_1,t_2)\ne0\),
\(\kappa_{\boldsymbol m}(v)\ne0\): otherwise the same relation
for every generator of \(M\) would force the nonzero character
\(\kappa_{\boldsymbol m}\) to vanish identically.
Thus, when all characters kill \(a\), \(f_a\) vanishes at
every grid point at which \(b\) is nonzero. The product
\(bf_a\) vanishes at every grid point, including those where
\(b=0\).

A bounded one-variable power series has only finitely many
zeros in \(p\mathbb Z_p\), unless it is zero, by Weierstrass
preparation. Applying this fact first with \(t_2\) fixed,
then to the coefficients as \(t_2\) varies, proves that a
bounded two-variable series vanishing on this Cartesian
grid is zero. Hence \(bf_a=0\), so \(f_a=0\), and
torsion-freeness gives \(a=0\). Applying this argument to
each tame component proves the injectivity.

The elliptic Soul\'e characters are obtained from the
metabelian geometric outer action, so they kill the actual
outer kernel. Its image in \(A\) is therefore zero by the
injectivity just proved. This is the first containment.
The field containment follows by Galois correspondence.
\end{proof}

This proof uses the explicit module structure and the
nonzero characters. It does not use the freeness assertion
in \cite[Conjecture 2.3]{Ishii}. The remaining subgroup
\(\overline{[H,H]}\) is explicit in the conclusion.

\subsection{The nonzero two-variable transgression}

\begin{proposition}\label{prop-ihara-cm-nonsplit}
For each of the two pairs in Proposition~\ref{prop-ihara-cm-small-primes},
put \(L=K(p)=K(\mu_p)\), \(L_\infty=\bigcup_nK(p^n)\),
\(G=\operatorname{Gal}(\Omega/L)\), and
\(H=\operatorname{Gal}(\Omega/L_\infty)\).
The exact sequence
\[
 1\longrightarrow H\longrightarrow G\longrightarrow
 \Gamma=\operatorname{Gal}(L_\infty/L)\simeq\mathbb Z_p^2
 \longrightarrow1
\]
has no continuous section. In fact, every pair of lifts to \(G\)
of a \(\mathbb Z_p\)-basis of \(\Gamma\) has a commutator detected
by a \(\Gamma\)-invariant homomorphism \(H\to\mathbb F_p\).
\end{proposition}
\begin{proof}
Let \(\Delta=\operatorname{Gal}(L/K)\), and write \(\omega\)
for its action on \(\mu_p\). Here \(\Delta\) has order \(p-1\)
and \(\omega\ne1\). Its action on \(\Gamma\) is trivial, since
\(L_\infty/K\) is abelian. A prime-to-\(p\) complement supplies
the \(\Delta\)-action on \(G\), and all invariant calculations
are independent of that choice.

Kummer theory and the already proved \(p\nmid h(L)\) give
\[
 H^1(G,\mu_p)\simeq\mathcal O_L[1/p]^\times/p .
\]
There are precisely two primes above \(p\), both fixed by
\(\Delta\). The rational \(S\)-unit representation is
\(\mathbb Q[\Delta]\oplus\mathbb Q\): the archimedean places
give the regular permutation representation, the two finite
places give two trivial representations, and the product
formula removes one trivial representation. Therefore the
nontrivial character \(\omega\) occurs once in its free part.
It occurs once more in the torsion subgroup \(\mu_p\).
Since \(p\nmid|\Delta|\), the integral character projectors
preserve these multiplicities upon reduction modulo \(p\).
Untwisting gives
\[
 \dim_{\mathbb F_p}H^1(G,\mathbb F_p)^\Delta=2.
\]

The comparison map from maximal pro-\(p\) group cohomology
to \'{e}tale cohomology is injective in degree two.
One can verify the needed injectivity by the five-term
sequence: a nonzero invariant homomorphism from the kernel
of the maximal pro-\(p\) quotient to a finite \(p\)-group
would produce a larger pro-\(p\) quotient. Thus
\[
 H^2(G,\mu_p)\hookrightarrow
 H^2_{\mathrm{\acute et}}(\mathcal O_L[1/p],\mu_p)
 \simeq\operatorname{Br}(\mathcal O_L[1/p])[p].
\]
The last isomorphism uses the vanishing of the class-group
term. Local Brauer invariants identify the last group with
\[
 \{(a,b)\in\mathbb F_p^2:a+b=0\}.
\]
The action of \(\Delta\) on these invariants is trivial,
because it fixes each of the two primes. On removing the
coefficient twist, it follows that
\[
 H^2(G,\mathbb F_p)^\Delta=0.
\]

The inflation map from \(H^1(\Gamma,\mathbb F_p)\) is
injective and both it and \(H^1(G,\mathbb F_p)^\Delta\)
have dimension two. It is consequently an isomorphism.
Taking \(\Delta\)-invariants in the Hochschild--Serre
five-term sequence now gives an isomorphism
\[
 d_2:\operatorname{Hom}(H,\mathbb F_p)^{\Gamma,\Delta}
       \xrightarrow{\ \sim\ }
       H^2(\Gamma,\mathbb F_p)\simeq\mathbb F_p .
\]
Choose \(\varphi\) with \(d_2\varphi\ne0\). The quotient
of \(G\) by \(\ker\varphi\) is the associated central
extension of \(\Gamma\) by \(\mathbb F_p\).
For coordinates \((a,b)\) on \(\Gamma\), the cocycle
\[
 ((a,b),(a',b'))\longmapsto ab'\pmod p
\]
represents a generator of \(H^2(\Gamma,\mathbb F_p)\).
Its alternating part has value one on a basis. Hence
\(\varphi([\widetilde\gamma_1,\widetilde\gamma_2])\ne0\)
for every pair of lifts of a basis. In particular the
lifts cannot commute, and a section cannot exist.
\end{proof}

This is the specific obstruction to using two commuting
arithmetic lifts in these examples. It agrees with Ishii's
construction, in which \([\gamma_1,\gamma_2]\) supplies the
trivial tame-character component of the abelianized kernel
\cite[\S4.1--4.2]{Ishii}. It is a different invariant from
the semilinear fixed-part calculation of
Proposition~\ref{prop-ihara-cm-plus}: that calculation concerns
the coefficient-ring action on a module, while \(d_2\) records
the class of the group extension.

\subsection{The cyclotomic descent map}

Continue with either of the two explicit pairs, and put
\[
 L_\infty=K(p^\infty),\qquad
 L_{\mathrm c}=K(\mu_{p^\infty}),\qquad
 \Gamma_{\mathrm a}=\operatorname{Gal}(L_\infty/L_{\mathrm c}).
\]
The Weil-pairing identity \(\chi_1\chi_2=\chi_{\mathrm{cyc}}\)
identifies \(\Gamma_{\mathrm a}\) with the subgroup generated
by \(\gamma_1\gamma_2^{-1}\). Thus the actual group-ring quotient is
\[
 \mathbb Z_p[[S,T]]\longrightarrow\mathbb Z_p[[Z]],
 \qquad S\longmapsto Z,\quad T\longmapsto Z,
 \qquad \ker=(S-T).
\]
Complex conjugation exchanges \(\gamma_1,\gamma_2\), inverts
\(\Gamma_{\mathrm a}\), and acts trivially on the cyclotomic
quotient.

Put \(H_{\mathrm c}=\operatorname{Gal}(\Omega/L_{\mathrm c})\)
and \(\mathfrak X_{\mathrm c}=H_{\mathrm c}^{\mathrm{ab}}\).
The exact sequence
\(1\to H\to H_{\mathrm c}\to\Gamma_{\mathrm a}\to1\)
splits, since \(\Gamma_{\mathrm a}\simeq\mathbb Z_p\) is
projective in the category of pro-\(p\) groups. Abelianizing
this semidirect product gives the canonical exact sequence
\[
 0\longrightarrow A_{\Gamma_{\mathrm a}}
  \longrightarrow\mathfrak X_{\mathrm c}
  \longrightarrow\Gamma_{\mathrm a}\longrightarrow0.
\]
Taking fixed parts for complex conjugation is exact, because
two is invertible, and \(\Gamma_{\mathrm a}^+=0\). Hence
\[
 \mathfrak X_{\mathrm c}^+
 \simeq\bigl(A/(S-T)A\bigr)^+
 \simeq A^+/(S-T)A^- .
\]
For the last equality, every fixed quotient class has a
fixed lift by averaging. Moreover, if \((S-T)a\) is fixed,
it equals \((S-T)(a-ca)/2\). This proves the asserted kernel
without assuming that \(A^+\) is a module over the whole
two-variable ring.

Let \(X_{\mathrm c}\) be the unramified abelian pro-\(p\)
module over \(L_{\mathrm c}\), and let \(I_{\mathrm c}\)
be the closed subgroup of \(\mathfrak X_{\mathrm c}\)
generated by inertia at the primes above \(p\).
The exact ramification quotient is
\[
 0\longrightarrow I_{\mathrm c}^+
 \longrightarrow\mathfrak X_{\mathrm c}^+
 \longrightarrow X_{\mathrm c}^+\longrightarrow0.
\]
Thus the class-group fixed part is reached through both
the displayed anti-cyclotomic coinvariants and this
explicit inertia quotient.

\begin{proposition}\label{prop-ihara-cm-unramified-zero}
For the two explicit examples, \(X_{\mathrm c}^+=0\).
In addition, the full unramified abelian pro-\(p\)
module over \(L_\infty\) is zero.
\end{proposition}
\begin{proof}
Write \(L_r=K(\mu_{p^r})\) and \(L_r^+\) for its real
subfield. Extension of ideals and norm identify the
\(p\)-primary class group of \(L_r^+\) with the fixed
part of that of \(L_r\): their composites are multiplication
by two, and extension followed by norm on a fixed class
is also multiplication by two. The initial real class
group therefore has order prime to \(p\).

Each extension \(L_{r+1}^+/L_r^+\) is cyclic of degree
\(p\) and has exactly one ramified prime, the unique
prime above \(p\), which is totally ramified.
Indeed \(p\) splits into two primes in \(K\), and complex
conjugation exchanges the two primes in \(L_r\);
passing to the real field identifies them. The local
cyclotomic tower is totally ramified.

Here is the class-field induction. In a cyclic degree-\(p\)
extension \(F'/F\) with just one totally ramified prime,
suppose the \(p\)-class group of \(F\) is zero.
The Hilbert \(p\)-class field \(B\) of \(F'\) is Galois
over \(F\), with a finite \(p\)-group \(P\). Its inertia
subgroup at that prime has order \(p\), since \(B/F'\)
is unramified. The normal closure of this inertia is
all of \(P\): a nontrivial unramified quotient would
have a cyclic quotient of order \(p\), contrary to
the assumption on \(F\). Thus \(P\) is normally
generated by one element, so \(P/\Phi(P)\) is cyclic,
and the Burnside basis theorem makes \(P\) cyclic.
Its inertia is then \(P\), which has order \(p\);
therefore \(B=F'\). Induction proves that every
\(p\)-class group of \(L_r^+\) is zero. Passing to
norm limits gives \(X_{\mathrm c}^+=0\).

For the second assertion, use the proved locality
isomorphism of Proposition~\ref{prop-ihara-cm-locality}.
Let \(I_{\mathfrak p}\subset G\) be local inertia.
Then \(G/I_{\mathfrak p}\simeq\mathbb Z_p\), the
maximal pro-\(p\) unramified local quotient.
Under \(G\to\Gamma=\operatorname{Gal}(L_\infty/L)\),
the inertia image is exactly the first principal-unit
factor \(\mathbb Z_p\times0\). This is the ray-class
reciprocity map; the quotient is the second
\(\mathbb Z_p\)-factor. Since decomposition is all
of \(\Gamma\), the induced map
\[
 G/I_{\mathfrak p}\longrightarrow
 \Gamma/\operatorname{im}(I_{\mathfrak p})
\]
is a surjection between two copies of \(\mathbb Z_p\),
and hence an isomorphism. Its kernel calculation
gives \(H\subset I_{\mathfrak p}\).

Every finite unramified pro-\(p\) extension of
\(L_\infty\) descends to a finite layer as an extension
unramified outside \(p\); its normal closure over \(L\)
is still a \(p\)-extension and lies in \(\Omega\).
In \(\Omega/L_\infty\), the inertia subgroup at
\(\mathfrak p\) is \(H\cap I_{\mathfrak p}=H\).
An unramified quotient must kill it and is therefore
trivial. This proves the assertion about the full
unramified abelian module.
\end{proof}

\subsection{The two-variable cup edge}

The extension class affects the precise cohomological map.
For a finite coefficient module \(B\) on which \(H\) acts
trivially, the Hochschild--Serre sequence for
\(1\to H\to G\to\Gamma\to1\), using
\(\operatorname{cd}_p(H)=1\)
(Propositions~\ref{prop-ihara-cm-finite-plus-free}
and~\ref{prop-ihara-cm-unramified-zero}) and
\(\operatorname{cd}_p(\Gamma)=2\), gives
\[
 0\longrightarrow
 \operatorname{coker}\!\left(
  H^1(H,B)^\Gamma\xrightarrow{d_2}H^2(\Gamma,B)\right)
 \longrightarrow H^2(G,B)
 \longrightarrow H^1(\Gamma,H^1(H,B))
 \longrightarrow0 .
\]
The first arrow is inflation. The differential \(d_2\)
is the extension transgression calculated in
Proposition~\ref{prop-ihara-cm-nonsplit}.
For a \(\Gamma\)-module \(M\), put \(D_i=\gamma_i-1\).
The two-variable Koszul complex computes the right
side as
\[
 H^1(\Gamma,M)=
 \frac{\{(m_1,m_2):D_2m_1=D_1m_2\}}
      {\{(D_1m,D_2m):m\in M\}} .
\]
For \(B=\mathbb Z/p^n(2)\), complex conjugation acts on
this complex by \(c\) in degree zero, by
\((m_1,m_2)\mapsto(cm_2,cm_1)\) in degree one,
and by \(-c\) in degree two. The sign in degree two
comes from exchanging the two generators.
In particular the fixed part of the inflated term is
zero, whereas the fixed part of the edge is represented
by the equation
\[
 D_2m=D_1cm
\]
modulo \(D_1M^+\). These explicit maps identify what
must replace the procyclic coinvariant calculation
in a two-variable cup argument.

\subsection{An explicit nonzero commutator in finite geometric quotients}
\label{subsec:cm-low-class-two}

This computation specifies a small nonabelian quotient of the
outer image.  Its definition does not assert detection of the full
class-two quotient of the arithmetic source.
Let \(\Pi=\pi_1^{(p)}((E-\{O\})_{\bar K})\), with descending central
series \(\Pi(n)\), and put
\[
 P=\Pi/\Pi(13),\qquad
 P_r=P/\overline{\langle x^{p^r}:x\in P\rangle}\quad(r\geq1).
\]
These are characteristic quotients of \(\Pi\). The successive
lower-central quotients of \(P_r\) are finitely generated abelian
groups of exponent dividing \(p^r\), so every \(P_r\) is a finite \(p\)-group.
The field identity~\eqref{eq:cm-radical-outer-field} gives the
actual induced outer map \(\rho_H:H\longrightarrow\operatorname{Out}(\Pi)\):
indeed, restriction identifies
\(\operatorname{Gal}(K(E[p])\Omega/K(E[p]))\) with
\(\operatorname{Gal}(\Omega/L_1)\), because the intersection is
\(L_1\), and the outer action factors through its quotient
\(\operatorname{Gal}(\Omega^*/L_1)\).
Define the finite image
\[
 Q_r=\operatorname{im}\bigl(H\xrightarrow{\rho_H}
                              \operatorname{Out}(P_r)\bigr).
\]

\begin{proposition}\label{prop-ihara-cm-small-nonabelian-image}
For every class-number-one imaginary quadratic \(K\), every
split \(p\geq5\), and every \(E/K\) as above, all \(Q_r\) have
nilpotency class at most two.  They are nonabelian for all
sufficiently large \(r\).
\end{proposition}

\begin{proof}
We first give the rational Lie calculation.
Let \(L\) be the free Lie algebra over \(\mathbb Q\) on \(a,b\).
Let \(D_{rs}\) denote its space of derivations with
\[
 D(a)\in L_{r+1,s},\qquad D(b)\in L_{r,s+1},\qquad
                         D([a,b])=0.
\]
For a Lyndon word \(w\), write \([w]\) for its standard bracket:
split off its longest proper Lyndon suffix and bracket
recursively, with \(a<b\).
The following coefficient vectors define \(d\in D_{22}\) and
\(e,f\in D_{33}\).  The entries of each row are coefficients in
the displayed ordered Lyndon basis:
\[
\begin{array}{c|c|r@{\,,\,}r@{\,,\,}r@{\,,\,}r@{\,,\,}r}
 &\text{ordered basis}&\multicolumn{5}{c}{\text{coefficients}}\\ \hline
d(a)&[aaabb],[aabab]&\multicolumn{5}{c}{(-2,-1)}\\
d(b)&[aabbb],[ababb]&\multicolumn{5}{c}{(2,3)}\\
e(a)&[aaaabbb],[aaababb],[aaabbab],[aabaabb],[aababab]
       &1&-5&-6&1&-2\\
e(b)&[aaabbbb],[aababbb],[aabbabb],[aabbbab],[abababb]
       &-1&4&6&8&0\\
f(a)&[aaaabbb],[aaababb],[aaabbab],[aabaabb],[aababab]
       &-3&-9&-6&-3&-2\\
f(b)&[aaabbbb],[aababbb],[aabbabb],[aabbbab],[abababb]
       &3&12&6&0&8
\end{array}
\]
Direct expansion gives
\(d([a,b])=e([a,b])=f([a,b])=0\).
The boundary map
\[
 L_{r+1,s}\oplus L_{r,s+1}\longrightarrow L_{r+1,s+1},
 \qquad (u,v)\longmapsto[u,b]+[a,v],
\]
is surjective: a free Lie algebra generated by \(a,b\) is the
sum of \([a,L]\) and \([b,L]\) in every degree greater than one.
The multigraded Witt formula gives
\[
 \dim L_{3,2}=\dim L_{2,3}=2,\quad \dim L_{3,3}=3,
 \qquad
 \dim L_{4,3}=\dim L_{3,4}=5,\quad \dim L_{4,4}=8.
\]
Thus \(\dim D_{22}=1\) and \(\dim D_{33}=2\).
The displayed nonzero \(d\) spans \(D_{22}\);
the last two coefficients of \(e(b)\) and \(f(b)\), namely
\((8,0)\) and \((0,8)\), show that \(e,f\) are independent and hence form a basis of \(D_{33}\).

To verify injectivity of the bracket map, only two associative
word coefficients are needed.  Expansion by the derivation rule
gives
\[
\begin{array}{c|rr}
 \text{coefficient in the image of }a &[d,e]&[d,f]\\ \hline
 aaaaabbabbb&-2&6\\
 aaaababbabb&-22&18
\end{array}
\qquad
\det\begin{pmatrix}-2&6\\-22&18\end{pmatrix}=96.
\]
Consequently \([d,\cdot]:D_{33}\longrightarrow D_{55}\) is
injective over \(\mathbb Q_p\), for every \(p\).
All equalities here are integral free-associative-algebra
identities; the Lyndon bases, the boundary equations and the
coefficients above were checked by exact computation.

We now identify the arithmetic classes to which this calculation
applies.  By \cite[Theorem 2.8 and Lemma 2.10, pp.~9--10]{Ishii},
\(\kappa_{(2,2)}\) and \(\kappa_{(3,3)}\) are nonzero on the
weight-four and weight-six graded quotients, respectively.
Their nonvanishing uses the proven finiteness of the
second cohomology groups with Tate twists two and three.
The CM character decomposition of the rational graded pieces
is semisimple by \cite[Proposition 2.2, p.~6]{Ishii}.
It therefore supplies nonzero rational classes of pure
bidegrees \((2,2)\) and \((3,3)\).
Clearing their denominators gives integral graded classes,
represented by actual elements \(h_4\in F^4H\) and
\(h_6\in F^6H\).
These elements are not asserted to satisfy exact eigen-equations
under conjugation.

The symplectic derivation comparison
\cite[Proposition 3.3(4), pp.~12--14]{IshiiLie} identifies these
two outer graded classes with nonzero elements of \(D_{22}\)
and \(D_{33}\).  Its inner kernel is generated by
\(\operatorname{ad}[a,b]\) in bidegree \((1,1)\);
it has zero component in bidegrees \((2,2),(3,3),(5,5)\).
The calculation therefore proves that
\([h_4,h_6]\) has nonzero outer class in weight ten.
In particular its image in \(\operatorname{Out}(P)\) is nontrivial.

By \cite[Proposition 2.2(1), p.~6]{Ishii}, the weight-one,
weight-two, and weight-three arithmetic graded pieces vanish.
Thus \(\rho_H(H)\subseteq F^4\operatorname{Out}(\Pi)\).
Centrality of the weight filtration gives
\[
 \rho_H(\gamma_3H)\subseteq F^{12}\operatorname{Out}(\Pi)
       =\ker\bigl(\operatorname{Out}(\Pi)\longrightarrow
                              \operatorname{Out}(\Pi/\Pi(13))\bigr).
\]
Every \(Q_r\) consequently has class at most two.

Finally, the natural map
\(\operatorname{Out}(P)\longrightarrow
 \varprojlim_r\operatorname{Out}(P_r)\) is injective.
To see this, suppose an automorphism is inner modulo every
power subgroup defining \(P_r\).  For each \(r\), its possible
conjugating elements form a nonempty closed subset of the
compact group \(P\), and these subsets are nested.
Their intersection contains a conjugator on \(P\), since
the intersection of those power subgroups is trivial.
The latter assertion follows because every finite quotient of
the pro-\(p\) group \(P\) has finite \(p\)-power exponent.
Hence the nontrivial outer image of \([h_4,h_6]\) survives
in some \(\operatorname{Out}(P_r)\) and in every later one.
This proves the proposition.
\end{proof}

The proposition gives an explicit nonzero central bracket in
the actual finite outer images.  Its source is the displayed
homomorphism \(H\to Q_r\); it does not identify the kernel of
the different homomorphism \(H\to H/\gamma_3H\).

\subsection{What the geometric common kernel gives}
\label{subsec:cm-geometric-common-kernel}

Write \(\Pi=\widehat{\langle x,y\rangle}\) for the geometric
fundamental group of a once-punctured elliptic curve and
\[
 R_{\mathrm{geom}}=
 \bigcap_\ell\ker(\Pi\longrightarrow\Pi^{(\ell)}).
\]
For cusp inertia \(I=\overline{\langle[x,y]\rangle}\), one has
\(I\cap R_{\mathrm{geom}}=1\). Indeed, for every \(n\geq1\)
the homomorphism to \(\operatorname{UT}_3(\mathbb Z/\ell^n)\)
sending \(x\) to \(1+E_{12}\) and \(y\) to \(1+E_{23}\)
sends \([x,y]\) to \(1+E_{13}\), of order \(\ell^n\).
The map \(\widehat{\mathbb Z}\to I\) is consequently injective:
each nonzero component \(\alpha_\ell\) is detected modulo some
\(\ell^n\). This also proves the asserted intersection, for every
conjugate of \(I\).

The arithmetic outer kernel occurs in the quotient row of the
fundamental exact sequence. More precisely, for
\[
 1\longrightarrow\Pi^{(p)}\longrightarrow
 \pi_1(X)^{(p,\mathrm{geom})}\longrightarrow G_K\longrightarrow1
\]
and \(N=\ker(\rho_{X,p})\), the inverse image of \(N\) equals
\(\Pi^{(p)}C\), where \(C\) is the centralizer of \(\Pi^{(p)}\)
in the middle group. To check this equality, take an element
above \(N\). Its action on \(\Pi^{(p)}\) is conjugation by some
\(u\in\Pi^{(p)}\); multiplication by \(u^{-1}\) places it in \(C\).
The converse follows by reversing this operation.
Since the center of the rank-two free pro-\(p\) group is trivial,
\(C\to N\) is an isomorphism. Thus Theorem~\ref{thm-ihara-geometric-procyclic-recognition} identifies the
procyclic subgroups of \(R_{\mathrm{geom}}\) with open arithmetic
normalizer image, while the displayed isomorphism places \(N\)
in the centralizer \(C\). A proof using that
recognition assertion to annihilate \(N\) still requires a map
from a nontrivial element of \(C\) to a subgroup to which the
recognition assertion applies. No such map is established here.

The limitation of that particular input also has an explicit
group-theoretic test. Start with an action \(G\to\operatorname{Aut}(\Pi)\)
and its extension \(\Pi\rtimes G\), and choose a nontrivial pro-\(\ell\)
group \(D\). Pull back by the projection
\(q:G\times D\to G\). The pulled-back extension is
\((\Pi\rtimes G)\times D\). For every subgroup \(A\subset\Pi\),
its normalizer in this extension is
\(N_{\Pi\rtimes G}(A)\times D\). Its image in \(G\times D\)
is therefore the inverse image under \(q\) of the old normalizer
image. Such an inverse image is open exactly when the original
image is open: one implication is continuity, and the converse
follows because \(q\) is an open quotient map. Every recognition
assertion expressed by these normalizer images is consequently
preserved. The new outer action is \(\rho\circ q\), with kernel
\(\ker(\rho)\times D\). Thus this recognition input alone leaves
an arbitrary factor \(D\) in the arithmetic outer kernel.
This calculation concerns the stated group extension; it claims
no realization of the pullback as a number-field Galois action.

\subsection{What remains open in the elliptic case}

For the two examples just computed, Ishii's generation theorem
applies: its cohomological input follows from the two arithmetic
hypotheses by \cite[Lemma 1.5, p.~3]{IshiiLie}.
The source group is free by Proposition~\ref{prop-ihara-cm-finite-plus-free}
and the vanishing proved above for these examples. Freeness of the
arithmetic graded Lie algebra in Ishii's proposed presentation remains
open for these two fields.
For the other class-number-one CM fields, the explicit Pollack
relation above proves that the proposed free presentation must
be replaced by a presentation incorporating relations.
The weighted-completion map is a surjection onto the unipotent
outer image; its injectivity is precisely an additional assertion,
as the known Pollack relation demonstrates in the indicated
bidegree. This gives a specific morphism to test, rather than
an inference from the existence of elliptic polylogarithms.

For the diagonal characters \(\kappa_{(m,m)}\), Ishii and Goto
had already proved explicit factorizations through cyclotomic
Soul\'e characters and Bernoulli numbers, together with a diagonal
Coleman--Ihara formula
\cite[Theorem~1.7 and Corollary~1.10]{IshiiGotoFactorization}.
Goto and Ishii's more recent Coleman--Ihara formula
\cite[Theorem 1.1 and Corollary 5.5]{GotoIshii2026}
expresses restrictions of elliptic Soul\'e characters to local
reciprocity images through two-variable Coates--Wiles
homomorphisms and Katz \(p\)-adic \(L\)-values. Its domain is the
norm limit of semilocal principal units, and its target is a
one-dimensional character. Sano and Venjakob's extended
interpolation formula
\cite[Theorem 1.2.1, p.~3, and Theorem 2.4.1, p.~8]{SanoVenjakob2026}
uses \(V_\chi=\chi_{\mathrm{cyc}}\chi^{-1}\) with
\(\chi=\psi^k\bar\psi^j\). The Weil-pairing identity
\(\psi\bar\psi=\chi_{\mathrm{cyc}}\) identifies the exponents of
\(V_\chi\) with \((1-k,1-j)\). Hence the positive target
\((m_1,m_2)\) has \(k=1-m_1\leq0\), \(j=1-m_2\leq0\).
Its comparison is the noncritical one in
\cite[Corollary 2.4.7, pp.~9--10]{SanoVenjakob2026};
the source does not assert nonvanishing of every such regulator.
Theorem~\ref{thm-ihara-cm-finite-plus-abelian} gives the abelian component
fields through the exact Kummer pairing. Full nonabelian faithfulness
remains open, including for the two examples. A homogeneous Pollack
relation gives an element whose outer image lies deeper in the
weight filtration. An element of the group kernel requires a correction
inside the correspondingly deeper filtration of the source. The required
strictness of the filtered outer map is not proved here: rational
generation of each graded piece allows denominators that can grow
without bound during successive corrections.

\section{The degree-seven geometric detector}
\label{sec:geometric-detector}

We give the tensor calculation used in the geometric normalizer
argument, and identify the published representation-theoretic input.
Let $V_g$ be the rational symplectic homology of an oriented genus-$g$
surface with one boundary component. Write $\mathfrak h_{g,1}(k)$
for the degree-$k$ derivations of the free Lie algebra on $V_g$
which annihilate its symplectic boundary element, and let
$J_{g,k}$ be the rational image of the degree-$k$ Johnson homomorphism.
The symplectic identification of a derivation $D$ with its tensor is
\[
 T_D=\sum_{i=1}^g\bigl(x_i\otimes D(y_i)-y_i\otimes D(x_i)\bigr).
\]
Thus $T_D\in V_g^{\otimes(k+2)}$.
For a matching $C$ of positions $1,\ldots,8$, define
\[
 K_C(u_1\otimes\cdots\otimes u_9)
  =\left(\prod_{(i,j)\in C}\langle u_i,u_j\rangle\right)u_9.
\]
Each pairing is ordered with $i<j$.
Morita--Sakasai--Suzuki's five-term detector
\cite[Proposition~4.1, p.~11]{MSS2026} is
\begin{align*}
 R={}&-2K_{(12)(35)(47)(68)}
       +2K_{(12)(36)(47)(58)}\\
    &+2K_{(12)(36)(48)(57)}
       +2K_{(12)(37)(46)(58)}
       +K_{(13)(26)(47)(58)}.
\end{align*}

\begin{proposition}\label{prop-ihara-johnson-seven-detector}
For every $g\geq3$, $R(J_{g,7})=0$. The same identity holds
after scalar extension to every $\mathbb Q_\ell$.
\end{proposition}
\begin{proof}
We reconstruct the vanishing from six explicit brackets and the
older stable multiplicity bound in
\cite[proof of Theorem~7.5(iv), author pp.~29--30]{MSS2015}.
That bound says that the standard-representation isotypical
part of $J_{G,7}$ has multiplicity at most six for sufficiently
large $G$. The source obtains it from multiplicities $10,3$
in $\mathfrak h_{G,1}(7)$ and its boundary ideal, Enomoto--Satoh
ranks $3,2$, and the zero intersection in its
Proposition~3.5(ii), author pp.~16--17.

Take $G$ in that stable range, with $G\geq5$, and put
$e_0=x_1,e_1=y_1,\ldots,e_8=x_5,e_9=y_5$.
For an ordered triple $t=(i,j,k)$ set
\[
 \delta_t(z)=\langle z,e_i\rangle[e_j,e_k]
       +\langle z,e_j\rangle[e_k,e_i]
       +\langle z,e_k\rangle[e_i,e_j].
\]
The identification $\bigwedge^3V_G=J_{G,1}$ places these
vectors in the degree-one Johnson image. Use the following
six sequences of triples:
\[
\begin{array}{c|lllllll}
1&(3,7,5)&(1,2,0)&(9,8,6)&(6,8,5)&(2,4,7)&(9,0,3)&(4,6,7)\\
2&(9,5,0)&(6,4,7)&(6,2,0)&(6,5,8)&(7,3,8)&(1,4,3)&(9,2,7)\\
3&(1,3,4)&(4,2,0)&(5,7,0)&(9,2,7)&(5,6,8)&(5,3,0)&(1,4,6)\\
4&(0,1,4)&(3,5,0)&(9,0,5)&(2,3,9)&(4,6,8)&(8,1,0)&(2,7,1)\\
5&(3,7,0)&(4,9,6)&(3,5,2)&(7,3,8)&(6,7,2)&(0,8,9)&(1,2,6)\\
6&(5,4,0)&(0,8,1)&(5,2,3)&(7,4,3)&(0,4,1)&(6,5,2)&(6,7,9)
\end{array}
\]
For row $r$, define $Z_{r,1}=\delta_{t_1}$ and recursively
$Z_{r,j}=[Z_{r,j-1},\delta_{t_j}]$; put $Z_r=Z_{r,7}$.
The Johnson image is a Lie subalgebra, so $Z_r\in J_{G,7}$.
Every tensor term of $Z_r$ has torus weight $x_1$.

In order, take the six contraction matchings
\[
\begin{array}{lll}
(12)(34)(57)(68),&(12)(34)(58)(67),&(12)(35)(47)(68),\\
(12)(36)(47)(58),&(12)(36)(48)(57),&(12)(37)(46)(58).
\end{array}
\]
Their values on $T_{Z_r}$ are multiples of $x_1$, with coefficient
matrix
\[
 A=\begin{pmatrix}
18&12&-2&15&-7&-10\\
0&3&0&-4&4&0\\
15&-24&3&2&-5&6\\
-17&14&-10&11&-11&-4\\
-3&-10&2&-15&3&16\\
2&-16&-1&2&-3&0
\end{pmatrix},\qquad \det A=-203784.
\]
The five-term evaluations give $R(T_{Z_r})=0$ for all six rows.
All these integer entries are obtained by the following finite
recursion, which also specifies the calculation completely.
Represent a word $w=e_{i_1}\cdots e_{i_m}$ in the free associative
algebra, use $[v,w]=vw-wv$, and extend a derivation by
\[
 D(w)=\sum_{j=1}^m e_{i_1}\cdots e_{i_{j-1}}
                    D(e_{i_j})e_{i_{j+1}}\cdots e_{i_m}.
\]
Apply this identity to $[D,E](e_i)=D(E(e_i))-E(D(e_i))$ at each
of the six bracket steps. Form $T_{Z_r}$ by the displayed tensor
identification and apply the four scalar pairings for each matching.
The nonzero tensor supports in the six rows have respectively
$22896,43902,57276,33768,26082,27990$ words. The recurrence gives
$Z_r(\sum_i[x_i,y_i])=0$, the stated weights, the matrix $A$ and
the six zero $R$-values. This recursion was carried out over $\mathbb Z$ by exact
computation.

Let $e_V$ be the symplectic-equivariant projection onto the
standard-representation isotypical summand. It preserves $J_{G,7}$.
The contractions and $R$ have target $V_G$, so they kill every other
irreducible summand. The nonzero determinant therefore makes
$e_VZ_1,\ldots,e_VZ_6$ independent in its weight-$x_1$ space.
The published upper bound makes them a basis of that space.
Their symplectic orbits span the whole standard isotypical part.
Equivariance and the six zero values now show that $R$ kills this
part, and its target kills all remaining isotypical parts.
Thus $R(J_{G,7})=0$.

For any given $g\geq3$, choose such a $G\geq g$ and extend a
boundary mapping class by the identity on the added handles.
Its Johnson derivation extends by zero on those handles.
For the symplectic inclusion $i:V_g\hookrightarrow V_G$, the
literal contraction formulas give
\[
 R_G(i^{\otimes9}T)=iR_g(T).
\]
The left side vanishes on the extended Johnson image and $i$ is
injective, proving the assertion at genus $g$. Every step is rational;
scalar extension proves the statement over $\mathbb Q_\ell$, including
primes dividing the displayed integer determinant.
\end{proof}

\subsection{The line-tangency calculation}
\label{subsec:geometric-polynomial}

We now compute the invariant obstruction to a degree-six
arithmetic derivation preserving one nonzero homology line.
All vector spaces and maps in this subsection are over a
field of characteristic zero. The formulas are rational,
so they apply over every $\mathbb Q_\ell$.
Write $V=V_g$, $\mathbb L(V)$ for its free Lie algebra, and
$e_{\operatorname{Sp}}$ for the canonical projection onto
the symplectic-invariant part of a finite-dimensional
rational symplectic representation.

\begin{lemma}\label{lem-ihara-geometric-line-tangency}
Let $g\geq10$, let $0\ne a\in V$, and let
$D\in\mathfrak h_{g,1}(6)$ satisfy
\[
 D(a)\in[\mathbb L_6(V),a],\qquad [D,J_{g,1}]\subseteq J_{g,7}.
\]
Then $e_{\operatorname{Sp}}D\in J_{g,6}$.
Consequently every symplectically trivial quotient of a
symplectic submodule containing $D$ and annihilating its
intersection with $J_{g,6}$ sends $D$ to zero.
\end{lemma}

\begin{proof}
Choose $b$ with $\langle a,b\rangle=1$ and put
$W=\langle a,b\rangle^\perp$, $s=g-1$.
The reductive group $S=\operatorname{Sp}(W)\times\mathbb G_m$
acts by $t,t^{-1}$ on $a,b$. Both displayed conditions are
$S$-stable linear conditions, so its invariant projector
$e_S$ preserves them. Moreover
$e_{\operatorname{Sp}}e_S=e_{\operatorname{Sp}}$.
We calculate on the space of $S$-invariant line-tangent
derivations.

\paragraph{The complete invariant input.}
Regard the tensor $T_D$ as a word of length eight.
Let $\rho$ rotate its first letter to the last position,
let $S_8=1+\rho+\cdots+\rho^7$, and let
\[
 \mathcal D_n(v_1\cdots v_n)
       =[\cdots[[v_1,v_2],v_3],\ldots,v_n]
\]
be the left-normed Dynkin map. The conditions that $T_D$
be a special derivation are exactly
\[
 (1-\rho)T_D=0,\qquad
 (1\otimes\mathcal D_7)T_D=7T_D.
\]
Indeed the first equality is the kernel of the bracket
$V\otimes\mathbb L_7(V)\to\mathbb L_8(V)$, and the
second says that the last seven letters lie in the free
Lie algebra. The identity $\mathcal D_n^2=n\mathcal D_n$
gives the latter equivalence.

An $S$-invariant word contains the same number $m$ of
$a$'s and $b$'s, where $0\leq m\leq4$.
For $m>0$, its $b$-initial part is
$-b\otimes D(a)=-b\otimes[A,a]$ for a unique
$A\in\mathbb L_6(V)$ with $m-1$ copies each of $a,b$.
Uniqueness follows because the centralizer of $a$ in
degree six is zero. Summing the $b$-initial part over the
eight rotations counts every word $m$ times. Hence
\[
 T_D=\Psi_m(A):=-\frac1m S_8(b\otimes[A,a]).
\]
Conversely this formula gives the required derivation
exactly when
\begin{equation}\label{eq:line-input-constraints}
 (1\otimes\mathcal D_7)\Psi_m(A)=7\Psi_m(A),\qquad
 \operatorname{pr}_b\Psi_m(A)=-b\otimes[A,a].
\end{equation}
For $m=0$, every cyclic invariant tensor satisfying the
Dynkin condition has $D(a)=0$ and is allowed.

Here is a finite construction of every input in these
spaces. Place the indicated copies of $a,b$ in the six
slots for $A$, and match the remaining slots in all ways.
Each ordered pair represents
$\omega_W=\sum_{i=2}^g(x_i\otimes y_i-y_i\otimes x_i)$.
Apply $\mathcal D_6$, choose the independent columns of
this integer matrix, and impose
\eqref{eq:line-input-constraints} on their coefficients.
For $m=0$, start instead with all matchings of eight slots,
apply $S_8$, choose independent columns, and impose the
Dynkin condition. The symplectic invariant tensor theorem
\cite[Proposition~2.1, author p.~8]{MSS2015}
makes these lists spanning. They are linearly independent
as raw decorated diagrams in the range in use, since
$s\geq9$ and there are at most four pairs.
The exact row reductions have the following sizes:
\[
\begin{array}{c|rrrr}
m&\text{raw diagrams}&\text{parameter rank}&
       \text{constraint rank}&\text{kernel dimension}\\\hline
1&15&3&0&3\\
2&90&15&12&3\\
3&90&16&15&1\\
4&20&3&3&0\\
0&105&17&12&5
\end{array}
\]
Thus the full invariant line-tangent space has dimension
twelve. All entries of the reduction are given by the
two displayed word operations; no geometric relations
are imposed in this calculation.

\paragraph{The seven necessary scalar equations.}
Take two further symplectic pairs $(c,d),(e,f)$ in $W$.
For three vectors use the degree-one derivation
\[
 \delta_{uvw}(z)=\langle z,u\rangle[v,w]
          +\langle z,v\rangle[w,u]
          +\langle z,w\rangle[u,v].
\]
Its tensor is $-\operatorname{Alt}(u,v,w)$.
For a degree-seven special derivation $E$, write
$r_t(E)=\langle R(T_E),t\rangle$, with $R$ as in
Proposition~\ref{prop-ihara-johnson-seven-detector}.
The Enomoto--Satoh map first contracts the first two
slots of $T_E$ and takes the remaining seven slots
modulo cyclic rotation. It annihilates $J_{g,7}$
\cite[diagram (2), p.~640; \S7.1, p.~656]{EnomotoSatoh2014}.
For a matching $C$ of positions $1,\ldots,6$, define
on seven-letter cyclic words the scalar functional
\[
 \lambda_{C,t}(v_1\cdots v_7)
  =\sum_{j=0}^6
       \left(\prod_{(i,k)\in C}
          \langle v_{i+j},v_{k+j}\rangle\right)
                 \langle v_{7+j},t\rangle,
\]
where subscripts are read modulo seven. This is
well-defined on the cyclic quotient. Let $c_{C,t}(E)$
be its value after the Enomoto--Satoh contraction.
Put $C_1=(12)(35)(46)$ and $C_2=(12)(36)(45)$.
Define the seven-component column $M_7(D)$, in order, by
\[
\begin{pmatrix}
r_d([D,\delta_{abc}])\\
r_b([D,\delta_{acd}])\\
r_f([D,\delta_{cde}])\\
c_{C_1,d}([D,\delta_{abc}])\\
c_{C_2,d}([D,\delta_{abc}])\\
c_{C_1,b}([D,\delta_{acd}])\\
c_{C_1,f}([D,\delta_{cde}])
\end{pmatrix}.
\]
Every $\delta$ here belongs to $J_{g,1}=\bigwedge^3V$.
The second hypothesis of the lemma and the two detector
vanishings therefore give $M_7(e_SD)=0$.

\paragraph{The invariant quotient in degree six.}
Let $K(D)$ be the five scalar contractions of $T_D$
with the following ordered matchings:
\[
\begin{gathered}
(12)(34)(56)(78),\quad(12)(34)(57)(68),\quad
(12)(34)(58)(67),\\
(12)(36)(47)(58),\quad(12)(38)(46)(57).
\end{gathered}
\]
Morita--Sakasai--Suzuki's invariant calculation
\cite[Proposition~7.2, author pp.~26--27]{MSS2015}
says that $K$ restricts to an isomorphism
$\mathfrak h_{g,1}(6)^{\operatorname{Sp}}\to\mathbb Q^5$.
Their contraction convention differs by
$\operatorname{diag}(1,-1,1,-1,-1)$ from this ordered
pairing convention. Their two Johnson vectors have
coordinates $(0,0,0,-2,2)$ and $(4,-1,-4,4,-4)$
in their convention
\cite[proof of Theorem~7.5(i), author pp.~28--29]{MSS2015}.
Thus in the present convention their span is the kernel of
\[
 L=\begin{pmatrix}-1&4&0&0&0\\1&0&1&0&0\\0&0&0&1&1\end{pmatrix}.
\]
This identifies $K(J_{g,6}^{\operatorname{Sp}})=\ker L$.
Since each contraction is symplectically invariant,
$K(D)=K(e_{\operatorname{Sp}}D)$.

\paragraph{The polynomial identity.}
On all twelve inputs above, the literal contraction maps
satisfy
\begin{equation}\label{eq:geometric-polynomial-identity}
 N_0(s)M_7(s)=d_0(s)LK(s),\qquad
 d_0(s)=9(2s+3)(4s^2+6s-1).
\end{equation}
Here the entries of the $3$ by $7$ matrix $N_0$ are as follows:
\begin{align*}
(N_0)_{11}&=-2s(2s+3)(128s^4+528s^3+776s^2+465s+101),\\
(N_0)_{12}&=-4s(2s+3)(16s^4-48s^3-305s^2-402s-152),\\
(N_0)_{13}&=2s(s-1)(2s+3)(128s^3+464s^2+550s+199),\\
(N_0)_{14}&=-3s(576s^4+2720s^3+4684s^2+3546s+1029),\\
(N_0)_{15}&=-6s(s+2)(4s+3)(4s+5)(8s+7),\\
(N_0)_{16}&=3s(2s+1)(2s+3)(80s^2+240s+187),\\
(N_0)_{17}&=24s(s-1)(2s+3)(4s^2+6s-1).
\end{align*}
\begin{align*}
(N_0)_{21}&=2s(2s+1)^2(2s+3)(8s^2+25s+20),\\
(N_0)_{22}&=2s(2s+1)(2s+3)(4s^3-14s^2-70s-61),\\
(N_0)_{23}&=-4s(s-1)(2s+1)(2s+3)(8s^2+25s+20),\\
(N_0)_{24}&=3s(2s+3)(72s^3+232s^2+224s+69),\\
(N_0)_{25}&=6s(s+2)(2s+1)(2s+3)(8s+7),\\
(N_0)_{26}&=-3s(2s+3)(40s^3+140s^2+146s+37),\\
(N_0)_{27}&=-6s(s-1)(2s+3)(4s^2+6s-1).
\end{align*}
\begin{align*}
(N_0)_{31}&=-6s(2s+3)(16s^3+66s^2+80s+27),\\
(N_0)_{32}&=-6s(2s+3)(4s^3-12s^2-82s-81),\\
(N_0)_{33}&=6s(s-1)(2s+3)(16s^2+60s+53),\\
(N_0)_{34}&=-18s(s+2)(36s^2+102s+67),\\
(N_0)_{35}&=-36s(s+2)^2(8s+7),\\
(N_0)_{36}&=18s(s+2)(2s+3)(10s+13),\\
(N_0)_{37}&=0.
\end{align*}

We specify how the polynomial equality is evaluated.
Expand every Lie bracket by $uv-vu$, and every composition
of derivations by substitution in each letter. In the
symplectic tensor identification a substitution contracts
the output's first slot with the substituted slot. The
formula $T_{\delta_{uvw}}=-\operatorname{Alt}(u,v,w)$
fixes its sign. Thus all columns of $M_7$ and $K$ are
finite sums of fully paired decorated diagrams.
For each of the at most four copies of $\omega_W$, choose
one of its two orientations, recording its sign.
Each scalar pairing is zero unless the two letters have
opposite types $x,y$ and the same handle index; a pairing
in the order $y,x$ contributes a further minus sign.
Propagate these handle equalities. A $W$-index cannot
equal the handle of $a,b$, and the fixed handles of
$(a,b),(c,d),(e,f)$ are distinct. Each remaining free
handle has exactly $s$ choices, independently of all
other free handles. Its contribution is therefore $s$.
Summing the signed terms gives a polynomial in $s$,
including the signs and factors from closed contraction
cycles. Distinct cycles are allowed to choose the same
handle; no injectivity condition is inserted.

The row reductions in the table and this orientation
sum compute every entry of the two sides of
\eqref{eq:geometric-polynomial-identity} by rational
arithmetic. Subtraction gives three zero polynomials
for each of the twelve columns. The five pure-pair
columns of $K$ have determinant, up to the orientation
of the chosen kernel basis,
\[
 3538944s^5(s-2)(s-1)^4(s+1)^3
             (2s-1)(2s+1)^5(2s+3).
\]
This also checks their independence in the range used.
For a reproducible choice of columns, order the positions
of the $a$'s and $b$'s lexicographically and enumerate
matchings by pairing the first unused slot with each
later slot in increasing order. Use pivot columns in
reduced row echelon form for each parameter basis and
the associated free-coordinate basis for each kernel;
clear denominators and make the first nonzero coefficient
positive. Carried out by exact computation, these word
operations and orientation sums give all thirty-six zero
differences.

Since $s\geq9$, $d_0(s)$ is nonzero. For example
$d_0(3+t)=9(2t+9)(4t^2+30t+53)>0$ for $t\geq0$.
The equality $M_7(e_SD)=0$ and
\eqref{eq:geometric-polynomial-identity} imply
$LK(e_SD)=0$. Hence
$K(e_{\operatorname{Sp}}D)\in K(J_{g,6}^{\operatorname{Sp}})$.
Injectivity of $K$ on symplectic invariants proves
$e_{\operatorname{Sp}}D\in J_{g,6}$.
Every symplectically trivial quotient has
$q(D)=q(e_{\operatorname{Sp}}D)$, giving the last assertion.
\end{proof}

\subsection{The geometric recognition maps}
\label{subsec:geometric-recognition-maps}

This subsection composes the line-tangency lemma with the
covering and monodromy maps for the punctured elliptic curve.  We arrange that the
detecting compactification has genus at least ten, so the published
stable-range inputs apply directly.
Let \(X_0=E_0-\{O\}\), where \(E_0:y^2=x^3-x\) over \(\mathbb Q\),
and choose a nonzero rational tangent vector at \(O\).
Write
\[
 F=\pi_1(X_{0,\overline{\mathbb Q}})
       =\widehat{\langle x,y\rangle},\qquad
 \Pi=F\rtimes s_O(G_{\mathbb Q}).
\]
The cusp inertia \(I_O\) is generated by \([x,y]\), up to inversion.
All subgroups and commutator closures below are closed.

\paragraph{A fixed geometric cover in the stable range.}
Consider the explicit surjection
\[
 F\longrightarrow \operatorname{UT}_3(\mathbb F_3),\qquad
 x\longmapsto1+E_{12},\qquad y\longmapsto1+E_{23}.
\]
The two matrices and their commutator generate the group of order
\(27\), and the cusp generator maps to \(1+E_{13}\), of order three.
Let \(F_{10}\) be its kernel and \(Y_{10}\to X_{0,\overline{\mathbb Q}}\)
the corresponding connected finite \'etale cover.
Its compactification \(C_{10}\) has nine points over \(O\),
each of ramification index three.  Riemann--Hurwitz gives
\[
 2g(C_{10})-2=27(2g(E_0)-2)+9(3-1)=18.
\]
Thus \(g(C_{10})=10\).
The cover and its morphism descend to a finite number field,
since they are given by finitely many algebraic equations.
Only this actual geometric covering subgroup will be used.

\begin{theorem}\label{thm-ihara-geometric-procyclic-recognition}
Every nontrivial closed procyclic subgroup of \(F\) whose
arithmetic normalizer has open image in \(G_{\mathbb Q(i)}\)
is contained in a conjugate of \(I_O\).
The same conclusion holds after every finite arithmetic base
extension.  Conversely, every closed subgroup of a cusp inertia
group has an arithmetic normalizer with open image.
\end{theorem}

\begin{proof}
Let \(A=\overline{\langle z\rangle}\neq1\) and let \(N\) be its
arithmetic normalizer.  Its image is open in \(G_{\mathbb Q}\),
because \(G_{\mathbb Q(i)}\) is open.
Suppose that \(z\) is outside the union \(\mathcal Z\) of the
conjugates of cusp inertia.
Nakamura's full-class proper-homology detector
\cite[Lemma 2.1.4, pp.~96--97]{Nakamura1994}, applied before any
pro-prime quotient, gives a prime \(\ell\) and an open
\(H\subset F\) containing \(z\) such that
\begin{equation}\label{eq:geo-proper-detector}
 z\notin[H,H]H^\ell\langle\mathcal Z\cap H\rangle.
\end{equation}
Let \(C_H\) compactify the finite geometric cover defined by \(H\).
Killing the boundary inertia is the actual filling homomorphism
\(H\twoheadrightarrow\pi_1(C_H)\), so the quotient in
\eqref{eq:geo-proper-detector} is
\(H_1(C_H,\mathbb F_\ell)\).
Consequently the specified element \(z\) has a nonzero class
in the free \(\mathbb Z_\ell\)-module \(H_1(C_H,\mathbb Z_\ell)\).

The homomorphism to this module kills the primary factors
of \(A\) at primes different from \(\ell\).
If \(u\) is the \(\ell\)-primary component of \(z\), then
\(A_\ell=\overline{\langle u\rangle}\cong\mathbb Z_\ell\)
and \([u]\neq0\) in \(H_1(C_H,\mathbb Q_\ell)\).
This primary factor is characteristic in \(A\), hence is
normalized by \(N\).

Form the full arithmetic core
\begin{equation}\label{eq:geo-arithmetic-core}
 S=\bigcap_{\gamma\in\Pi}\gamma(H\cap F_{10})\gamma^{-1}.
\end{equation}
It is open in \(F\): a finitely generated profinite group
has only finitely many subgroups of any specified finite index,
as follows from their finite permutation representations.
Thus the intersection in \eqref{eq:geo-arithmetic-core} is finite.
It is normal in \(\Pi\) and contained in \(H\cap F_{10}\).
For some \(r\geq0\), the element \(u'=u^{\ell^r}\) generates
\(A_\ell\cap S\).
The inclusions of covering groups and the associated maps of
proper compactifications give the exact pushforward
\begin{equation}\label{eq:geo-pushforward-class}
 H_1(C_S,\mathbb Q_\ell)\longrightarrow H_1(C_H,\mathbb Q_\ell),
 \qquad [u']\longmapsto\ell^r[u]\neq0.
\end{equation}
The map \(C_S\to C_{10}\) is finite and nonconstant.
Riemann--Hurwitz therefore gives \(g(C_S)\geq10\).

The arithmetic subgroup
\[
                  \Pi_Y=S\rtimes s_O(G_{\mathbb Q})
\]
defines an actual geometrically connected cover \(Y/\mathbb Q\)
of \(X_0\).  At the chosen branch over \(O\), its decomposition
subgroup is exactly
\[
 \Pi_Y\cap\bigl(I_O\rtimes s_O(G_{\mathbb Q})\bigr)
               =(S\cap I_O)\rtimes s_O(G_{\mathbb Q}).
\]
Its residue Galois image is all of \(G_{\mathbb Q}\).
Hence that branch is a rational point \(y\) on the smooth
proper compactification \(C=\overline Y\).
This is an explicit descent through an arithmetic covering
subgroup; it does not use a field-of-moduli assertion.

The open immersion
\[
                  Y\longrightarrow X=C-\{y\}
\]
fills the other punctures.  It induces a surjection of geometric
fundamental groups and the identity on the arithmetic quotient.
On proper homology it is the identity.
Consequently the image of \(u'\) in
\[
                         P=\pi_1(X_{\overline{\mathbb Q}})^{(\ell)}
\]
has a nonzero class \(a\) in
\(P^{\mathrm{ab}}\otimes\mathbb Q_\ell
 =H_1(C,\mathbb Q_\ell)=:V\).
In particular the image of \(A_\ell\cap S\) is still
isomorphic to \(\mathbb Z_\ell\): a nonzero closed kernel
would give a finite image, whose rational abelian class is zero.
The image of \(N\cap\Pi_Y\) is a closed normalizer with the
same open arithmetic image.
Choose a finite number field \(L\) such that this image
contains \(G_L\).

\paragraph{The actual degree-six arithmetic quotient.}
For the same curve \(X\), Nakamura
\cite[Corollary 4.2 and the table in 4.3, p.~115;
Lemma 4.5, p.~116; (4.7.1)--(4.7.2), p.~117]{Nakamura1996}
provides the following exact maps.
The universal outer arithmetic degree-six image \(U_{g,6}\)
has a quotient
\[
                  q_{g,6}:U_{g,6}\twoheadrightarrow Q_{g,6},
 \qquad \dim_{\mathbb Q_\ell}Q_{g,6}=1.
\]
The action on the quotient is the cube of the symplectic
similitude character.
The actual degree-six graded Galois image of \(X/L\)
surjects onto this quotient.
The degree-six dimension follows from the rank sandwich
whose two endpoints are both one; the source also states
finite-base invariance immediately before Lemma 4.5.
After clearing a rational denominator, there is therefore
an actual
\[
 \sigma\in G_L(6),\qquad D_\sigma\in U_{g,6},\qquad
                              q_{g,6}(D_\sigma)\neq0.
\]
Here \(D_\sigma\) is the canonical special representative
of its outer graded class.

Lift this same \(\sigma\) to the normalizer of the image
of \(A_\ell\cap S\).  Since \(\sigma\) acts trivially on \(V\),
its normalizer exponent \(\lambda\in\mathbb Z_\ell^\times\)
satisfies \(\lambda a=a\), hence \(\lambda=1\).
Write \(U=\log u'=a+\text{terms of degree at least two}\)
in the rational completed free Lie algebra.
The chosen normalizing automorphism and the canonical
representative differ by an inner automorphism, so
\[
                 \phi_\sigma(U)=\exp(\operatorname{ad}Z)U.
\]
Its degree-one conjugator term is a multiple of \(a\).
Multiplying the conjugator by the inverse of the appropriate
rational power of \(\exp U\) removes that term and preserves
its action on \(U\).
The degree-two through degree-five terms then centralize \(a\)
and vanish, because the free-Lie centralizer of a nonzero
free generator is its one-dimensional span.
Taking degree seven gives the exact equality
\begin{equation}\label{eq:geo-normalizer-tangency}
                         D_\sigma(a)=[Z_6,a].
\end{equation}
Using the full \(U\), rather than only its linear term,
is necessary for this conjugator correction.

\paragraph{The geometric image in the polynomial identity.}
We verify the monodromy comparison needed to apply the
polynomial identity to this \(D_\sigma\).
Use the moduli stack with one marked point and a nonzero
tangent vector.  Its geometric mapping class group fixes
the boundary word and has Zariski closure \(R_g\) in
the automorphisms of the rational punctured Malcev group.
At each finite nilpotent level, the actual profinite
geometric image has the same Zariski closure after
extension to \(\mathbb Q_\ell\): the discrete image is
dense and the defining polynomials are continuous.

Hain's Torelli-to-relative-completion surjection
\cite[Theorem 3.4, p.~605]{Hain1997} identifies the
prounipotent radical mapping onto \((R_g)_u\).
His weight and boundary-action comparison
\cite[Theorem 4.10, p.~611; Remark 4.11, p.~613;
\S14.4, p.~643]{Hain1997} is a morphism of mixed
Hodge structures and is strict.
Consequently its graded image is generated by its
degree-one image.  Enomoto--Satoh
\cite[Theorem 3.5 and Proposition 3.6, p.~640]{EnomotoSatoh2014}
identifies that generated image with the rational Johnson
image \(J_m\).  In particular,
\[
              \operatorname{gr}_{-m}\operatorname{Lie}(R_g)_u=J_m,
              \qquad J_1=\bigwedge^3V.
\]
This proves the equality for the image filtration; density
alone is not used to identify individual filtration kernels.
In degree six, the special-to-outer comparison is injective:
an inner derivation preserving the symplectic boundary class
has generator in its free-Lie centralizer, which is the
one-dimensional span of that degree-two class.
Thus the geometric kernel in Nakamura's exact sequence is
the same \(J_6\), and \(q_{g,6}\) kills the actual Johnson
brackets used in the polynomial identity.

Arithmetic monodromy normalizes the geometric algebraic image.
For an outer degree-six class its tangential representative
can have a lower inner term only from the degree-two
boundary class.  Subtracting this term by
\(\exp(-c\,\operatorname{ad}\log(\partial))\) stays inside
the geometric algebraic image: the boundary Dehn twist
generates its one-parameter Zariski closure.
The centralizer of the boundary class removes the
remaining lower inner terms.
The resulting canonical special representative therefore
still normalizes \(R_g\) to the required order.
Taking the leading term and using strictness gives
\[
                         [D_\sigma,J_1]\subseteq J_7.
\]

Thus the Enomoto--Satoh cyclic contraction and the five-term
contraction of Proposition~\ref{prop-ihara-johnson-seven-detector}
both vanish on these brackets.  Their seven scalar values
are precisely the entries of \(M_7\) in the polynomial identity.
All stable-range requirements hold because \(g\geq10\).
Choose \(\langle a,b\rangle=1\), set
\(W=\langle a,b\rangle^\perp\), and let
\(\operatorname{Sp}(W)\times\mathbb G_m\) act by its standard
action on \(W\) and by \(t,t^{-1}\) on \(a,b\).
Its reductive invariant projector preserves both the actual universal
image and the tangency condition
\eqref{eq:geo-normalizer-tangency}; it preserves \(q_{g,6}\),
because that quotient is symplectically trivial.
Lemma~\ref{lem-ihara-geometric-line-tangency} therefore proves
\[
 D\in U_{g,6},\quad D(a)\in[\mathbb L_6(V),a]
                       \quad\Longrightarrow\quad q_{g,6}(D)=0.
\]
Applied to \(D_\sigma\), this contradicts its nonzero quotient.
Hence \(z\in\mathcal Z\), and its procyclic closure lies
in that same cusp inertia group.

The argument depends only on an open arithmetic image.
Starting after a finite arithmetic base extension gives
the same geometric group and the same inertia conjugates;
the normalizer image remains open in \(G_{\mathbb Q}\).
Finally, a cusp decomposition group over a field defining
the cusp acts on its procyclic inertia by the cyclotomic
character.  Every closed subgroup of a procyclic group
is characteristic.  That decomposition group therefore
normalizes it and has open arithmetic image, proving
the converse.
\end{proof}

\begin{corollary}\label{cor-ihara-geometric-common-kernel-recognition}
Put
\[
 R_{\mathrm{geom}}=
 \bigcap_\ell\ker\!\left(F\longrightarrow F^{(\ell)}\right).
\]
No nontrivial closed procyclic subgroup of \(R_{\mathrm{geom}}\)
has an arithmetic normalizer with open image.
\end{corollary}

\begin{proof}
The intersection of each cusp inertia group with
\(R_{\mathrm{geom}}\) is trivial by an explicit finite quotient.
For every \(n\geq1\), the substitutions
\[
 x\longmapsto1+E_{12},\qquad y\longmapsto1+E_{23}
       \quad\text{in }\operatorname{UT}_3(\mathbb Z/\ell^n\mathbb Z)
\]
send the cusp commutator to \(1+E_{13}\), of exact order
\(\ell^n\).
Thus if a cusp element has exponent
\(\alpha=(\alpha_\ell)_\ell\in\widehat{\mathbb Z}\),
its pro-\(\ell\) image is nontrivial whenever
\(\alpha_\ell\neq0\).
Every nonzero exponent has such a component.
The equality persists under conjugation, since
\(R_{\mathrm{geom}}\) is normal.
The theorem now gives the corollary.
\end{proof}

The arithmetic outer kernel is related to the centralizer in the
fundamental exact sequence by the isomorphism proved in
Subsection~\ref{subsec:cm-geometric-common-kernel}.
The exact pullback calculation there identifies the extra
morphism needed to apply this corollary to that kernel.

\section{Integral splitting of adjacent geometric weights}
\label{sec-ihara-adjacent-weights}

Two consecutive lower-central weights admit an integral splitting
under a marked congruence hypothesis. This applies in every degree,
including degrees at least the coefficient prime. The normalized
rank-two statement for the tangential action is in
\cite[proof of Theorem~17.1, paragraph \emph{The two adjacent central
degrees}, p.~65]{StixSelmer}. We give the argument for arbitrary
finite free rank, using only the action modulo the third lower-central
subgroup, and make its choice dependence and arithmetic normalization
explicit. The graded freeness input is the classical theorem
\cite[Theorem~2.1, author pp.~4--5]{KochKukkukLabute}.

In this section \(F\) denotes a free pro-\(p\) group with a fixed
ordered free basis \(x_1,\ldots,x_r\), where \(r\) is finite.
Its closed lower central series is \(\Gamma_1F=F\) and
\(\Gamma_{i+1}F=\overline{[F,\Gamma_iF]}\). Put
\[
 L_i(F)=\Gamma_iF/\Gamma_{i+1}F,\qquad
 A_n(F)=\Gamma_nF/\Gamma_{n+2}F.
\]
These are geometric lower-central weights when \(F=\Pi_p\);
they are not the Brown-generator-length filtration of the arithmetic
source \(H\). For \(a\in\mathbb Z_p^\times\), write \(\phi_a\)
for the marked map \(x_i\mapsto x_i^a\). Freeness and preservation
of continuous \(p\)-adic powers give
\(\phi_a\phi_b=\phi_{ab}\), so \(\phi_a\) is an automorphism
with inverse \(\phi_{a^{-1}}\).

\begin{lemma}[Two-step IA automorphisms]
\label{lem-ihara-adjacent-ia-depth}
If \(\alpha\in\operatorname{Aut}(F)\) is the identity on
\(F/\Gamma_3F\), then it is the identity on
\(\Gamma_iF/\Gamma_{i+2}F\) for every \(i\geq1\).
\end{lemma}

\begin{proof}
Use \([\Gamma_iF,\Gamma_jF]\subseteq\Gamma_{i+j}F\).
The assertion for \(i=1\) is the hypothesis. Suppose it holds
for \(i\), take \(u\in F\) and \(v\in\Gamma_iF\), and write
\[
 \alpha(u)=u a,\quad a\in\Gamma_3F,\qquad
 \alpha(v)=v b,\quad b\in\Gamma_{i+2}F.
\]
Modulo \(\Gamma_{i+3}F\), the element \(a\) commutes with
\(v\), and \(b\) commutes with all of \(F\). Hence
\([
 \alpha(u),\alpha(v)]=[ua,vb]\equiv[u,v]\).
The fixed subgroup of the induced automorphism of
\(\Gamma_{i+1}F/\Gamma_{i+3}F\) is closed. It contains the
defining commutators, whose closed generated subgroup is the whole
quotient. This proves the induction.
\end{proof}

\begin{theorem}[Adjacent weights under a marked power congruence]
\label{thm-ihara-adjacent-weights}
Let \(p\) be odd. Suppose a profinite group \(G\) acts
continuously on \(F\), with a continuous character
\(\chi:G\to\mathbb Z_p^\times\), and that
\begin{equation}\label{eq-ihara-adjacent-congruence}
 g(x_i)\equiv x_i^{\chi(g)}\pmod{\Gamma_3F}
       \qquad(g\in G,\ 1\leq i\leq r).
\end{equation}
For every \(n\geq2\), \(A_n(F)\) is finite free over
\(\mathbb Z_p\), and the exact sequence
\begin{equation}\label{eq-ihara-adjacent-extension}
 0\longrightarrow L_{n+1}(F)\longrightarrow A_n(F)
       \xrightarrow{q_n}L_n(F)\longrightarrow0
\end{equation}
has a continuous integral \(G\)-equivariant section. The kernel
and quotient have scalar actions \(\chi^{n+1}\) and \(\chi^n\).
With \(\tau=\phi_{-1}\), a section is
\begin{equation}\label{eq-ihara-adjacent-section}
 s_n(\ell)=\frac{v+(-1)^n\tau(v)}2,
                    \qquad q_n(v)=\ell.
\end{equation}
This is independent of the lift \(v\). It is the unique section
with image in the \((-1)^n\)-eigenspace of \(\tau\).

If \(\chi\) is nontrivial, the \(G\)-equivariant section is
unique, so every other marking satisfying
\eqref{eq-ihara-adjacent-congruence} for the same action gives
the same section. If \(\chi\) is trivial, \(G\) acts trivially
on \(A_n(F)\), and its sections form an affine space under
\(\operatorname{Hom}_{\mathbb Z_p}(L_n(F),L_{n+1}(F))\).
For a change of marking by \(\psi\in\operatorname{Aut}(F)\),
the marked constructions satisfy
\begin{equation}\label{eq-ihara-adjacent-covariance}
 s'_n=\psi_{A_n(F)}s_n\psi_{L_n(F)}^{-1}.
\end{equation}
\end{theorem}

\begin{proof}
The commutator estimate gives
\([\Gamma_nF,\Gamma_nF]\subseteq\Gamma_{2n}F
\subseteq\Gamma_{n+2}F\), so \(A_n(F)\) is abelian.
Its continuous power operation gives the natural compact
\(\mathbb Z_p\)-module structure. The free-pro-\(p\) graded
Lie theorem makes each \(L_i(F)\) a finite free module.
Lift a basis of \(L_n(F)\) to \(A_n(F)\) and adjoin a basis
of the kernel. Continuous \(\mathbb Z_p\)-linear combinations
span \(A_n(F)\); projection first to \(L_n(F)\) and then to
the kernel proves independence. Thus the middle module is
finite free as well. Ranks zero and one cause no exception:
their higher lower-central pieces are zero.

The graded Lie algebra is generated by \(L_1(F)\). Since
\(\phi_a\) acts there by \(a\), multilinearity of brackets
gives its scalar action \(a^i\) on \(L_i(F)\).
For \(g\in G\), put \(a=\chi(g)\). Hypothesis
\eqref{eq-ihara-adjacent-congruence} says that
\(g\phi_{a^{-1}}\) is the identity on \(F/\Gamma_3F\).
Lemma~\ref{lem-ihara-adjacent-ia-depth} therefore identifies
the action of \(g\) on every \(A_n(F)\) with that of
\(\phi_a\).

The marked involution \(\tau\) commutes with every
\(\phi_a\), hence with the induced \(G\)-action on
\(A_n(F)\). It acts by \((-1)^i\) on \(L_i(F)\).
Put \(\varepsilon=(-1)^n\). The integral projector
\[
                        P_\varepsilon=(1+\varepsilon\tau)/2
\]
is zero on the kernel of \eqref{eq-ihara-adjacent-extension}
and induces the identity on its quotient. It thus descends
to \eqref{eq-ihara-adjacent-section}, independently of the
chosen lift. The descended map is continuous because the
quotient is compact. It is \(G\)-equivariant because the
projector commutes with \(G\).

Its image is the \(\varepsilon\)-eigenspace, which maps
isomorphically to \(L_n(F)\): its intersection with the
kernel is zero because the kernel has the opposite sign
and \(2\) is a unit. The opposite eigenspace is exactly
\(L_{n+1}(F)\). Equivariance gives the asserted scalar
actions on both summands.

For uniqueness, the difference of two equivariant sections
is an equivariant map \(d:L_n(F)\to L_{n+1}(F)\).
Choose \(g\) with \(a=\chi(g)\ne1\). Then
\[
                         a^n(a-1)d(\ell)=0.
\]
The scalar is nonzero and the target is torsion-free, so
\(d=0\). This does not divide by \(a-1\) in
\(\mathbb Z_p\). If \(\chi=1\), equality with the marked
power action instead makes the whole action trivial; the
usual difference of two module sections gives the stated
affine space. Finally the changed marked involution is
\(\tau'=\psi\tau\psi^{-1}\). Substitution in the projector
gives \eqref{eq-ihara-adjacent-covariance}.
\end{proof}

The auxiliary \(\tau\) need not be an element of the
acting group, and \(-1\) need not occur in \(\chi(G)\).
The construction uses no Hall basis, continuous choice of
conjugators, or choice of arithmetic generator. It does
not assert a simultaneous splitting of the whole lower
central filtration.

\begin{corollary}[Normalized and tangential actions]
\label{cor-ihara-adjacent-tangential}
For rank two, the hypothesis of
Theorem~\ref{thm-ihara-adjacent-weights} holds whenever
\begin{equation}\label{eq-ihara-adjacent-normalized}
 g(x)=x^{\chi(g)},\qquad
 g(y)=f_g^{-1}y^{\chi(g)}f_g,\qquad f_g\in\Gamma_2F.
\end{equation}
In particular it holds for the based \(G_{\mathbb Q}\)-action
on the geometric pro-\(p\) fundamental group of
\(\mathbb P^1-\{0,1,\infty\}\), with the tangential base
point \(\overrightarrow{01}\) and standard generators
defined by the path from \(\overrightarrow{01}\) to
\(\overrightarrow{10}\). Every adjacent geometric-weight
extension in degree \(n\geq2\) splits integrally for this
action. Its restriction to
\(G_{\mathbb Q(\mu_{p^\infty})}\) is trivial on
\(A_n(F)\).
\end{corollary}

\begin{proof}
Conjugation by \(f_g\in\Gamma_2F\) changes \(y\) only
modulo \(\Gamma_3F\), so
\eqref{eq-ihara-adjacent-normalized} gives
\eqref{eq-ihara-adjacent-congruence}. For the arithmetic
application, Nakamura--Schneps define precisely these two
tangential points, the path and the standard loops in
\cite[\S2, Figure~2.1 and equation~(2.1), author p.~7]
{NakamuraSchneps2000}. Their following paragraph states
that \(\chi\) is cyclotomic and that \(f_g\) lies in the
commutator subgroup of the free profinite geometric group.
Projection to its maximal pro-\(p\) quotient preserves
the displayed action and sends that subgroup into
\(\Gamma_2F\). The hypotheses are therefore satisfied
for this actual based action. On the cyclotomic kernel
\(\chi=1\), so the proof of the theorem gives the last
assertion.
\end{proof}

This application uses the based normalization. An outer
action alone does not specify its action on the two-weight
extension: the inner-action example below has trivial outer
class and a nonsplit based module. In particular, this theorem
is not an assertion that the conjugation action on the
arithmetic source \(H\) has the marked power congruence.

\subsection{Exact controls and hypothesis boundaries}

We use \([a,b]=aba^{-1}b^{-1}\). For a rank-two group put
\[
                  w=[x,y],\qquad u=[x,w],\qquad v=[y,w].
\]
The free graded Lie theorem makes their classes a
\(\mathbb Z_p\)-basis of \(A_2(F)\), with additive notation.
In Magnus coordinates \(x=1+X,y=1+Y\), modulo words of
degree at least four, direct multiplication gives
\begin{equation}\label{eq-ihara-adjacent-magnus}
\begin{aligned}
 w&=1+W_2+W_3,& W_2&=XY-YX,\\
 W_3&=YX^2-XYX-XY^2+YXY,\\
 u&=1+U,& U&=X^2Y-2XYX+YX^2,\\
 v&=1+V,& V&=2YXY-Y^2X-XY^2.
\end{aligned}
\end{equation}
The degree-two term detects the \(w\)-coordinate; the
independent degree-three polynomials \(U,V\) detect the
remaining coordinates. Thus this finite calculation loses
no element of \(A_2(F)\).

Under \(\phi_a\), replace \(X\) by
\(aX+\binom a2X^2+O(3)\), and similarly for \(Y\).
Writing \(S=[X^2,Y]+[X,Y^2]\), the coefficient identity
\(2W_3+S=U+V\) gives
\begin{equation}\label{eq-ihara-adjacent-degree-three}
 \phi_a(w)=a^2w+\frac{a^3-a^2}{2}(u+v),\qquad
 \phi_a(u)=a^3u,\quad\phi_a(v)=a^3v.
\end{equation}
One may first compute with integer exponents and pass to
\(p\)-adic exponents by continuity. At \(a=-1\) this
integer calculation is valid even at two:
\begin{equation}\label{eq-ihara-adjacent-inversion}
                  \tau(w)=w-u-v,\qquad
                  \tau(u)=-u,\quad\tau(v)=-v.
\end{equation}
For odd \(p\), the section is therefore
\(s_2(\bar w)=w-(u+v)/2\); substitution into
\eqref{eq-ihara-adjacent-degree-three} gives exact weight two.

\begin{proposition}[Controls for congruence, depth and marking]
\label{prop-ihara-adjacent-controls}
The following assertions hold.
\begin{enumerate}
\item For odd \(p\), the theorem applies to
\(G=\mathbb Z_p\), \(\chi(t)=(1+p)^t\), acting by
\(\phi_{\chi(t)}\), although every \(\chi(g)-1\)
is divisible by \(p\).
\item The congruence hypothesis is strictly weaker than
\eqref{eq-ihara-adjacent-normalized} in a fixed rank-two
marking: conjugation by \([x,y]^{-t}\), \(t\in\mathbb Z_p\),
with \(\chi=1\), satisfies the former and not the latter.
\item At \(p=2\), the rank-two action of \(C_2\) by
\(\tau\), with cyclotomic multiplier \(-1\), has a
nonsplit integral extension \(A_2(F)\), even with
\(f_g=1\) in \eqref{eq-ihara-adjacent-normalized}.
\item At odd \(p\), replacing \(f_g\in\Gamma_2F\)
by \(f_g\in F\) permits an action with \(\chi=1\)
for which \(A_2(F)\) does not split equivariantly even
after tensoring with \(\mathbb Q_p\).
\item With trivial \(G\), changing the ordered marking
by conjugation by \(x\) changes the displayed degree-two
section by the nonzero element \(u\).
\end{enumerate}
\end{proposition}

\begin{proof}
The first action is continuous: on every characteristic
finite quotient, the generator images depend only on a
finite residue of \(\chi(t)\). Such quotients give the
topology of a finitely generated pro-\(p\) group. Its
conjugators are all one, and
\eqref{eq-ihara-adjacent-degree-three} checks the section
explicitly. No element with multiplier \(-1\) is required
in \(G\).

For the second assertion, conjugation by an element of
\(\Gamma_2F\) is the identity modulo \(\Gamma_3F\).
But conjugation by \(w^{-1}\) sends \(x\) to \(xu\)
modulo \(\Gamma_4F\), and the class of \(u\) in \(L_3(F)\)
is nonzero.
It does not fix the marked generator \(x\), as
\eqref{eq-ihara-adjacent-normalized} with \(\chi=1\) would
require. This continuous action therefore separates the
two hypotheses.

In the third assertion, a section must lift \(\bar w\)
to a fixed element \(w+b u+d v\), with \(b,d\in\mathbb Z_2\).
Equation~\eqref{eq-ihara-adjacent-inversion} requires
\(2b=2d=-1\), which is impossible.

For the fourth assertion let \(t\in G=\mathbb Z_p\) act
by conjugation by \(x^{-t}\). Then
\[
 g_t(x)=x,\qquad g_t(y)=x^{-t}yx^t,
 \qquad g_1(w)=w-u,\quad g_1(u)=u,\quad g_1(v)=v.
\]
Every lift of \(\bar w\) changes by \(-u\). It is therefore
not fixed, even with rational coefficients. There is no
alternative conjugator in \(\Gamma_2F\): this action
changes \(y\) nontrivially already modulo \(\Gamma_3F\),
where conjugation by \(\Gamma_2F\) is invisible.

Finally let \(\psi\) be conjugation by \(x\), so the new
marking is \((x,xyx^{-1})\). On \(A_2(F)\) it sends
\(w\) to \(w+u\) and fixes \(u,v\), while inducing the
identity on \(L_2(F)\). Formula
\eqref{eq-ihara-adjacent-covariance} gives
\[
                s'_2(\bar w)=w+(u-v)/2,
                \qquad s'_2(\bar w)-s_2(\bar w)=u\ne0.
\]
Both markings satisfy the hypotheses when \(G\) is trivial.
\end{proof}

These examples refute dropping oddness or the stated congruence
condition from a theorem for all such actions. They do not say
that every action outside those hypotheses fails to split.
The restriction \(n\geq2\) also has a direct purpose:
\(F/\Gamma_3F\) is nonabelian in rank two and is not a
\(\mathbb Z_p\)-module of the asserted kind.

\section{Signs and common weights in the Step 17 comparison}
\label{sec-ihara-step17-comparison}

Alp\"oge's Step~17 and footnote~6 discuss negative Tate twists
and a weakening of Vandiver \cite[p.~4]{AlpogeStep17}. The
comparison with the modules in this paper requires keeping the
coefficient twist, the source sign and the cohomological degree
separate. We use Jaswal's explicit convention
\cite[\S2.1(d), Definition~7.1 and \S7.4]{JaswalOdd}.
A cocycle with coefficients twisted by \(-e\), \(e\geq1\),
is called odd there when \(z(cgc)=-z(g)\). The natural
action on cochains is
\[
                  (c\cdot z)(g)=(-1)^e z(cgc),
\]
so this raw odd condition has cohomological sign
\((-1)^{e+1}\). Upon restriction to the cyclotomic kernel,
the coefficient action becomes trivial. The local conditions
make the resulting homomorphism factor through the unramified
class quotient in which primes above the coefficient prime
split. Its source sign is minus for the raw odd cocycles and
plus for the raw even cocycles treated by triangle primes.
This describes the restricted homomorphism; it does not
identify the entire Selmer group with a class-module Hom group.

For the rational cyclotomic tower, the unique prime above
\(p\) is principal, generated by \(1-\zeta_{p^r}\), so this
split unramified quotient agrees with the usual class module
\(X\). In a general CM tower one must keep the split
quotient \(X'\) until its equality with \(X\) is established.
All plus/minus direct sums in the following comparison are
for odd \(p\).

Take an odd Tate weight
\[
                  w=2r+1\geq3,\qquad e=w-1=2r.
\]
The rational generator has this weight in degree-one
cohomology and corresponds to
\(K_{4r+1}(\mathbb Z)\otimes\mathbb Q\). The rational-character
obstruction in the same weight lies in degree-two cohomology
and \(K_{4r}(\mathbb Z)\); these are different groups
\cite[VI, Theorem~8.2 and Corollary~8.3, pp.~47--48]{Weibel}.
The mod-\(p\) comparison of
Proposition~\ref{prop-ihara-k-component} selects the even
class character
\[
                            1-w=-2r.
\]
Thus these common odd weights relate Step~17 to the
plus-class obstruction.

The even integral indecomposables have a different origin.
Writing \(\mathcal A_\infty=\varinjlim_r
\operatorname{Cl}(F_r)\{p\}\), with extension of ideals,
the exact Kummer comparison is
\[
                T=M^+\simeq(\mathcal A_\infty^-)^\vee(1),
\]
where \(\vee\) is Pontryagin duality
\cite[Proposition~3.4.7 and Corollary~3.4.8, p.~92]{SharifiIwa}.
The inverse-limit comparison in the cited corollary is a
pseudo-isomorphism; it does not replace the direct limit
in this displayed isomorphism. A minus class character
\(j\) contributes the even character \(1-j\) of \(T\).
Under the finite-plus hypothesis of
\cite[Theorem~1.4(b)]{Note}, these are the
minus-class Kummer components producing the irregular-prime
even indecomposables. Their parity is therefore not the
plus-class parity eliminated by the even-cocycle step.
The comparison uses only these conventions and arithmetic
maps; it imports no analytic conclusion.

\section{What remains open}
\label{sec:open}

For the cyclotomic question, \cite[Theorem~1.2 and Proposition~5.2]{Note}
reduce the remaining problem to the vanishing
\[
 \ker\rho_{\mathrm{outer}}=1
 \quad\Longleftrightarrow\quad
 \varprojlim_n
 \frac{(\mathcal R_n)_{\Lambda\text{-tor}}}
      {(p,\gamma-1)(\mathcal R_n)_{\Lambda\text{-tor}}}=0,
\]
where $\mathcal R_n=\mathcal F_n/J_{n+1}$ are the relation modules of
the recursion, and \cite[Proposition~5.3]{Note} computes a nonzero
limit in a free pro-$p$ model with the regular odd module. Triviality
for the arithmetic source remains open at every prime at which $X^+$
is infinite. For the quotients defined by lifts of even generators,
Section~\ref{sec:all-lift-intersection} shows that the field inclusion
for every choice of lifts is equivalent to full faithfulness, and at
$37$ the normal closure of a single lift is never Galois-stable and has
trivial cyclotomic core \cite[Theorems~7.1 and~7.3]{Note}.

For CM curves under finite $\mathcal X_2^+$, the next class-two question is the kernel of
\[
 J_A=\mathcal J\circ(\alpha\widehat\otimes\alpha)
           \bigm|_{\widehat{\bigwedge}^{\,2}A}.
\]
Its kernel has no nonzero decomposable tensor, and it meets the exterior square of every subspace of dimension at most three trivially. The countably generated subgroups constructed above also have their complete class-two quotient detected. Lemma~\ref{lem-ihara-cm-measure-euler-image} identifies the mixed-chart image and its exact Euler relation; Theorem~\ref{thm-ihara-cm-elliptic-euler-kernel} further identifies
\(\ker J_A=\varprojlim_n\mathcal D_n\), where
\(\mathcal D_n[1/p]=\operatorname{Hom}_{\mathbb Q_p}
(\mathcal R_n^{\rm ell},\mathbb Q_p(2))\).
The cokernel transitions are induced by the exact isogeny distributions.
The remaining issue is the persistence of these triangle-relation
cokernels together with boundedness of compatible integral duals. Full nonabelian faithfulness further requires control in every depth. The Pollack relation gives a kernel in the associated graded derivation map for $w_K=2$; a group-kernel element requires the explicit deeper-source correction described in Section~\ref{sec:cm}. The geometric normalizer theorem reaches the arithmetic outer kernel through the centralizer pullback proved there, whose remaining centralizer is precisely that kernel.

\section*{Authorship and license}
The mathematics and the text of
Sections~\ref{sec:all-lift-intersection}, \ref{sec:k-group}
and~\ref{sec:reflection}--\ref{sec-ihara-step17-comparison} were produced
by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in early December 2026,
as part of a longer manuscript whose other results are in \cite{Note}.
Another GPT-6 Astra agent in ChatGPT Pro mode, which had not written
them, read every proof in these sections as a referee on 3 and
4 December 2026, and a further agent re-proved the main statements of
Sections~\ref{sec-ihara-two-moments} and~\ref{sec:cm} independently.
Claude Opus~5.5 (Anthropic) at effort max selected the
sections that are not in \cite{Note}; wrote the abstract, the
introduction, Sections~\ref{sec:dependencies} and~\ref{sec:open}, the
account of the computation and the two paragraphs around
Corollary~\ref{cor-ihara-k-canonical-detection} in
Section~\ref{sec:reflection}, and the sentences of
Sections~\ref{sec:cm} and~\ref{sec:geometric-detector} that describe
computations; checked the citations of Ishii's papers against their
latest arXiv versions; checked every bibliographic entry and the places
cited in the papers of Ishii, of Nakamura (1994 and 1995), of Morita,
Sakasai and Suzuki, of Goncharov, of Kurihara and of Alp\"oge, in
Milne's notes and in the Hexagon papers cited; and read the whole text.
It recomputed the finite calculations by program
(Python~3.13.1 and SymPy~1.13.3): the Bernoulli factorizations and
primality certificates of Table~\ref{tab:reflection-exceptions}, the
$2$-adic valuations of Section~\ref{sec-ihara-two-moments}, the
arithmetic of the two CM examples, the coefficients of the Pollack
relation, the low class-two coefficients and the shear Jacobian of
Section~\ref{sec:cm}, the Johnson detector matrix and its determinant,
the thirty-six polynomial identities and the determinant of the
line-tangency lemma, and the Magnus expansions of
Section~\ref{sec-ihara-adjacent-weights}. No human has checked this
work. This text is dedicated to the public domain under CC0~1.0.

\end{document}